\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{122D44}
\definecolor{sea}{HTML}{006863}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={Dense collinear triples, cubic curves and visibility},pdfauthor={ChatGPT},pdfsubject={Consolidated proposed proof of the cubic-curve and visibility Ramsey conjectures}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem*{maintheorem}{Theorem}
\newtheorem*{maincorollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\PGL}{\operatorname{PGL}}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\OO}{\mathcal O}

\allowdisplaybreaks[2]
\begin{document}

\thispagestyle{plain}

\begin{center}
{\color{ink}\LARGE\bfseries Collinear triples, cubic curves and visibility Ramsey\par}
\smallskip
{\large Nempnett Thrubwell \par}

\end{center}

\begin{abstract}
Suppose $P$ is a set of $n$ points in the plane, no $C$ on a line. Suppose that are at least $cn^2$ collinear triples in $P$. Then at least $c' n$ points lie on some irrediucible cubic curve.

As an application, we deduce the Big-Line-Big-Clique
(visibility Ramsey) conjecture of K\'ara, P\'or and Wood.

This answers Problems 69 and 70 in Ben Green's 100 Open Problems, as well as Problem 71 (Erd\H{o}s 101), which was already resolved in \cite{four} and whose methods are the main impetus for this paper.
\end{abstract}

\begin{maintheorem}
Fix an integer \(C\ge4\) and a real number \(c>0\). There exist
\(c_1=c_1(c,C)>0\) and \(n_0=n_0(c,C)\) such that the following holds.
Let \(P\subset\mathbf P^2(\R)\) consist of \(n\ge n_0\) distinct points,
no \(C\) of which are collinear, and let \(\mathcal T\) be any collection
of at least \(cn^2\) distinct unordered collinear triples of \(P\).
Then a geometrically irreducible real cubic contains all three points
of at least \(c_1 n^2\) triples of \(\mathcal T\). 
\end{maintheorem}

\begin{maincorollary}[Visibility Ramsey conjecture]
For all integers \(k,\ell\ge2\) there is an \(N(k,\ell)\) such that every
set of at least \(N(k,\ell)\) points in the real plane contains either
\(\ell\) collinear points or \(k\) pairwise visible points, with visibility
measured in the entire original point set. 
\end{maincorollary}

\begin{maincorollary}[4-on-a-line conjecture, Erd\H{o}s 101]
Let $P$ be a set of $n$ points in the plane with no five collinear. Then the number of collinear 4-tuples is $o(n^2)$.
\end{maincorollary}

An independent and different proof of the Visibility Ramsey Conjecture has been given by Kominers \cite{kominers}.

\begingroup
\makeatletter
\renewcommand*\l@section[2]{%
 \addpenalty{-\@highpenalty}\vskip .28em plus .5pt
 \begingroup\parindent\z@\rightskip\@pnumwidth
 \parfillskip-\@pnumwidth\leavevmode\bfseries
 \setlength\@tempdima{1.8em}\advance\leftskip\@tempdima
 \hskip-\leftskip #1\nobreak\hfil\nobreak
 \hb@xt@\@pnumwidth{\hss #2}\par\endgroup}
\makeatother
\small\tableofcontents\endgroup
\newpage

\section{Outline and consequences}

\subsection*{Reduction to distinct supporting lines}
Throughout the proof we write \(b_0=C-1\ge3\) for the upper bound
on the number of points on a line. It suffices to prove the main theorem
when distinct marked triples have distinct supporting lines. Indeed,
a supporting line accounts for at most \(\binom{b_0}{3}\) unordered triples.
Keeping one marked triple on each supporting line preserves at least
\(c n^2/\binom{b_0}{3}\) marked triples, so the distinct-support assertion
at this smaller density gives the required cubic for the original family.
For an irreducible cubic with \(m\) points of \(P\), B\'ezout implies that
a pair of its points can lie in at most one collinear triple on the cubic.
Hence if it carries \(t\) marked triples, then
\[
             3t\le \binom m2,\qquad  m\ge \sqrt{6t}.
\]
This proves the point-count conclusion once the marked-triple assertion
has been established. The cases \(C\le3\) are vacuous for \(c>0\).

A \emph{site} in the dual plane is the intersection of the three lines
of a marked triple. Its labels are the original points, now represented
by lines. It is useful to keep these two planes distinct. We measure
the locations of sites in various coordinate systems, but a cubic always
refers to a curve in the original point plane. We say that it
\emph{carries} a site if it contains all three of the labels. A system
of sites is \emph{linear} if a pair of labels is used at most once.
Our systems are linear since the supporting lines are distinct.
A tripartite system has one label of each of three classes at every site.

\subsection{Structure of the proof}

For the ordered-pair version of the question the sharp proportion
is \(x_{\delta/6}\) for fixed \(0<\delta<1\).
Indeed a line carrying \(j\ge3\) points contributes
\(j(j-1)\le6\binom j3\) ordered pairs. The examples in
Appendix~\ref{sec:bounded} have equality on each such line.

The problem is a strengthening of the ten-point question of Elekes
and Szab\'o~\cite[Conjecture~2.1]{ES}, and would answer Problem~69
of Green~\cite{Green}. The following are the main steps of the
self-contained proposed argument.
\begin{enumerate}
\item In Section~\ref{sec:counting} we prove a finite estimate.
If only \(o(n^2)\) sites are carried by any one cubic, then the
limiting probability that a disk of radius \(m\) contains \(\theta m^2\)
sites carried by one cubic is \(O_\theta(m^{-1/2})\), in two useful
geometric settings. To prove this, start at a site with a local cubic
and expand its disk up to the last radius where that cubic still
has a prescribed density. At this radius the other cubics use very
few of its labels, by B\'ezout. Many sites must then be sparse on
one of their two paths. An interval covering argument bounds the
total number of such sites over all radii.
\item Section~\ref{sec:strengthen} proves the theorem for systems
with monotone links. The block argument of Solymosi~\cite{Solymosi}
now yields arbitrarily high powers of a loose triangle, together
with a dense fixed factor. Projective joins and intersections give
a rational operation and hence a local addition law. A local inverse
Abel argument and a small-doubling estimate give the cubic.
\item In Section~\ref{sec:geometry} we use the estimate of the first
step in coordinates obtained by counting lines. If a counterexample
exists, this leads to a new sequence of counterexamples with sites
well separated in the ordinary plane and with uniform lower angles
at the marks.
\item Sections~\ref{sec:slope} and~\ref{sec:euclidean-abundance} reduce
the problem to finding \(\gg r^2\) sites with monotone links on
\(O(r)\) labels in large disks of a stationary Euclidean line process.
These finite orders transfer back to the finite arrangements. The second
step supplies local cubics there, and the first step in the ordinary
Euclidean plane gives the contradiction.
\item Sections~\ref{sec:core}--\ref{sec:finish} prove the stationary assertion. Write a
line as \(y=s_i x+b_i\). At a marked site the three intercepts are
affine functions of the three slopes. Take a maximal independent list
\(w_i\) of stationary scalar marks with the same property, beginning
with \(1,s_i\). A finite determination argument bounds its length.
Lift the lines to the projective points \([w_i:b_i]\).
\item Infinitesimal deformations of these points, after rescaling,
give new stationary marks locally. A comparison of two transverse
families of strips gives deterministic coefficients depending on
macroscopic position. Differential identities imply that all
deformations are projective unless a dense ordered system already
exists. Field derivations give simultaneous real algebraic coordinates.
The finite determination argument puts the entire system over a
single number field.
\item For two families with diffuse slopes, a property of whole lines
that is nearly unanimous in typical small disks cannot change its
majority across a large disk. Applying this to reductions modulo prime
ideals controls changes of frame at almost all finite places. Local comparisons of linear forms,
Minkowski's theorem and the product formula yield representatives
satisfying a fixed vector addition law on a positive fraction of
the sites. This gives the required orders.
\end{enumerate}

The idea of using a stationary dual arrangement and then seeking
arithmetic coordinates was suggested by the manuscript
\emph{Four-point lines are subquadratic}~\cite{four}. We use no result
from that manuscript.

\subsection{Some consequences of the proposed theorem}\label{sec:cover}

The selected-triple formulation gives the following structural
statement. For fixed \(b_0\) and each \(\varepsilon>0\), all but
\(\varepsilon n^2\) collinear triples can be covered by
\(O_{b_0,\varepsilon}(1)\) irreducible real cubics, each covering
\(\gg_{b_0,\varepsilon} n^2\) triples. Indeed as long as at least
\(\varepsilon n^2\) remain, thin the remaining selection to distinct
supports and apply the theorem. Delete all triples carried by the
resulting cubic. There were \(O_{b_0}(n^2)\) triples to begin with.

Some restriction on collinearity is necessary even with distinct
supports. In the \(m\)-by-\(m\) integer grid there are \(\gg m^2\)
primitive directions \((u,v)\) with \(m/3<u,v<2m/5\).
Indeed, writing \(l=m/15\), at most
\(\sum_{d=2}^m(l/d+1)^2\le(\pi^2/6-1)l^2+O(m\log m)\)
pairs in the indicated square have a common factor. For each such
primitive direction \(\gg m^2\) starting points admit two forward
steps in the grid. No line in this direction contains four points
and the starting points give distinct supporting lines. Thus there
are \(\gg m^4\) three-point lines, while any cubic contains at most
\(6m\) points by intersecting it with the rows.

We include the deductions of Problems~70 and~71 in~\cite{Green}
since they illustrate the use of the marked triples.

\begin{corollary}
Among \(n\) points of the real projective plane with at most \(b_0\)
on any line, the number of collinear four-tuples is \(o_{b_0}(n^2)\).
\end{corollary}
\begin{proof}
Otherwise there are \(\gg n^2\) distinct lines on which we can name
four distinct points \(a,b,c,d\). Apply the theorem to \(abc\), then
on the resulting \(\gg n^2\) lines to \(abd\). The two irreducible
cubics have the pairs \(a,b\) in common on \(\gg n^2\) lines.
They coincide by B\'ezout. This gives four distinct points on the
intersection of the cubic with one line, a contradiction.
\end{proof}

\subsection{The visibility Ramsey conjecture}\label{sec:visibility}

This is the finite conjecture of K\'ara, P\'or and Wood
\cite[Conjecture~2]{KPW}, also stated by P\'or and Wood
\cite[Conjecture~1]{PW}. We deduce a counting version.

Two points of \(P\subset\R^2\) are \emph{visible} if their open segment
misses \(P\), and \emph{blocked} otherwise. We always test visibility
in the original set \(P\).

\begin{corollary}[Big-Line-Big-Clique conjecture]\label{cor:visibility}
For all integers \(k,\ell\ge2\) there is an \(N(k,\ell)\) such that
every finite set of \(n\ge N(k,\ell)\) points in the real plane
contains \(\ell\) collinear points or \(k\) pairwise visible points.
If no \(\ell\) points are collinear, a proportion at least
\(36^{1-k}-o_{k,\ell}(1)\) of all \(k\)-subsets are pairwise visible.
\end{corollary}

\begin{proof}
Suppose no \(\ell\) points are collinear. For \(\ell\le3\) every pair is
visible, so take \(\ell\ge4\). We will color \(P\) with \(36\) colors
so that only \(o_\ell(n^2)\) blocked pairs have the same color.

\smallskip
\noindent\emph{Chords of one cubic.}
Apart from at most \(33\) points, the affine real locus of each
geometrically irreducible cubic \(E\) splits into at most \(36\)
arcs such that the open chord between any two points of an arc
misses \emph{all} of \(E\).

Indeed, rotate the axes and scale the equation \(G(x,y)=0\)
of \(E\) so that \(G\) is monic of degree three in \(y\).
By B\'ezout there are at most six abscissae of points where
\(G=G_y=0\). Remove their vertical lines, losing at most \(18\)
points. On each of the at most seven remaining intervals the real
roots, ordered by height, give at most three smooth graphs \(y=f(x)\).
The roots are simple and monicity prevents escape to infinity at
any finite interior abscissa. Along each graph we have
\[
       -G_y^3 f''=G_{xx}G_y^2-2G_{xy}G_xG_y+G_{yy}G_x^2 .
\]
If any graph exists, the polynomial on the right cannot vanish
identically on \(E\), since an affine graph would give a line
component. Its degree is at most five, so there are at most
\(15\) zeros on the graphs in total. Cut only the graph containing
each such point, deleting the point. This gives at most \(21+15\)
arcs, each with \(f''\) of constant strict sign.

For two points on one arc let \(y=mx+h\) be the chord line.
The two endpoint roots of \(g(x)=G(x,mx+h)\) are simple and
\(g'\) has opposite signs there. Indeed \(g'=G_y(m-f')\) at
the endpoints, \(G_y\) has constant sign on the arc, and \(m\)
lies strictly between the endpoint derivatives of \(f\). A further
root strictly between them would give three simple roots of a cubic,
whose derivatives at the two outer roots have the same sign.
This proves the chord assertion.

\smallskip
\noindent\emph{Reusing the colors.}
Fix \(\varepsilon>0\). By the covering consequence in
Section~\ref{sec:cover}, there are \(J=O_{\varepsilon,\ell}(1)\)
distinct irreducible cubics carrying all but at most \(\varepsilon n^2\)
of the collinear triples of \(P\).
Set aside the exceptional points and pairwise intersections of these
cubics, at most \(33J+9\binom J2\) points by B\'ezout.
Give the remaining points on each cubic distinct colors for
distinct arcs, reusing the same palette on every cubic.
Color all other points arbitrarily.

Take a same-color blocked pair with neither endpoint set aside,
and choose any blocker in \(P\). If one of our cubics carried this
triple, both endpoints would belong uniquely to that cubic and
would lie on the same arc. The chord assertion rules this out.
Thus the chosen triple is uncovered. Distinct blocked pairs give
distinct triples, since a collinear triple has a unique middle point.
Even allowing for the set-aside endpoints, this gives at most
\(\varepsilon n^2+O_{\varepsilon,\ell}(n)\) same-color blocked pairs.
Minimizing over colorings and then letting \(\varepsilon\to0\)
proves the claim.

For color class sizes \(n_1,\ldots,n_{36}\), the number of pairwise
visible \(k\)-sets is therefore at least
\[
 \sum_{i=1}^{36}\binom{n_i}{k}
   -o_\ell(n^2)\binom{n-2}{k-2}
 \ \ge\ \big(36^{1-k}-o_{k,\ell}(1)\big)\binom nk ,
\]
by convexity of \(x^k\). This is positive for all sufficiently large \(n\).
\end{proof}

\paragraph{Probabilistic conventions.}
We use standard Borel probability spaces. A stationary decoration is
translated together with its line or site. An extension of a stationary
law is a stationary joint law with the original marginal.
We use the ordinary ergodic decomposition and pointwise ergodic theorems
for translations of $\Z^2$ and $\R^2$ in expanding disks and boxes
\cite{Lindenstrauss}. For a stationary locally finite measure of finite
intensity the corresponding assertions follow by convolution with a
nonnegative continuous kernel of integral one and compact support,
and inner and outer approximation. For almost sure convergence against
all continuous compactly supported tests after rescaling one first
uses a countable determining family, then the local mass bounds.
Unless oriented, directions are projective. We use the word \emph{diffuse}
for a measure without atoms.

\section{A covering argument for colored sites}\label{sec:counting}
\subsection{From local cubics to one large cubic}\label{sec:propagation}

We give a finite counting argument. The locations of the sites need
only be related to the incidence system by a bound on the lengths of
paths through the sites of each label. We write \(B(x,r)\) for a
closed Euclidean disk.

\begin{lemma}\label{lem:propagation}
Let \(0<\alpha\le 1\), \(L\ge 1\), and put
\[
 \eta=\frac{\alpha}{32L},\qquad
 \epsilon=\frac{\eta^2}{100},\qquad
 M=\frac{16L^3}{\epsilon}.
\]
Consider a finite collection of at least \(\alpha n^2\) sites in
the plane. Each site has two labels, one from each of two disjoint
classes with at most \(Ln\) labels in total. Each pair of labels
occurs at most once. For each label there is a rectifiable path
visiting all its sites, and the sum of the path lengths is at most
\(Ln^2\).

Suppose the sites are partitioned into patches, each contained in a
disk of radius \(m\ge M\), the same \(m\) for all patches. Assume
the disks have overlap at most \(L\) almost everywhere. Each patch
has at least \(\alpha m^2\) sites, with at most \(Lm\) sites on any
one label. Each patch has a color. For distinct colors \(C,D\), at
most \(L\) labels occur both at a site of color \(C\) and at a site
of color \(D\).

Then some color occurs at more than \(\epsilon n^2\) sites.
\end{lemma}

\begin{proof}
Assume every color occurs at most \(\epsilon n^2\) times. Call
a site \(x\) sparse on one of its labels \(i\) if, for some
\(0<r\le n\), there are fewer than \(\eta r\) sites of all colors
combined on \(i\) in \(B(x,r)\). We first bound the number of sites
sparse on at least one of their labels.

For label \(i\) choose one visit to each site in an arclength
parametrization of its path of length \(l_i\). For each site sparse
on \(i\), center an interval of radius \(r/2\) at its chosen time,
using one witnessing radius \(r\). Greedily keep disjoint intervals
in nonincreasing order of radius. The center of each omitted interval
is within distance \(r\) of the center of a kept interval of radius
\(r/2\). All these times correspond to sites in the disk of radius
\(r\) about the kept site, since the parametrization is
\(1\)-Lipschitz. The kept intervals lie in
\([-n/2,l_i+n/2]\), so the number sparse on \(i\) is at most
\(\eta(l_i+n)\). Summing gives at most
\[
 2L\eta n^2=\alpha n^2/16
\]
sites sparse on at least one label.

Now fix a color \(C\), write \(\mu_C\) for the counting measure
of its sites, and call the labels occurring at these sites the
labels of \(C\). For every site \(x\) of this color choose the
largest \(r\) in \(2m,4m,8m,\ldots\) such that
\[
             \mu_C(B(x,r))\ge \epsilon r^2 .
\]
The initial radius qualifies by the patch lower bound, and \(r\le n\)
by the assumed global upper bound. In particular, writing \(B=B(x,r)\)
and \(2B=B(x,2r)\), we have
\[
       \mu_C(B)\ge\epsilon r^2,\qquad \mu_C(2B)<4\epsilon r^2.
\]
The number of sites of other colors in \(2B\) using any label of
\(C\) is at most
\[
 \frac{16Lr^2}{m^2}\,L^2m\le\epsilon r^2.
\]
Indeed every patch disk meeting \(2B\) is contained in \(B(x,4r)\),
so the first factor bounds their number by area and the overlap
bound. Each other-colored patch contributes at most \(Lm\) sites
on each of at most \(L\) shared labels.

Consequently in either class there are at most \(5\epsilon r/\eta\)
labels of \(C\) supporting at least \(\eta r\) sites of all colors
combined in \(2B\). A site of color \(C\) in \(B\) sparse on neither
label must use two such labels, since its disk of radius \(r\) is
contained in \(2B\). Uniqueness of pairs bounds the number of
these sites by
\[
       (5\epsilon r/\eta)^2=\epsilon r^2/4.
\]
Thus at least \(3\epsilon r^2/4\) sites of color \(C\) in \(B\)
are sparse on some label.

For this color alone, greedily keep disjoint disks \(B\) in
nonincreasing order of radius. Their doubles cover all sites of
color \(C\), so at least \(3/16\) of the sites of this color are
sparse on some label. Sum over colors. Every site has just one
color, giving at least \(3\alpha n^2/16\) sparse sites, a contradiction.
\end{proof}

\begin{remark}
For a linear tripartite system we may use any two classes for the
labels. If the color is an irreducible cubic containing all three
points at each of its sites, the bound on shared labels holds with
\(9\) by B\'ezout's theorem. A color with more than \(\epsilon n^2\)
sites uses more than \(\sqrt\epsilon\,n\) labels in the two classes
combined. A patch supported on at most \(Lm\) labels per class
automatically satisfies the per-label bound by uniqueness of pairs.
Disjoint squares of side \(m\) in a square tiling can use their
concentric disks of radius \(m\), which have bounded overlap.

\end{remark}

\subsection{The frequency of windows with a dense cubic}

We state the quantitative consequence used twice below. A label
represents a point in the original projective plane. We may lay out
the sites in a different plane, still testing cubic containment
on the original points. In particular we always count a triple
only if \emph{all three} of its points are on the cubic.

\begin{corollary}\label{cor:windows}
Suppose there are at most \(Ln\) labels in total, in three disjoint
classes, with a set of tripartite sites using each pair at most once.
Suppose the sites are laid out in a plane so that paths as in
Lemma~\ref{lem:propagation} have total length at most \(Ln^2\),
and each label has at most \(Lm\) sites in any disk of radius
\(m\ge1\). The labels are distinct points of the original plane.
Let \(q n^2\) be the maximum number of sites carried by a single
geometrically irreducible real cubic.

Choose a center uniformly from a region of area at least \(a n^2\),
or uniformly from a finite set of at least \(a n^2\) lattice
points of \(\Z^2\), where \(a>0\). For \(0<\theta\le 1\) and
\(m\ge1\) we have
\begin{align*}
 p&=\PP\big(\text{some such cubic carries at least }\theta m^2
               \text{ sites in the radius-}m\text{ disk}\big)\\
   &\ll_{L,a} \theta^{-1}\big(m^{-1/2}+\sqrt q\big).
\end{align*}
\end{corollary}

\begin{proof}
Take \(L\ge9\) by enlargement. If \(p>0\), pack disjoint
radius-\(m\) disks with successful centers maximally. Their doubles
cover all successful centers, so there are at least
\(c_a p n^2/m^2\) disks, for some \(0<c_a\le1\). This also holds
for the lattice since each double contains \(O(m^2)\) lattice
points. Only finitely many disjoint successful disks are possible.
In each disk choose a witnessing cubic and retain its sites as one
patch, colored by that cubic. Apply Lemma~\ref{lem:propagation}
using the first two classes and \(\alpha=c_a p\theta\).
The trajectories for the full system still visit the chosen sites.
By B\'ezout the overlap of the label sets for different colors is at
most nine. Either \(m\ll_L\alpha^{-2}\) or \(q\gg_L\alpha^2\).
These give the claimed bound.
\end{proof}

\begin{remark}\label{rem:windows}
In particular, if \(q=o(1)\) as \(n\to\infty\), the limiting upper
bound for fixed \(m\) is \(O_{L,a,\theta}(m^{-1/2})\). This is
summable over dyadic \(m\). It is important that the constants are
independent of the radius and that the original labels are retained
even if the cubic is found by ordering the sites in auxiliary coordinates.
\end{remark}

\subsection{Deleting edges within blocks}
A linear tripartite triple system is \emph{ordered} if its three classes
can be linearly ordered so that the link of each vertex is a monotone
matching between the other two classes. The matching can be increasing
or decreasing, with sign allowed to depend on the vertex. We record
the first step in Solymosi's use of the \((6,3)\) theorem
\cite[Theorem~5]{Solymosi}.

\begin{lemma}\label{lem:ordered}
In an ordered system with at most \(n\) vertices per class, partition
each class into \(\lceil n/M\rceil\) successive blocks of size \(M\),
padding with isolated vertices. For any \(\epsilon>0\), one can delete
at most
\[
                  6\epsilon n M\lceil n/M\rceil
\]
edges so that in each triple of blocks every positive degree is at
least \(\epsilon M\), counting only edges in those blocks. Each
nonempty triple of blocks then contains at least
\(\epsilon^2 M^2\) edges.
\end{lemma}
\begin{proof}
By monotonicity a vertex has its link in at most \(2\lceil n/M\rceil\)
pairs of blocks. In each triple of blocks repeatedly delete the edges
at a vertex of positive degree less than \(\epsilon M\). In those
blocks we charge this vertex only once, giving the stated cost.
In any surviving nonempty box a vertex of positive degree has at least
\(\epsilon M\) distinct neighbours in one other class, each now of
degree at least \(\epsilon M\).
\end{proof}

\section{A cubic carrying many edges in an ordered system}\label{sec:strengthen}

Fix an integer \(b_0\ge3\). In this section a \emph{realization} of a
tripartite system assigns distinct points of \(\mathbf P^2(\R)\) to
its vertices, with at most \(b_0\) on any line. The edges must be
collinear triples, and distinct edges must have distinct supporting
lines. Additional collinearities are allowed. We say that a curve
\emph{carries} an edge when all three points belong to the curve.
Irreducibility is over \(\C\).

\begin{theorem}\label{prop:ordered-fraction}
For each \(0<\delta\le1\) and \(b_0\ge3\) there are
\(\rho=\rho(\delta,b_0)>0\) and \(n_0=n_0(\delta,b_0)\) with the
following property. Let \(n\ge n_0\) and let a linear tripartite
system have at most \(n\) vertices per class and at least
\(\delta n^2\) edges. Suppose that the classes admit linear orders
in which the link of each vertex is a monotone matching, increasing
or decreasing. In every realization of this system some irreducible
real cubic carries at least \(\rho n^2\) edges.
\end{theorem}

We first extract a fixed dense pattern \(H\) inside small blocks,
then repeat the block argument on the system of blocks. The resulting
product encodes disjoint union of sets by intersections of lines.
This gives a local analytic addition law for every edge of \(H\).
When the maps involved have rank one, a local inverse Abel argument
gives a common cubic. When all have rank two, suitable homogeneous
representatives of the vertices satisfy a vector addition law on
every edge. The density of \(H\) will rule out this last possibility.

\subsection{A consequence of small doubling}

\begin{lemma}\label{lem:dense-vectors}
Let \(\eta>0\). Suppose that \((p_u),(q_v),(r_w)\) are three lists of
nonzero vectors in \(\C^3\), each of length at most \(M\), with distinct
projective points within each list. Suppose at most \(b_0\) of the
first list's projective points lie on any line. For \(M\) sufficiently
large in terms of \(\eta,b_0\), fewer than \(\eta M^2\) pairs
\((u,v)\) satisfy \(p_u+q_v\in\{r_w\}\).
\end{lemma}

\begin{proof}
Suppose there are at least \(\eta M^2\) such pairs. Join them in a
bipartite graph, padding the sides with isolated
vertices to size \(M\). We first prove the needed restricted sumset
estimate. A pair of first-side vertices is bad if it has fewer than
\(\gamma M\) common neighbours, with \(\gamma=\eta^2/200\).
For the neighbourhood \(X\) of a uniform second-side vertex, let
\(b(X)\) count ordered bad pairs in \(X^2\). Then
\[
 \E|X|^2\ge\eta^2M^2,\qquad \E b(X)\le \gamma M^2 .
\]
Choose \(X\) with \(|X|^2-100b(X)\ge\eta^2M^2/2\). Remove from \(X\)
every vertex having more than \(|X|/4\) bad partners there. The remaining
set \(Y\) has size at least \(0.96|X|\). Each \(u,u'\in Y\) has at least
\(|X|/2\) choices of \(z\in X\) good with both. Choose a common neighbour
\(v\) of \(u,z\) and a common neighbour \(v'\) of \(z,u'\). For fixed
\(u,u'\) this gives \(\gg_\eta M^3\) distinct ordered representations
\[
 p_u-p_{u'}=(p_u+q_v)-(p_z+q_v)+(p_z+q_{v'})-(p_{u'}+q_{v'})
\]
by four vectors in the third list. Indeed the first three summands,
with signs removed, recover \(v,z,v'\) in sequence. Choosing one
\(u,u'\) for each difference and counting quadruples gives
\[
 A=\{p_u:u\in Y\},\qquad |A|\gg_\eta M,\qquad |A-A|\ll_\eta |A|.
\]

We finish by an elementary sampling argument of Croot--Sisask type.
Put \(N=|A|\), \(D=A-A\) and \(|D|\le KN\), with \(K\) bounded
in terms of \(\eta\). Use counting measure on the additive group
of \(\C^3\) and define
\[
 f(x)=\frac1N\sum_{a\in A}1_A(x+a),\qquad
 f_{\boldsymbol a}(x)=\frac1s\sum_{i=1}^s1_A(x+a_i),
\]
where \(a_i\) are sampled independently and uniformly from \(A\).
Both functions vanish outside \(D\), and \(\sum_x f(x)=N\).
Choose integers \(k>2b_0K\) and \(s\ge64K k^2\).
Summing pointwise variances and using Cauchy--Schwarz gives
\[
 \E\|f_{\boldsymbol a}-f\|_2^2\le N/s,\qquad
 \E\|f_{\boldsymbol a}-f\|_1\le N\sqrt{K/s}\le N/(8k).
\]
At least half the tuples have error at most \(N/(4k)\) in \(\ell^1\).
For \(N>2K^{s-1}\) two distinct such tuples have the same differences
\((a_i-a_1)_{i=2}^s\), since there are at most \((KN)^{s-1}\) lists
of differences. Thus they differ by a common translation \(d\ne0\),
giving \(\|f(\cdot+d)-f\|_1\le N/(2k)\). By iteration,
\[
         \sum_{x\in D}\sum_{j=0}^{k-1} f(x+jd)\ge kN/2 .
\]
For fixed \(x,a\), the points \(x+a+jd\) are distinct on an affine
line. This line contains at most \(b_0\) elements of \(A\), since any
such elements project to distinct collinear points. Averaging over
\(a\) bounds the inner sum by \(b_0\), a contradiction.

\end{proof}

\subsection{Extracting a product of finite systems}

For tripartite systems \(H,F\) let \(H\otimes F\) denote the tripartite
system on the three products of corresponding classes. Its edges are
exactly the pairs of edges taken coordinatewise. Let \(T\) have two
vertices \(0,1\) in each class and edges \(100,010,001\).
Equivalently, \(T^{\otimes k}\) has the subsets of \([k]\) in each
class, and its triples are the ordered partitions of \([k]\), allowing
empty parts.

A matching consists of pairwise vertex-disjoint edges. Put
\[
        L=\max\{10,b_0+1\}.
\]

\begin{lemma}\label{lem:block-product}
Suppose Theorem~\ref{prop:ordered-fraction} fails for \(\delta,b_0\).
Set \(\epsilon=\delta/60\). For each fixed positive
integer \(M\) there is a linear tripartite system \(H\) on at most
\(M\) vertices per class with at least \(\epsilon^2M^2\) edges and
minimum degree at least \(\epsilon M\) with the following property.
For every \(k\ge1\) there is a realization of \(H\otimes T^{\otimes k}\)
in which, for each edge of \(T^{\otimes k}\), the corresponding copy
of \(H\) has no matching of \(L\) edges carried by a single cubic.
\end{lemma}

\begin{proof}
Take a sequence of realizations with \(n\to\infty\), at least
\(\delta n^2\) edges and only \(o(n^2)\) edges carried by any
irreducible real cubic, uniformly over the cubic. Partition each class
into consecutive blocks of size \(M\), padding as in
Lemma~\ref{lem:ordered}. Count only actual points in all incidences
with curves.

A real cubic carrying a matching of \(L\) edges is irreducible.
Indeed a union of three complex lines contains at most \(3b_0<3L\)
of our points, since a line containing two real points is defined
over \(\R\). On the union of an irreducible conic and a line, each
collinear triple must use a point of the line. Thus at most \(b_0<L\)
pairwise disjoint triples are possible. These arguments include
repeated factors.

Fix \(\tau=\delta/(8(1+\binom M{10}))\). There are only
\(O_\tau(1)\) irreducible real cubics containing at least \(\tau n\)
points of the realization. In fact ten distinct points lie on at
most one such cubic by B\'ezout's theorem, giving the upper bound
\[
 \binom{3n}{10}\bigg/\binom{\lceil\tau n\rceil}{10}
\]
for large \(n\). Delete all edges carried by any of these cubics.
For fixed \(\tau\) this costs \(o(n^2)\) edges, hence at most
\(\delta n^2/4\) for sufficiently large \(n\).

For each block of the first class, list the irreducible real cubics passing
through at least ten points of the block and fewer than \(\tau n\)
points of the whole realization. Each list contains at most
\(\binom M{10}\) cubics by the same application of B\'ezout's theorem. Delete each remaining edge whose first point belongs
to the block and which is carried by a cubic on its list. For a
listed cubic there are at most \(M\tau n\) such edges, by counting
the first two vertices and using linearity. Thus this deletion costs
at most
\[
      \lceil n/M\rceil\binom M{10} M\tau n
      \le 2\binom M{10}\tau n^2
\]
for \(n\ge M\), which is at most \(\delta n^2/4\). After the two
deletions no matching of \(L\) surviving edges with first vertices
in one block can be carried by a real cubic. Such a cubic would be
irreducible and would have at least ten vertices in the block, so it
would have been treated in one of the two deletions.

The block deletion in Lemma~\ref{lem:ordered}, with
\(\epsilon=\delta/60\) and \(n\ge M\), costs at most
\(6\epsilon nM\lceil n/M\rceil\le\delta n^2/5\) further edges.
By linearity a box has at most \(M^2\) edges. Hence there remain at
least \(3\delta n^2/(10M^2)\) nonempty boxes, each with at least
\(\epsilon^2 M^2\) edges and all positive degrees at least
\(\epsilon M\) inside that box. Identify each block with \([M]\)
by order. The surviving system in a box has only finitely many possible
patterns, at most \(2^{M^3}\). Retain the most frequent pattern \(H\),
discarding its isolated vertices. Along a subsequence \(H\) is fixed,
and the retained boxes have density at least
\(3\delta\,2^{-M^3}/40\) relative to \(\lceil n/M\rceil^2\).

Form \(F\) on just the blocks participating in retained boxes,
with the retained boxes as edges. This system is linear and ordered.
Fix one edge of \(H\). Its three indices give one representative
in every participating block of the respective classes, and every
edge of \(F\) occurs on its representatives. Thus \(F\) is an ordered subsystem of
the original system and \(H\otimes F\) also embeds by the block
identifications.

For any fixed \(k\), linear ordered systems of fixed positive quadratic
density contain \(T^{\otimes k}\) if their size parameter is sufficiently
large. For \(k=1\) the Ruzsa--Szemer\'edi theorem~\cite{RS} gives
three distinct edges spanning at most six vertices. By linearity they
intersect pairwise in three distinct vertices, and these vertices
are in different classes. Thus they form \(T\).
For the induction step perform the same block extraction with a fixed
block size large enough that every nonempty surviving box contains a
loose triangle. The common pattern then contains \(T\), while the
ordered system on blocks contains \(T^{\otimes(k-1)}\) by induction.
This induction uses only the degree deletion and the pigeonholing
of patterns, with no geometric deletion. There are only finitely
many patterns and the density lower bound on the blocks is uniform
once the block size is fixed. Apply this conclusion to \(F\) above.
Every copy of \(H\) over an edge of \(T^{\otimes k}\) lies in one of
the retained boxes, so the matching exclusion holds in each copy.
\end{proof}

\subsection{A rational operation from disjoint unions}

Take \(H\) as in Lemma~\ref{lem:block-product}. For each vertex
\(v\) of \(H\) and finite subset \(S\subset\mathbb N\), introduce projective labels
\(X_v(S),Y_v(S)\). They stand for the labels indexed by \(S\) and
its complement in a sufficiently large finite ground set. We can
realize all these labels simultaneously in \(\mathbf P^2(\C)\), distinct
with at most \(b_0\) labels on any line, so that for
every edge of \(H\), in any ordering \(u,v,w\) of its vertices,
\begin{equation}\label{eq:fin-collinear}
 X_u(S),\quad X_v(R),\quad Y_w(S\cup R)
 \qquad\text{are collinear if } S\cap R=\varnothing .
\end{equation}
In addition, require distinct unordered triples in
\eqref{eq:fin-collinear} to have distinct supporting lines.
For disjoint \(S,R\), assign the labels \(X_u(S),X_v(R),Y_w(S\cup R)\)
to the vertices of \(H\) in its first, second and third classes,
respectively. For every such copy of \(H\) require also that
\begin{equation}\label{eq:fin-exclusion}
 \text{no complex cubic carries a matching of } L \text{ edges of this copy.}
\end{equation}

Indeed each finite list of requirements is realizable over \(\R\)
by taking \(k\) larger than every index mentioned. This extra index
keeps the complements distinct from the finite sets. For disjoint
\(S,R\) the remaining part \([k]\setminus(S\cup R)\) gives an edge
of \(T^{\otimes k}\) together with \(S,R\), so the exclusion follows
from Lemma~\ref{lem:block-product}. The extra index also ensures that
distinct prescribed triples remain distinct edges of the finite
product, so their supporting lines are distinct. For a matching of
\(L\) edges, \eqref{eq:fin-exclusion} says that the \(3L\)-by-\(10\)
evaluation matrix of cubic monomials at its vertices has rank ten.
This rank is unchanged by extension of the field.

Use nonzero homogeneous vectors as coordinates. Different supports
are expressed by requiring that the union of the two triples span
a vector space of dimension three. The line bound is the same rank
condition on each set of \(b_0+1\) labels. All the requirements are
therefore polynomial equations and inequations in countably many
coordinates over \(\Q\).
A finite disjunction of nonvanishings \(f_i\ne0\) can be
encoded by an equation \(\sum_i z_i f_i=1\) with new variables.
Finite satisfiability makes the ideal of all equations proper.
Quotient by a maximal ideal and embed the resulting countable field
of characteristic zero into \(\C\), using a transcendence basis.

Write \(X(S)=(X_v(S))_v\) and similarly for \(Y(S)\). For each vertex
\(w\) fix one edge through it, with other vertices \(u,v\).
On tuples of projective points define the rational operation
\[
 D(P,Q)_w=(P_u Q_v)\cap(Q_u P_v),
\]
where parentheses indicate joining lines. Put \(J(P)=D(X(\varnothing),P)\).
When \(S,R\) are disjoint and nonempty, \eqref{eq:fin-collinear}
and distinctness of the supporting lines give
\begin{align}
 J(X(S))&=Y(S), & J(Y(S))&=X(S),\label{eq:fin-J}\\
 D(X(S),X(R))&=Y(S\cup R),&
 D(X(S),Y(S\cup R))&=X(R).\label{eq:fin-D}
\end{align}
For instance, in the last intersection the joins
\(X_u(S)Y_v(S\cup R)\) and \(Y_u(S\cup R)X_v(S)\) both pass through
\(X_w(R)\) by \eqref{eq:fin-collinear}, applied with \(w\) in
an \(X\)-role. They support different prescribed triples. The other
three formulas follow in the same way. In the formulas for \(J\)
the sets \(\varnothing,S\) are different, and in the formulas for \(D\)
the sets \(S,R\) are different. Thus the relevant joins always support
distinct prescribed triples. This is where the distinct supporting
line hypothesis allows arbitrary \(b_0\).

We choose an irreducible variety on which disjoint union induces
a rational operation. For each integer \(h\ge0\) put
\[
 W_h=\overline{\{X(S):\varnothing\ne S\subset\mathbb N
           \text{ finite},\ \min S>h\}}^{\mathrm{Zar}} .
\]
This descending chain stabilizes by Noetherianity. Write \(W\) for
the eventual value and fix \(h\) beyond stabilization. For each
\(j\ge1\) the samples
\[
 (X(S_1),\ldots,X(S_j)),\qquad
 h<\min S_1,\qquad \max S_i<\min S_{i+1}\quad(1\le i<j),
\]
with all sets finite and nonempty, are Zariski dense in \(W^j\).
Indeed, after any fixed prefix the last coordinate ranges over a
dense subset of \(W\), so the claim follows by induction. The samples
in any prescribed product of irreducible components are dense there
as well, since one may restrict each coordinate to the chosen
component minus all the others.

Put \(\mu(x,y)=J(D(x,y))\), always using the indicated joins and
intersections on the open set where they are defined. On sample
pairs \((x,y)=(X(S),X(R))\), \eqref{eq:fin-J}--\eqref{eq:fin-D} give
\[
 \mu(x,y)=X(S\cup R)\in W,\qquad
 D(x,J(\mu(x,y)))=y .
\]
On sample triples both parenthesizations of the product are defined
and give the label of the union. Indeed the intermediate union is
still a nonempty finite set disjoint from the remaining set, so all
the required joins and intersections are defined by the same formulas.
Thus on each product of components the operation has values in \(W\)
where defined, and the displayed inverse identity and the commutative
and associative laws hold as rational identities.

For components \(A,B\) of dimension \(\dim W\), let \(A*B\) be the
closure of the image of \(A\times B\) under \(\mu\). This is an
irreducible subset of \(W\). For general \(a\in A\), the map
\(L_a(y)=\mu(a,y)\) on \(B\) has the rational left inverse
\(z\mapsto D(a,J(z))\) on its image. Its image therefore has
dimension \(\dim B=\dim W\). Hence \(A*B\) is again a component of
dimension \(\dim W\), and \(L_a\colon B\dashrightarrow A*B\)
is birational. Dominance ensures that the two parenthesizations on
\(A\times B\times C\), for three such components, have image closures
\((A*B)*C\) and \(A*(B*C)\), respectively. Their equality proves
associativity of \(*\).

This finite semigroup has an idempotent component \(V\). Indeed the
powers of any element are eventually periodic, so a sufficiently
large power whose exponent is divisible by the period is idempotent.
We have obtained a dominant, commutative, associative rational map
\(\mu\colon V^2\dashrightarrow V\) with birational general translations.
In particular, whenever two disjoint nonempty sets give samples in
\(V\), their union gives a point of \(V\) as well, since the explicit
formula is defined there and \(V\) is closed. No coordinate of \(x\)
or \(J(x)\) on \(V\) has its image contained in a line. Samples in
\(V\) occur arbitrarily far out in the tails, so any such containment
would put infinitely many distinct labels on that line.

\subsection{Passage to local addition}

Choose a general pair \(a,b\in V\) and put \(c_0=\mu(a,b)\).
At these smooth points \(L_b\) near \(a\) and \(L_a\) near \(b\) are
local biholomorphisms onto neighbourhoods of \(c_0\), by the rational
inverses. On the germ of \(V\) at \(c_0\) set
\[
 u\circ v=\mu(L_b^{-1}u,L_a^{-1}v).
\]
This is holomorphic near \((c_0,c_0)\) and \(c_0\) is a two-sided
identity. As a rational operation it equals \(L_{c_0}^{-1}\mu(u,v)\),
since \(\mu(L_b x,L_a y)=L_{c_0}\mu(x,y)\) generically. Commutativity
and associativity follow as rational identities and hence as germ
identities. For the latter use
\(\mu(L_{c_0}^{-1}x,y)=L_{c_0}^{-1}\mu(x,y)\), obtained by inverting
a translation in the associative law. The implicit function theorem
also gives local inverses.

There are local coordinates \(\phi\) from a neighbourhood of zero
in \(\C^m\), \(m=\dim V\), into this germ with
\(\phi(0)=c_0\) and \(\phi(x+y)=\phi(x)\circ\phi(y)\).
Indeed translate a tangent basis at the identity by the local left
translations. The resulting holomorphic vector fields are independent
near the identity. By associativity their flows act by right
translations by their integral curves through the identity, so the
flows commute. Composing the flows at the identity gives \(\phi\)
with invertible differential.

Use the three vertex classes of \(H\) in their given order. For
their respective vertices define
\[
 A_u(x)=(L_b^{-1}\phi(x))_u,\qquad
 B_v(y)=(L_a^{-1}\phi(y))_v,\qquad
 C_w(t)=(J(\phi(t)))_w .
\]
For every edge \(u,v,w\) the three points
\(A_u(x),B_v(y),C_w(x+y)\) are collinear. Indeed on the dense sample
pairs \((X(S),X(R))\in V^2\) we have
\(J(\mu(X(S),X(R)))=Y(S\cup R)\), so \eqref{eq:fin-collinear}
holds for every edge irrespective of the edges chosen to define \(D\).
The resulting rational identities apply to the two local arguments
\(L_b^{-1}\phi(x),L_a^{-1}\phi(y)\), whose product is \(\phi(x+y)\).

At zero these maps give distinct points with at most \(b_0\) on
any line. In the resulting copy of \(H\) in \(\mathbf P^2(\C)\)
no complex cubic carries a matching of \(L\) edges.
These are finitely many Zariski open conditions on the pair \(a,b\),
holding simultaneously on the dense sample pairs in \(V^2\)
by the label conditions and~\eqref{eq:fin-exclusion}.
Take \(a,b\) also in the open sets of maximal differential rank for
all the relevant rational maps at \(a,b,c_0\), respectively. Their
image germs have positive dimension and the maps are submersions
onto them. No image germ lies in a line, for then its corresponding
rational image of \(V\) would lie in the same line by irreducibility
and analytic continuation, contradicting the line bound on the samples.

\subsection{A local calculation in the complex plane}

In the following lemma a cubic may be reducible. In affine coordinates
a nonzero equation of degree at most three suffices.

\begin{lemma}\label{lem:local-inc}
Let $F,G,H$ be holomorphic maps from neighbourhoods of zero in $\C^m$
to $\mathbf P^2(\C)$, each of constant positive rank locally. Suppose
each image germ is contained in no line, and $F(0),G(0),H(0)$ are
distinct. Suppose that
\[
           F(x),\quad G(y),\quad H(x+y)
\]
are collinear for all small $x,y$. Then either all three maps have rank one and all three image germs
lie on a common plane cubic, or all three maps have rank two and there
are vectors $p,q\in\C^3$ and a linear map
$M\colon\C^m\to\C^3$ of rank at least two with
\[
 F(x)=[p+Mx],\qquad G(y)=[q+My],\qquad
 H(z)=[p+q+Mz].
\]
\end{lemma}

\begin{proof}
We may shrink the domains to ensure distinctness and use a common
affine chart. The three roles are symmetric upon replacing $H(z)$ by
$H(-z)$ and using $x+y+z=0$.

\smallskip
\noindent\emph{A map of rank two is projective.}
Suppose one map has rank two, say $F$ after permuting the roles as
above. Write
$H(x+y)=\alpha F(x)+(1-\alpha)G(y)$ with $\alpha$ holomorphic and
different from $0,1$. Differentiate with $x+y$ fixed to give
\begin{equation}\label{eq:inc-derivative}
 DF_x v
 =\frac{1-\alpha}{\alpha}DG_y v+
         b(x,y,v)(F(x)-G(y))
\end{equation}
for a holomorphic scalar $b$ linear in $v$. Fix $x,y$ and take $v$
in the hyperplane on which $DF_xv$ is parallel to $F(x)-G(y)$.
Here we include the zero vector as parallel. Then $DG_yv$ is parallel
to this direction too. Differentiating \eqref{eq:inc-derivative} in
$x$ along $v$, now holding $y$ fixed, shows that $D^2F_x(v,v)$ is
also parallel to the same direction. For fixed $x$ the hyperplanes
obtained as $y$ varies are infinitely many distinct ones since $DF_x$
is onto and the image of $G$ lies on no line. Therefore
\[
                   \det(DF_xv,D^2F_x(v,v))=0
\]
identically in $v$. Indeed the polynomial is divisible by the defining
linear form of each such hyperplane.

The two entries of $DF_xv$ are coprime as linear polynomials in $v$.
Dividing and polarizing gives a holomorphic one-form $\ell$ with
\[
 D^2F_x(u,v)=\ell_x(u)DF_xv+\ell_x(v)DF_xu.
\]
One obtains holomorphic coefficients by solving for them on a
neighbourhood with a fixed invertible two-column minor.
Put $T(u,v)=\partial_u\ell(v)-\ell(u)\ell(v)$ for constant vectors.
Commuting third derivatives yields
\[
 (T(u,v)-T(v,u))DF_x w + T(u,w)DF_xv-T(v,w)DF_xu=0.
\]
When $DF_xu,DF_xv$ are independent, take first $w=u$ and then $w=v$.
This gives $T(u,v)=T(v,u)=0$, and thus $T=0$ by density.
Locally $\ell$ is closed, so there is a nonzero holomorphic function
$h$ with $dh=-h\ell$. Then $D^2h=0$ and $D^2(hF)=0$. Consequently
$F(x)=[p+Mx]$, with $\operatorname{rank}M\ge2$ and the columns of
$M$ together with $p$ spanning $\C^3$.

In fact $G$ must have rank two as well. If $DG_yv=0$, differentiation
in the simultaneous directions $(v,-v)$ in homogeneous coordinates
gives $Mv\in\Span(p+Mx,G(y))$ for every $x$, using any lift of $G(y)$.
Here we used that the third point is distinct from the other two.
Intersecting these spaces gives $Mv\in\C G(y)$ because $F$ has open
image. If $M$ has rank three, the inverse image of this line under
$M$ has codimension two. If $M$ has rank two, take $y$ with
$G(y)\notin\mathbf P(\operatorname{im}M)$, which exists by the
hypothesis, and again the codimension is two. Hence $G$ has rank
two, and the same reasoning applies to $H$.

All three maps therefore have the projective forms
$[p+Mx],[q+Ny],[r+D(x+y)]$. In the determinant expressing collinearity,
the part of degree two in $x$ is $\det(Mx,q+Ny,Dx)$. Since the middle
vectors span, $Mx,Dx$ are dependent for all $x$. Thus $D$ is proportional
to $M$, by applying linearity to pairs with independent images and
then to the kernel. Likewise $D$ is proportional to $N$. Rescale the
three lifts to have the same linear part $M$. Subtracting the first
two columns from the last in the determinant leaves
$\det(p+Mx,q+My,r-p-q)=0$. The independent variables $x,y$ and the
spanning properties imply $r=p+q$.

\smallskip
\noindent\emph{Rank one and the cubic equation.}
Suppose all three maps have rank one. We include a local inverse Abel
argument. Take a generic nearby pair $(x_0,y_0)$ such that the joining
line is transverse to all three image curves. For the first curve,
failure on an open set would force the second image to lie in a fixed
tangent line on fixing $x$. The same argument works for the other two
curves by symmetry. Each exceptional locus is a proper analytic set,
so the pair exists.

Choose a common vector $v$ avoiding the three differential kernels.
Restrict the first map to $x_0+tv$, the second to $y_0+tv$ and the
third to $x_0+y_0-tv$. This parametrizes three smooth arcs $P_i(t)$
such that the points are collinear whenever $t_1+t_2+t_3=0$.
Locally the converse holds by transversality and the implicit function
theorem. Choose affine coordinates $X,Y$ with the original joining
line $Y=0$, and let $t_i(m,b)$ parametrize the intersection of
$Y=mX+b$ with the $i$th arc. Write $X_i=X(P_i(t_i(m,b)))$. Then
\[
 \sum_i t_i=0,\qquad \partial_m t_i=X_i\partial_b t_i,\qquad
 \partial_m X_i=X_i\partial_b X_i.
\]
For $j\ge0$ put $S_j=\sum_i X_i^j\partial_b t_i$. We have
$S_0=S_1=0$ and $\partial_m S_j=\partial_b S_{j+1}$. Hence $S_2$
depends only on $m$ and is nonzero, by the Vandermonde determinant
and $\partial_b t_i\ne0$. In succession $S_3,S_4,S_5$ are polynomials
in $b$ of degrees at most $1,2,3$, with holomorphic coefficients in $m$.
For the elementary symmetric functions $e_j$ of the $X_i$ we have
\[
 S_3=e_1 S_2,\qquad S_4=e_1 S_3-e_2 S_2,\qquad
 S_5=e_1 S_4-e_2 S_3+e_3 S_2.
\]
Thus $e_j(0,b)$ is a polynomial in $b$ of degree at most $j$.
The cubic
\[
         X^3-e_1(0,Y)X^2+e_2(0,Y)X-e_3(0,Y)=0
\]
contains all three arcs. They are open in the respective local image
curves by rank one, so the identity theorem gives the asserted
containment of the germs.
\end{proof}

\subsection{Returning to the finite arrangement}

\begin{proof}[Proof of Theorem~\ref{prop:ordered-fraction}]
Suppose the theorem fails for \(\delta,b_0\). Set
\(\epsilon=\delta/60\) and take \(M\) sufficiently large for
Lemma~\ref{lem:dense-vectors} with \(\eta=\epsilon^2\) and this
\(b_0\), also requiring \(\epsilon M\ge3L\). Use Lemma~\ref{lem:block-product}
and the preceding construction to obtain the maps for \(H\).

If any edge has the rank-one alternative in Lemma~\ref{lem:local-inc},
all three of its image germs lie on one common cubic. They must lie
on the same irreducible nonlinear component, since none lies on a line
and a cubic has at most one nonlinear component. Each germ lies in a
single component by the identity theorem. Every edge sharing one of
these vertices also has the rank-one alternative, since the shared map
has rank one. Its nonlinear component agrees with the original one
by B\'ezout's theorem, as it contains the same infinite image germ.
Iterating along edges that meet, we find that the original cubic
carries all edges of the entire connected component at zero.

The component has minimum degree at least \(\epsilon M\ge3L\).
It contains a matching of \(L\) edges. Indeed, a maximal matching
of size less than \(L\) would cover fewer than \(3L\) vertices
and meet every edge. The component has at least \(6L+1\) vertices
because the edges through a vertex have pairwise disjoint remaining
pairs. Choose a vertex outside the matching. Its at least \(3L\)
incident edges must meet the matching in pairwise disjoint nonempty
sets of vertices, a contradiction. The resulting matching on a cubic
violates \eqref{eq:fin-exclusion} for the points at zero.

It follows that each edge gives projective representations by
affine-linear vectors with a common matrix of rank at least two and
with the two first constant vectors summing to the third.

These representations can be chosen compatibly. Two affine-linear
vector representatives of the same germ, each having linear part of
rank at least two, differ by a constant nonzero scalar. Indeed their
cross products vanish identically and the components of each have
no common nonconstant factor, since then the projective map would
be constant. Unique factorization proves the assertion. Thus edges
sharing a vertex have proportional common matrices. In each component
of the edge intersection graph choose a single matrix in that
proportionality class and rescale each edge's three vectors by the same
scalar to give that matrix. The constant vectors for shared vertices
then agree. We get lists \(p_u,q_v,r_w\) representing the points at
zero, with \(p_u+q_v=r_w\) on every edge. Linearity gives at least
\(\eta M^2\) distinct pairs, contradicting Lemma~\ref{lem:dense-vectors}.
\end{proof}

\section{From arbitrary arrangements to separated Euclidean sites}\label{sec:geometry}

\begin{proposition}\label{prop:geometry}
Suppose the distinct-support formulation of the main theorem fails.
Then for a sequence of parameters
\(R\to\infty\) we have finite arrangements of \(O(R)\) real lines,
in three classes, with \(\gg R^2\) marked tripartite triple sites
in a Euclidean disk of radius \(O(R)\), satisfying the following.
\begin{enumerate}
\item The marked sites are uniformly separated from one another.
At each mark the three directions are uniformly separated.
\item The labels have a realization as in
Theorem~\ref{prop:ordered-fraction} with the same \(b_0\), in which
the largest number of marked triples carried by any geometrically
irreducible real cubic is \(o(R^2)\).
\end{enumerate}
\end{proposition}

We start with a sequence of counterexamples in which \(n\to\infty\)
and the largest cubic count is \(o(n^2)\). Dualize the points to lines.
At most \(b_0\) lines meet, and at most one triple is marked at a given
site. We keep track of the three selected labels, even if additional
lines pass through the site. We retain the original point realization
for all tests involving cubics.

We give the proof in several steps. A direct rescaling of the original
plane presents two problems. The marked sites might concentrate in very
small regions, and three directions at a marked site might collapse
together. We first use coordinates obtained by counting lines. These
put the sites at distinct lattice points. We then use the straightness
of the original lines to compare distances in the two coordinate
systems.

\subsection{Coordinates obtained by counting lines}

Choose an affine chart in which all slopes are finite and distinct.
Divide the slope list into \(b\) successive blocks of nearly equal
sizes. At most \(O(n^2/b+n)\) marked sites have two slopes from the
same block, by counting pairs of lines. Fixing \(b\) sufficiently large
in terms of \(c\), we may retain \(\gg_c n^2\) sites with slopes in
three specified blocks \(\mathcal A<\mathcal B<\mathcal C\). Discard
the remaining lines. At this point no numerical gap between blocks is
assumed.

At a physical location \(q=(x,y)\), let \(U,V,W\) count the lines of
the three respective families below \(q\), counting ties with weight
one half. Put
\[
 e(q)=2(U-W,-V-W).
\]
For the displacement between any two points, the list
\((\Delta U,\Delta V,\Delta W)\), ignoring zeros, has at most one
sign change. Indeed, a line of slope \(m\) contributes with the sign
of \(\Delta y-m\Delta x\) or contributes zero. The kernel of the linear
map defining \(e\) is spanned by \((1,-1,1)\), so
\[
 \max(|\Delta U|,|\Delta V|,|\Delta W|)\ll |\Delta e|.
\]
We use just the retained marked sites as vertices. At each vertex
there are three slots, one per family, for the three selected lines.
A line passing through the site without being one of these three
has no slot there. The map \(e\) is injective on vertices.
For a nonzero displacement from a vertex, at least one of its incident
families has all slopes strictly to one side of the displacement
direction, interpreted using the preceding sign test. Its count changes
strictly. Thus all vertices have distinct integer coordinates in an
\(O(n)\) box.

We need a homeomorphism agreeing with \(e\) to bounded error
at these vertices. In each
count replace the indicator with half weight at zero by
\[
 F((y-mx-h)/\epsilon)
\]
for a line \(y=mx+h\), where \(F\) is a smooth sigmoid with positive
derivative, limits \(0,1\) and \(F(0)=1/2\). Denote the resulting map
by \(E\). It is injective by the same sign argument. Its Jacobian has
strictly negative determinant by Cauchy--Binet, since the three weights
\[
 g_{\mathcal A}=(1,0),\qquad g_{\mathcal B}=(0,-1),\qquad
 g_{\mathcal C}=(-1,-1)
\]
have negative ordered pair determinants, whereas the normals \((-m,1)\)
have positive ordered pair determinants. The image is the interior of
the zonotope obtained by adding one segment \([0,2g]\) for each line
of weight \(g\). To check this, take any sequence tending to infinity
along a limiting direction. All summands tend to their designated
endpoints except possibly the one from a parallel line. The endpoint
choices change at most once in the slope order. Such a sum lies on the
boundary of the zonotope, since the three weights occur in order in an
open semicircle. In the family containing a break one takes a supporting
functional zero on that weight. This proves properness into the interior,
so the open image is also relatively closed there. We can choose
\(\epsilon\) separately in each finite arrangement so that
\begin{equation}\label{eq:chart-close}
\max_{q\text{ a vertex}} |E(q)-e(q)|\le 1 .
\end{equation}
This uses only pointwise convergence as \(\epsilon\to0\) on a
finite set.

Call the \(E\)-image of a physical line its track, oriented by increasing
physical \(x\). In the counting plane, write \((z_1,z_2)\) for the
coordinates. Along tracks of the three families, respectively, the
linear functionals that are strictly increasing are
\[
 l_{\mathcal A}=z_2,\qquad l_{\mathcal B}=z_1,\qquad
 l_{\mathcal C}=z_1-z_2.
\]
This follows by checking the two other families in each count.
Along the slots of any one line in physical order, the same
functional on their integer positions increases by at least one
at every step. The counts in the other two families are monotone
along the line. In each of these counts an incident line at the
first endpoint has changed its contribution strictly by the second
endpoint.
For each segment between consecutive slots on a line, put \(h\)
equal to one plus the ceiling of the arclength of its image under
\(E\). It bounds the diameter of the continuous piece, and the
integer displacement is at most \(h+2\). The full track has length
\(O(n)\), since each smoothed summand is monotone with variation
at most one in its own family count along the physical line.
Hence the sum of \(h\) over all
segments on all lines is \(O(n^2)\), including the cost of rounding.

Consequently Corollary~\ref{cor:windows} applies in the integer
coordinates. For each line join its marked sites in their order along
the line. Each other line contributes monotonically to one of the three
counts, with total variation at most one, so a path has length \(O(n)\).
The strictly increasing integer functional of the family gives \(O(m)\)
sites of that line in every radius-\(m\) disk for \(m\ge1\).
For the three labels of each mark we use the three slope blocks,
irrespective of any additional lines at the same vertex.

\subsection{A lattice limit and straightness on large scales}

Translate the integer coordinates by a uniform integer vector in a
square of side \(O(n)\) containing the vertices, using this vector as
the new origin. Pass to a lattice-stationary subsequential limit.
We spell out the information retained in this step. At a lattice
point record whether it is a vertex. If so, record in each of
its three slots the integer displacements to the preceding and
following slots of the same line, using an end symbol where needed.
The target slot is specified by the family. Also record \(h\) for
the outgoing piece. Use one-point compactifications
of the countable ranges of the displacements and bounds. In the limit
infinite displacements or bounds have probability zero by the sum
estimate above, and the bounds have finite first moment. There are only
\(O(n)\) ends of finite paths, so almost surely each limiting path
is bi-infinite. All finite consistency conditions hold by construction.
The expected marked density is positive. Indeed we sample
from a square of area comparable with \(n^2\) and retain
\(\gg n^2\) vertices. The boundary of the chart
has perimeter \(O(n)\), so a fixed-width neighborhood of it has
probability tending to zero. Consequently a finite pattern containing
a vertex and having positive limiting probability can be realized
with any prescribed fixed margin inside the chart. To see this,
discard translations with the root close to the boundary, taking
the width larger than the pattern size plus the requested margin
and the error in \eqref{eq:chart-close}. A realization containing
the vertex must then be on the interior side. Any pattern chosen
in a typical nonempty configuration can be enlarged to include a
vertex.

At each integer center \(z\) include one further list of integers.
For dyadic \(m\ge1\) let \(F_m(z)\) be the maximum number of marked
sites in \(B(z,m)\) carried by a single geometrically irreducible real
cubic. This number concerns the labels in the original realization.
Each entry has finite range by lattice packing. These entries are recorded
jointly with the path information, so may also be prescribed at finitely
many centers and radii on transfer back to finite arrangements.
By Corollary~\ref{cor:windows}, in the limit
\[
             \PP(F_m(0)\ge\theta m^2)\ll_\theta m^{-1/2}.
\]
Here we took \(n\to\infty\) at fixed \(m\). By summation for positive
rational \(\theta\), almost surely
\begin{equation}\label{eq:vanish}
                  F_m(0)=o(m^2)\qquad(m\to\infty\text{ dyadically}).
\end{equation}
The same is true on almost every ergodic component. We do not need
to give a geometric meaning to a cubic in the limit.

Take a lattice-ergodic component with positive marked density and finite
first moment of the sum of the local bounds, on which
\eqref{eq:vanish} holds almost surely. We use this component
for the rest of the counting-plane argument. Condition on having
a vertex at zero. In each fixed family, moving the root to the
successor of its slot preserves this law. Indeed, partition by the
successor displacement and use translation invariance on each event.
In the translated picture this specifies the reverse predecessor
displacement, and each vertex has exactly one predecessor in this
family. The shift is invertible.

Its displacement is integrable. By Birkhoff's theorem,
almost surely, in both directions along the path,
\begin{equation}\label{eq:path-velocity}
 z_j=z_0+jv+o(|j|),\qquad l_{\mathcal I}(v)\geq1
 \quad (\mathcal I\text{ the path family}).
\end{equation}
Also \(h_j=o(|j|)\) by integrability and the first Borel--Cantelli
lemma.

These statements hold at every marked vertex by countability.
The velocity \(v\) and its direction \(d=v/|v|\) are unchanged by
moving the root along the path. Each step visits another marked
site by the choice of the recorded vertices.

We record some details about using these assertions in finite
arrangements. Write \(B(z,r)\) for a disk in the counting plane.
For a fixed \(L\) and small fixed \(\tau>0\), call the path at a
marked vertex \(z\) accurate at radius \(r\) if
\begin{equation}\label{eq:path-accurate}
 \max_{|j|\leq Lr}\bigl(|z_j-z-jv|+h_j\bigr)\leq \tau r .
\end{equation}
For every such \(L,\tau\) a typical path is accurate at all sufficiently
large radii. In a finite realization, with the same integer
translation applied to both charts, a point \(u\) on the smooth
piece starting at the \(j\)th vertex \(q_j\) satisfies
\[
 |u-(z+jv)|\le h_j+|E(q_j)-z_j|+|z_j-z-jv|\le 1+\tau r
\]
for \(|j|\le Lr\). Thus we also control all crossings between
consecutive slots. Here one may restrict to
\(|v|\) bounded by a fixed constant, as we will when selecting witnesses.
By increasing \(L\), the path reaches beyond any fixed prescribed
multiple of \(r\) in its monotone coordinate on either side.
Consequently every part of the actual track in that test box is
accounted for, even when the original line extends much farther.
Two slots of one actual line in the same \(r\)-box are necessarily
\(O(r)\) steps apart. Thus recording those steps also resolves any
question about which line labels coincide.

For a finite list of open direction intervals with positive marked
frequency, one may choose a speed bound and a deterministic \(r_0\)
such that in each interval a positive frequency of marked slots satisfy
the speed bound and \eqref{eq:path-accurate} for all \(r\geq r_0\).
Apply the spatial ergodic theorem to these selected slots, with all
their properties computed in the limiting configuration. It follows
that about a typical lattice center, at all sufficiently large dyadic
scales \(r\), each disk of radius \(\tau' r\) in \(B(z,Cr)\)
contains such a witness of each specified type, for any fixed
\(C,\tau'>0\). A finite net of disks of half that radius suffices. The ergodic theorem
applies to these displaced disks as well, since the sets are dilates
of fixed disks, forming tempered F\o lner sequences on dyadic scales.
We will use this observation also for positive-density sets of marked
vertices other than the witnesses. The lower threshold is almost surely
finite, hence bounded by a deterministic constant outside a set of as
small probability as desired. We can impose any finite list of these
tests simultaneously. We will also use that in a box of side \(O(R)\)
all but \(o(R^2)\) marked slots satisfy \eqref{eq:path-accurate} at
scale \(R\) with tolerance tending sufficiently slowly to zero, in
probability. This follows from stationarity and dominated convergence
applied to the exceptional proportion.

To transfer the tests, first select the limiting configuration on
a finite window and specify the finitely many paths and scales to be
tested. Enlarge the window to contain the required steps and transfer
the discrete pattern, including the bounds \(h\), to a sufficiently
large finite realization. This is legitimate almost surely because the
original limiting measure is supported on realizable finite patterns,
a property inherited by almost every ergodic component. The velocities
from the limiting configuration serve as annotations for the finitely
many tests. We need no continuity of their definition under local limits.
For an increasing sequence of windows we use this construction separately
at each stage.

\subsection{Coincident directions and the atomic case}

For clarity we treat directions here projectively, identifying antipodal
directions. At almost every marked vertex the three path directions are
distinct. To see this, first restrict to marked vertices for which the
three speeds are bounded by a fixed constant. Letting the constant
increase exhausts the vertices up to null sets. In an \(R\)-box
impose in addition
accuracy at scale \(R\) with small tolerance \(\tau\) and a sufficiently
large fixed \(L\). There are \(O(R)\) different selected tracks,
since the first \(\lfloor R\rfloor\) steps of each give that
many distinct marked vertices in a larger box containing \(O(R^2)\)
lattice points, each with just three slots. If two of these tracks meet in the original
box with predicted directions within \(\tau\), their relevant pieces
lie in a common strip of width \(O(\tau R+1)\). For a fixed first
track, all possible partners have \(\gg R\) marked vertices in that
strip in the larger box. It contains \(O(\tau R^2+R)\) lattice points,
each with at most three slots. Thus there are \(O(\tau R+1)\)
possible partners. Each pair crosses at most once. Taking \(R\) large
and then \(\tau\) small proves the assertion, by the density estimates
above. The same argument shows that for any fixed common predicted
direction, the selected tracks of that direction give \(o(R^2)\)
pair crossings in a fixed enlargement of the box, if the tolerance
tends sufficiently slowly to zero. This last count includes crossings
which are not vertices of the recorded system.

Suppose a positive density of marked vertices have all three directions
in the respective sets of atoms of the marked direction laws.
Fix a triple of distinct such directions occurring with positive density,
and impose a uniform upper speed bound, still with
positive density. Choose a large fixed dyadic \(M\). Retain vertices at which
the three paths are accurate on scale \(M\), with tolerance sufficiently
small in terms of the three angles and with a sufficiently large fixed
enlargement. A positive density bounded below independently of \(M\)
survives for all sufficiently large \(M\). On the much larger scale
\(R\), impose also accuracy with tolerance tending slowly to zero.
Transfer to a finite arrangement, including \(F_{2M}(z)\)
at every center of the large box. Keep \(M\) fixed and take \(R\) arbitrarily large. A positive fraction of the \(M\)-squares
tiling the \(R\)-box have \(\gg M^2\) retained marks. Since \(M\) is
fixed as \(R\) tends to infinity, the \(o(R^2)\) same-direction crossings
affect a vanishing fraction of these squares even when the squares
are enlarged by a fixed large factor.

Consider any unaffected dense square. Each family has \(O(M)\) tracks
selected at its retained sites, since each uses \(M\) marked slots in
a fixed enlargement by accuracy and the speed bound. In a large
concentric disk, pieces of these tracks of the same family are disjoint,
with endpoints on a pair of narrow opposite arcs prescribed by the
common direction. The three pairs of arcs are disjoint and alternate
pairwise. More explicitly, take the piece between the first exits in
either direction from a retained site. The tube bound and monotonicity
in \(l_{\mathcal I}\) ensure that all its selected sites in the small square lie in
that piece, since all the points between two such sites stay within a
fixed multiple of \(M\) of the square. The exit arcs are as narrow as
required by choosing the disk large, then the tolerance small. One may
perturb the radius to avoid all pair crossings and tangencies.
Ordering each family by the endpoints on one of its arcs, a track
of another family meets the ordered tracks monotonically. Indeed the
arcs alternate, tracks of the same family are disjoint and any two
tracks cross at most once. Thus the three classes are ordered, with
the matching of intersections on each fixed track monotone in the
other two orders. Theorem~\ref{prop:ordered-fraction} applied to these
labels in the original realization shows that at least \(\theta M^2\)
of the retained triples of this square are carried by one irreducible
real cubic. Here \(\theta>0\) is independent of \(M\), for all sufficiently
large \(M\), by taking size parameter \(\lceil C M\rceil\) for a
fixed \(C\).

Every lattice center \(z\) in such a square must have
\(F_{2M}(z)\ge\theta M^2\). For each fixed \(M\), spatial ergodicity applied
to the indicator of this event shows that its probability in the chosen
component is bounded below by a positive constant independent of \(M\).
Indeed the successful squares just obtained contain a fixed positive
proportion of all centers in the large box with probability tending to
one as \(R\to\infty\). This uses all centers of each square, avoiding
any ergodicity assumption for a sublattice. This contradicts
\eqref{eq:vanish}.

In particular one family has a direction law with a nonatomic part.
In the next step we use sufficiently many distinct support directions
of this one family.

\subsection{Controlling directions on two scales}

Choose a small open arc of oriented directions carrying positive
nonatomic mass, on which the fixed monotone functional of that family
is bounded away from zero on unit vectors. Choose within it eight disjoint
small closed intervals of directions, each with positive marked
frequency in its interior. Call them cut intervals. In each gap between
consecutive cut intervals choose two further such intervals, called
witness intervals. This is done in cyclic order on the projective line.
For the last gap put both witness intervals just beyond the last cut
interval but still in the same small arc. All these choices are possible
by first choosing sufficiently many distinct support points.
Between the two witness intervals in each gap fix a small closed
angular wedge with nonempty interior and positive clearance from
both intervals. Its opposite will also be used.

We describe a test in a large counting-plane box of scale \(R\).
We will need this test also in smaller boxes of side \(r\leq R\)
inside a fixed enlargement of the large box. We may enlarge all test
regions by fixed factors and take the nets in the previous subsection
as fine as necessary. Here and below the factors depend on the chosen
direction intervals and the fixed relative distances in the tests,
and are independent of \(R,r\).

Select one actual track for each cut interval from a marked vertex
in the central \(R\)-box. Require the accuracy estimate
\eqref{eq:path-accurate} at a sufficiently large fixed multiple of
\(R\), or equivalently with sufficiently large \(L\) at \(R\).
The physical direction of that line is the corresponding \emph{cut}.
For a smaller test near a center \(z\) we require, for each witness
interval, a witness track within \(\tau' r\) of each prescribed
midpoint in the \(r\)-box, accurate at that scale. We take the
witnesses from the positive-frequency sets accurate at \emph{all}
scales above a fixed threshold. In particular every witness is required
to be accurate at scale \(R\) as well. This last condition will put
all the physical direction bounds in a single coordinate system.
In transferring the pattern it suffices to record the steps needed
at those two scales.

Let \(T\) denote the inverse of the chart \(E\), allowing translations
in the counting plane and invertible linear changes in the physical
plane. Reflect once on the physical side so that \(T\) preserves
orientation. For the family in use, take positively oriented orthogonal
coordinates in the counting plane with first coordinate proportional to
its monotone functional. Each track in this family is an oriented graph
over the first coordinate. We make two observations.
\begin{enumerate}
\item The physical directions of the cuts, and of witnesses compared
to cuts or to witnesses of other intervals, have the same order as
the indicated counting directions. To see this, compare the two graphs
on transversal sections at counting abscissae \(-L'R\) and \(L'R\).
Take \(L'\) large enough that for any two predicted directions in
different intervals the order at these sections is opposite, with a
gap \(\gg R\), uniformly over the allowed starting box. Then take
\(L\) sufficiently large to reach both sections and the tolerance
sufficiently small to preserve these strict orders. The tracks cross
exactly once, with the sign specified by that order. As \(T\)
preserves orientation, the sign is the determinant sign for the two
oriented physical lines. The orientations on all of them were chosen
in one common open semicircle, since physical \(x\) was increasing
before any change of coordinates. Thus the determinant signs specify
the asserted order, including its lift to oriented rays.
\item If \(p,q\) are in a tested \(r\)-box, with \(|p-q|\geq c_2 r\)
for a fixed \(c_2>0\) and \(q-p\) in one of the chosen wedges, then
\(T(q)-T(p)\) is in the corresponding oriented sector between
the physical cuts. Indeed, take the two witness tracks close to the
midpoint of \(p,q\). The predicted lines through the midpoint have
\(p,q\) on opposite sides, with signed distances of absolute value
\(\gg c_2 r\). The actual tracks separate these points with the same
signs. This follows by comparing the graph heights at the two
abscissae. Indeed a vertical segment joining a graph point to the
test point at the same abscissa stays inside the convex chart, meeting
the graph only at the graph point. Orientation preservation then gives
the side in the physical plane. The height estimates use the positive lower bound for the monotone functional,
the midpoint tolerance and \eqref{eq:path-accurate}. For the physical
lines this separation says that the signs of the determinants of
their oriented directions with \(T(q)-T(p)\) are those of the
corresponding counting directions with \(q-p\). The displacement
therefore lies strictly between the two physical witness directions.
Part~1 puts it between the required cuts.
\end{enumerate}
For the cyclic gap after the last cut, use the negative of the first
cut as the upper bounding ray. For an opposite wedge reverse the
displacement. These rules are unchanged under invertible linear
normalization, with the order reversed if necessary. The tests for
arbitrary midpoints follow from finitely many net disks of radius
\(\tau' r/2\) at each scale, provided \(\tau'\) and the accuracy
tolerance were chosen sufficiently small. The bounded errors in
\eqref{eq:chart-close} are harmless for \(r\) greater than a fixed
threshold.

\subsection{A bound for the cross ratios of the cuts}

We claim that after a linear normalization sending three of the eight
physical cuts to three fixed directions, all eight have angular
separations bounded below. It suffices to bound the cross ratio for
any four. Use a temporary linear normalization sending these four
directions, in their cyclic order, to slopes
\[
 0,\quad s,\quad 1,\quad \infty,\qquad 0<s<1.
\]
Choose oriented counting displacements \(w,v\) in the interiors of
tested wedges corresponding respectively to the slope sectors
\((0,s)\) and \((1,\infty)\), with both physical coordinates positive.
These sectors are available even if the four cuts are not consecutive,
by using any tested wedge in each indicated gap. The simultaneous
orientation is fixed by taking a lift of the four cuts from the
horizontal to the vertical ray. A projective linear normalization
has a linear lift, unique up to a common scalar, so the covering
semicircle and its negative are consistent with this choice.

Choose the size of \(v\) so large relative to \(w\) that \(v-w\)
is in the same tested wedge as \(v\). Next choose an integer \(N\)
so large that \(Nw-v\) is in the same tested wedge as \(w\).
These choices use only the counting directions. Write \(T=(X,Y)\)
in this normalization and let \(\Delta X(u)=X(p+u)-X(p)\)
for a common base point \(p\), and likewise for \(Y\).
The sector bounds give
\begin{equation}\label{eq:angle-chain}
 \Delta X(w)\leq\Delta X(v)\leq\Delta Y(v)
 \leq\Delta Y(Nw)\leq s\,\Delta X(Nw).
\end{equation}
The first and third inequalities use \(v-w\) and \(Nw-v\).
The same inequalities hold for increments ending at a common endpoint,
using the opposite wedges.

Scale all these displacements together so that a chain of \(2N\)
steps \(w\), with the auxiliary displacements, fits in the macroscopic
box. Each displacement tested has length at least a fixed positive
multiple of \(R\). Every step has positive \(X\)-increment.
Choose a step of maximal increment. A string of \(N\) consecutive steps
in the chain either starts or ends with this step. Applying
\eqref{eq:angle-chain} from the appropriate end gives \(1\leq sN\).
Cycling the four slopes by one place and changing slopes \(m\) to
\(1-s/m\) gives the same type of bound for \(1-s\).
There are only finitely many tests. This proves the claim, since a
collapsing pair together with two additional distinct limiting
directions would give a degenerate cross ratio.

Fix the physical normalization of three cuts. Now select three
nonadjacent tested wedges, so that the corresponding physical sectors
are pairwise transverse with a uniform lower angle. Make one fixed
linear change on the counting side so that three interior projective
directions of these wedges have representatives
\[
 H=(1,0),\qquad V=(0,1),\qquad D=(1,1).
\]
Such a change exists for any three distinct projective directions.
We can use either sign in each direction. This changes the integer
lattice to a fixed full-rank lattice and affects only fixed constants
in the tests and counts.

\subsection{Comparison of distances}

Here is the precise local consequence of the sector bounds. For any
fixed positive constants \(c_3,C_3\) one can prescribe a fixed enlarged
test box and a fixed minimum relative test distance at scale \(r\)
such that all the distances
\begin{equation}\label{eq:chart-comparison}
 |T(q)-T(p)|,\qquad p,q\in B(z,C_3r),\quad |q-p|\geq c_3r,
\end{equation}
are comparable to one common positive number. The constants are
independent of the scale and of the finite arrangement.

To prove this, use a square mesh of step \(\epsilon r\) in a sufficiently
large fixed enlargement, triangulated by \(D\). The three directions
of the sides of every triangle have images in pairwise transverse
physical sectors. Here the image of a side means the segment joining
the images of its endpoints. By the sine law, the three side lengths
are comparable. Passing across adjacent triangles makes all the mesh
lengths comparable, since the number of mesh steps is bounded in terms
of the fixed \(\epsilon\). A longer mesh leg along \(H,V\) or \(D\)
is also comparable to a mesh edge, by projection onto the bisector
of its oriented physical sector. All increments of that projection
have the same sign and are bounded below in absolute value by a fixed
multiple of the length.

The comparison extends to arbitrary legs \(q-p=tH\) of length
comparable to \(r\). Choose mesh points \(u,v\) near \(p+tD,p+tV\)
by rounding \(p\) and \(t\) to the same mesh, so that \(u-v\) is an
\(H\)-leg. The triangle with vertices \(p,u,v\) has its sides strictly
inside the three tested wedges up to signs. Therefore the physical
length from \(p\) to \(u\) is comparable to the mesh length. The
triangle \(p,q,u\) gives the same conclusion for the required leg.
The other two directions follow by the same argument, using
\(D-V=H\), \(D-H=V\), or \(H-(-V)=D\) for the two auxiliary
directions. The rounding errors stay inside the wedges by choosing
\(\epsilon\) sufficiently small.

Every displacement in \eqref{eq:chart-comparison} is a sum of two legs
in two of the three directions, each of length comparable to \(r\).
Indeed choose as a basis the two directions other than the one closest
projectively to the displacement. The two physical legs cannot cancel
by transversality. This proves \eqref{eq:chart-comparison}.
All choices of enlargement and tolerance here use only the fixed
directions and the constants in the distance range. The sector tests
are required down to the mesh step, still a fixed fraction of \(r\).

In particular, let \(Q\) be a square of side \(r\) at distance \(O(r)\)
from a tested center, with center \(p\). The image contains a disk
centered at \(T(p)\) whose radius is comparable to the image diameter.
Indeed the minimum and maximum distances from \(T(p)\) to
\(T(\partial Q)\) are comparable. The smaller is an inscribed radius,
and the larger bounds the distance to every point of \(T(Q)\), since
\(T\) is a homeomorphism. Thus
\begin{equation}\label{eq:chart-area}
 (\operatorname{diam} T(Q))^2\ll \operatorname{area}(T(Q)).
\end{equation}
The same assertion holds for disks. It also follows from
\eqref{eq:chart-comparison} that the image of any point in the middle
half of \(Q\) is at distance comparable with \(\operatorname{diam}T(Q)\)
from the image of its boundary.

\subsection{Uniform separation of the physical directions at selected sites}

Choose a positive-density set of eligible marked vertices by requiring
a uniform upper speed bound and a positive lower angle between
each pair of the three predicted directions. This is possible by
\eqref{eq:path-velocity} and the exclusion of coincident directions.

In a large working square of side \(R\), centered at zero, impose also
accuracy at scale \(R\) with tolerance tending sufficiently slowly to
zero. This loses \(o(R^2)\) eligible sites in probability. The sites
then use only \(O(R)\) different line labels, since each contributes
\(\gg R\) marked slots in a larger fixed box.

By an additional translation and common dilation on the physical side
arrange that \(T(0)=0\) and \(|T(RH)|=R\). We need the following
macroscopic tests only at finitely many fixed relative scales.
First use \eqref{eq:chart-comparison} on a large fixed enlargement of
the working square. For every point \(p\) of the square, or within
bounded distance of it, the image of \(B(p,R)\) contains the disk
of radius \(aR\) about \(T(p)\) for a uniform \(a>0\), with room to
spare.

Next we can ensure that for a fixed \(\gamma>0\) the image of
\(B(p,\gamma R)\) is contained in the disk of radius \(aR/2\)
about \(T(p)\). Here are details of uniformity in \(p\).
For a tested disk of radius \(r\) let
\(M_r=\max_{q\in B(p,r)}|T(q)-T(p)|\), attained on the boundary.
Choose \(q\) attaining \(M_{r/2}\). Continue the physical ray from
\(T(p)\) through \(T(q)\) until it next meets \(T(\partial B(p,r))\),
at \(T(q')\) say. Then \(|q-q'|\ge r/2\). The comparison
\eqref{eq:chart-comparison} at scale \(r\) gives
\(|T(q)-T(q')|\ge c_4 M_r\) for a uniform \(c_4>0\), and hence
\(M_{r/2}\le (1-c_4) M_r\). Since \(M_R\ll R\), iterating a fixed
number of times proves the
assertion with \(\gamma\) a fixed negative power of two. For each
of these finitely many scales, the required tests simultaneously for
all \(p\) follow from finite nets in a fixed enlargement of the
working square, as explained above. We also require the comparison
for one further fixed lower relative distance below.

Take \(p\) to be the actual counting-plane image of a retained mark,
which differs from its integer encoding by \(O(1)\). On each of the
six physical rays from this site along the three incident lines take
the point at distance \(aR\). Its chart preimage lies at distance
between \(\gamma R\) and \(R\) from \(p\). By the path accuracy
and the monotone-coordinate reach, each such preimage is within
\(o(R)\) of the corresponding predicted ray. In particular the sign
along the ray is correct, since the approximating path has respective
indices \(j\geq0\) or \(j\leq0\). The directions were separated in the
counting plane. Hence all six preimages are pairwise at distance
\(\gg R\) from one another, with a fixed positive implied constant.
Apply \eqref{eq:chart-comparison} at this lower relative distance.
Their physical images are also pairwise at distance \(\gg R\).
This proves a uniform lower angle at the retained marks. In choosing
the tests there is no dependence of \(a\) on \(\gamma\), nor of either
on the last comparison.

\subsection{Preserving density at bounded physical scale}

We now choose many of the retained marks with uniform physical
separation. Fix the finite list of witness tests used for
\eqref{eq:chart-comparison} and \eqref{eq:chart-area} on a square
of side \(r\) within distance \(5r\) of a tested center. All these
tests, including their enlargements, have absolute scale factors
once the initial direction intervals are fixed.

In the lattice model call a center good if at every dyadic scale
\(r\geq K\) the required witnesses exist around this center, and the
central quarter of each such square contains \(\gg r^2\) eligible
vertices. For this last condition use eligibility \emph{before}
the additional accuracy requirement at scale \(R\). The witnesses
are from the fixed positive-frequency sets accurate at all sufficiently
large scales with fixed deterministic threshold. This ensures their
comparison with the physical cuts at scale \(R\), even at the
smallest tested squares. Use the original lattice centers after the
fixed linear change of coordinates.

To summarize the order of choices, first fix the direction intervals,
the wedges and the finite chains for the cross ratios. The chain bounds
give angular constants for the physical sectors. Next fix the mesh
tests and the eligibility bounds, then the finite number of halvings
and the last angle test. All of these specify only finitely many
relative sizes. We can now fix the common enlargement for the graph
comparisons, the required path lengths, and sufficiently small errors
for accuracy and midpoint selection. Finally choose the threshold for
the positive-frequency witness sets, and only after that choose \(K\).

Given \(\eta>0\), a deterministic dyadic \(K\) can be chosen so
that the probability of a bad center is less than \(\eta\), by
the spatial ergodic theorem and the finite nets described above.
The eligible density lower bound is fixed before \(K\) is chosen.
Take \(R\) tending to infinity through dyadic multiples of \(K\).
In a typical working square at most a \(2\eta\) fraction of lattice
centers are bad. The macroscopic tests, including those for the
angle estimate, hold with probability tending to one, and the
additional accuracy requirement removes \(o(R^2)\) sites in
probability. We may therefore choose a realization satisfying all
these conditions. Also require \(F_{A R}(0)=o(R^2)\) for a fixed
dyadic \(A\) large enough that the working square is contained in
\(B(0,AR)\) in the original counting coordinates. This is possible by
\eqref{eq:vanish}, taking the error to zero sufficiently slowly.
At this point we use only the tests at finitely
many scales up to \(R\) and transfer the pattern to a finite arrangement
together with this single window entry. The extra scale-\(R\) comparisons of all witnesses with
the cuts involve only a fixed enlargement of the working square,
independently of \(K\). The physical normalization is made once
for the entire square.

Subdivide the working square dyadically, dividing every square
containing a good center down to side \(K\), and stopping earlier
when a square contains no good center. Each terminal square \(Q\)
of side \(d_Q\) either contains a good center or has one in its
parent. The comparison estimates therefore apply at scale \(d_Q\)
to all the terminal squares, including those without a good center.
Their interiors are disjoint and the working square has image of
diameter \(O(R)\). Writing \(D_Q=\operatorname{diam}T(Q)\), we obtain
\begin{equation}\label{eq:chart-upper}
 \sum_Q D_Q^2\ll R^2
\end{equation}
by \eqref{eq:chart-area}. The images of the boundaries have area zero
since \(T\) is a smooth local diffeomorphism. On each horizontal
segment across the working square the images of the endpoints have
distance \(\gg R\) by the macroscopic comparison. Bound that distance
by the sum of image diameters of the squares traversed, and integrate
in the vertical coordinate to get
\begin{equation}\label{eq:chart-lower}
 \sum_Q d_QD_Q\gg R^2 .
\end{equation}

The total area of terminal squares without a good center is
\(O(\eta R^2)\), since each contains a number of lattice points
comparable with its area for large \(K\). By Cauchy--Schwarz and
\eqref{eq:chart-upper} their contribution to
\eqref{eq:chart-lower} is \(O(\sqrt{\eta}R^2)\).
Take \(\eta\) sufficiently small. All comparison constants used here
are independent of \(K\) and \(\eta\). The remaining squares have
side \(K\). Those with \(D_Q\) less than a sufficiently small fixed
multiple of \(K\) also contribute too little. A second application
of Cauchy--Schwarz gives
\[
 \#\{Q\text{ terminal with a good center and }D_Q\gg K\}
 \gg R^2/K^2 .
\]

Each of these squares has \(\gg K^2\) eligible marks in its central
quarter. Even allowing for the \(o(R^2)\) discarded at the macroscopic
accuracy step, we can take one retained mark in each of
\(\gg R^2/K^2\) such squares. Its actual chart location lies in the
middle half by \eqref{eq:chart-close}, for \(K\) large enough. Its
physical distance from the image of the square boundary is \(\gg K\).
The selected physical sites are thus uniformly separated. Since \(K\)
is now fixed, we have \(\gg R^2\) selected sites in a physical disk
of radius \(O(R)\), the angles at them are uniformly separated, and
they use \(O(R)\) lines.

All selected marks lie in the tested counting disk of radius \(AR\).
Thus in their original realization no irreducible real cubic carries
more than \(o(R^2)\) of the selected triples. This proves
Proposition~\ref{prop:geometry}.

\section{Ordering by slopes and intercepts}\label{sec:slope}

A \emph{simple} line process here means that distinct labels denote
distinct geometric lines. Additional unmarked lines through a marked
site are allowed. Stationarity and ergodicity are for the whole
\(\R^2\) translation action on the joint law, including all marks.

For a locally finite arrangement of labelled Euclidean lines with
marked triple sites, let \(\mathcal E\) denote the following event.
There exist \(\delta>0\), \(C<\infty\) and \(r_0<\infty\) such that for
every integer \(r\ge r_0\), the disk \(B(0,r)\) contains at least
\(\delta r^2\) marked sites forming an ordered system on at most
\(Cr\) labels per class. The orders, the subsystem and even its tripartition may depend on
\(r\). In applying this property a tripartition need not agree with
any earlier assignment of roles. We call this the \emph{macroscopic order property}.

This event is measurable by using rational constants and testing finite
incidence patterns in each disk. It is translation invariant since,
after any fixed translation, we can use the old disk of radius
\(\lfloor r/2\rfloor\) for large \(r\), decreasing \(\delta\) if
necessary. Failure of \(\mathcal E\) persists under deleting lines
or sites and under adding decorations. Consequently almost sure
failure persists on almost every ergodic component after such operations.

\begin{lemma}\label{lem:tie-order}
Consider a linear tripartite system of concurrent triples of lines.
The lines are distinct within each family, with slopes in three
pairwise disjoint intervals in a finite slope chart. Give each line
a real value determining its slope within its family. Suppose the
value triples of the sites satisfy
\[
                 z=f(x,y)
\]
for a \(C^1\) function on a rectangle, with each partial derivative
of fixed strict sign. Then the system is ordered.
\end{lemma}

\begin{proof}
At a fixed value in any one role, a comparison in the other two
roles is either a tie in both or a strict comparison in both.
Write \(\alpha,\beta\) for the signs of \(f_x,f_y\), respectively.
The signs relating the two strict comparisons in the three links are
\[
             \sigma_1=\beta,\qquad \sigma_2=\alpha,\qquad
             \sigma_3=-\alpha\beta .
\]
In a tie, the slopes \(s_1,s_2,s_3\) are the same in the two triples.
Concurrence gives the intercept relation
\[
 (s_2-s_3)b_1+(s_3-s_1)b_2+(s_1-s_2)b_3=0 .
\]
Its coefficient signs are fixed throughout the slope intervals.
Thus the three link signs \(\tau_i\) for the intercept orders are
fixed, with \(\tau_1\tau_2\tau_3=-1=\sigma_1\sigma_2\sigma_3\).
Choose \(\epsilon_i\in\{-1,1\}\) with
\(\epsilon_j\epsilon_k=\sigma_i\tau_i\) for
\(\{i,j,k\}=\{1,2,3\}\). The product identity ensures consistency.
Order each family lexicographically by value and then by
\(\epsilon_i b_i\). These are total orders since the value determines
the slope, and every link now has its prescribed sign \(\sigma_i\).
\end{proof}

\begin{lemma}\label{lem:slopes}
Consider a sequence of linear tripartite systems on \(O(n)\)
vertices per class with \(\gg n^2\) edges, where \(n\to\infty\).
Each vertex represents a line in the real plane, with distinct lines
within each class. Each edge represents a concurrence of three lines
of distinct slopes. Suppose the slopes are in a fixed compact
interval and their counting measures in each class, divided by \(n\)
and counting multiplicities, converge weakly to atomless measures.
Suppose that for a fixed nonzero real polynomial \(P\) the slopes
\(s,t,r\) of every edge satisfy
\[
                 P(s,t,r)=0.
\]
Then there exists \(\delta>0\) such that every sufficiently late
member of the sequence has an ordered subsystem of at least
\(\delta n^2\) edges.
\end{lemma}

\begin{proof}
Otherwise pass to a subsequence on which the largest ordered
subsystem has \(o(n^2)\) edges. Retain a positive proportion of the
edges on which a single irreducible factor of \(P\) vanishes, passing
to a further subsequence to fix the factor. Write \(P\) for this
factor. The counting measures on slope triples of the retained edges,
divided by \(n^2\), have a nonzero weak limit along a subsequence.
Each pair projection is dominated by the product of the corresponding
slope limits by linearity. Such a product gives mass zero to the zero
set of any nonzero bivariate polynomial, since apart from finitely many
values of one variable the fibre in the other is finite. It follows
that \(P\) depends on all three variables.

The three partial derivatives of \(P\) are nonzero almost everywhere
for the limiting edge measure. For example the resultant in \(r\) of
\(P\) and \(\partial_r P\) is a nonzero polynomial in \(s,t\) by
irreducibility, Gauss's lemma and characteristic zero. Its zero set
has zero mass for the corresponding pair projection.
Take a point in the support outside these exceptional sets and the
pairwise diagonals, which are also null. The implicit function theorem
gives an open box around it with disjoint coordinate intervals, in which
the surface is a graph \(r=f(s,t)\) with both partial derivatives of fixed
strict signs. We may take \(f\) defined on the whole base rectangle by
shrinking the box. The box contains \(\gg n^2\) retained edges for all
large \(n\) along the subsequence by weak convergence. Apply
Lemma~\ref{lem:tie-order} with slope as the value. Its conclusion
contradicts the choice of subsequence.
\end{proof}

\begin{lemma}\label{lem:twoatoms}
Let a stationary ergodic simple line arrangement with marked triple
sites have finite mean line count on compact sets and finite positive
site intensity. The lines at a marked site have distinct directions,
and the marked triples form a linear system. If two fixed directions
occur together on a positive-intensity subfamily of marks, then
\(\mathcal E\) holds almost surely. In fact, the remaining direction
at such marks belongs almost surely to the atoms of the direction
measure of the lines.
\end{lemma}

\begin{proof}
Make the two specified families vertical and horizontal by a linear
change of coordinates. If the third direction is outside the atoms
of the line direction measure at a positive intensity of these marks,
restrict it further to \(1/C\le |m|\le C\) for some fixed \(C\),
writing the third lines as \(y=mx+b\).

For a typical sample, the vertical and horizontal offsets in
\([-R,R]^2\) give sets \(X,Y\) of size \(O(R)\). Indeed, every line
meeting the square contributes arclength \(\gg R\) in the disk of
radius \(3R\), where total arclength is \(O(R^2)\) by spatial
ergodicity. The third lines meeting the square have
\(|b|\le(1+C)R\). Take the set \(L\) of all lines with the
restricted diffuse directions in this entire intercept strip,
including those missing the square. Their empirical measures satisfy
\[
 R^{-1}\sum_{(m,b)\in L}\delta_{(m,b/R)}\longrightarrow
      \nu(dm)\,d\beta,\qquad |\beta|\le 1+C,
\]
where \(\nu\) is atomless. To see this, apply the spatial ergodic
theorem to arclength with the direction recorded, scaling the plane
by \(1/R\) and dividing unscaled arclength by \(R^2\). The limit is
area times the length intensity measure on the restricted slopes.
For a continuous compactly supported test of \((m,\beta)\), evaluate
it at \((m,y-mx)\) in the scaled plane and multiply by
\(\phi(x)/\sqrt{1+m^2}\), with \(\phi\) continuous of compact support
and integral one. Integrating along each line gives the stated
convergence with the length intensity divided by \(\sqrt{1+m^2}\).
The boundaries of the intercept strip are null in the limit.

In particular \(|L|=O(R)\), and every affine line in parameter
space contains \(o(R)\) of the points \((m,b)\) of \(L\), uniformly.
Otherwise after rescaling there would be a convergent subsequence of
affine lines meeting the fixed compact parameter rectangle. Every
closed neighbourhood of their limit would have limiting mass bounded
below, whereas the product measure gives every affine line mass zero.

We give an elementary incidence argument. For fixed \(c,C'>0\), a
Cartesian product of two real sets of size at most \(C'N\) admits only
\(O_{c,C'}(N)\) invertible affine maps whose graphs contain at least
\(cN\) of its points, for \(N\) sufficiently large. Indeed, on each
such graph the points occur monotonically in both coordinate orders.
The sum of the absolute index gaps of successive points in the two
orders is at most \(2C'N\). Hence \(\gg_c N\) successive pairs have
both gaps at most \(8C'/c\). Only \(O_{c,C'}(N^2)\) such pairs are
available, each determining its graph.

View \(L\) as a subset of the group of invertible affine maps, with
multiplication given by composition. Put \(B_g=g(X)\cap Y\).
The restricted marks give \(\sum_{g\in L}|B_g|\gg R^2\) by spatial
ergodicity. Cauchy--Schwarz on \(Y\) gives
\(\sum_{g,h\in L}|B_g\cap B_h|\gg R^3\).
Thus for \(\gg R^2\) pairs \(g,h\) the intersection has size
\(\gg R\). Join these pairs in a bipartite graph on two copies of
\(L\). For each edge \(g,h\) the map \(g^{-1}h\) takes \(\gg R\)
elements of \(X\) into \(X\), so there are only \(O(R)\) possible
edge values by the Cartesian product bound.

There is a subset \(A\subseteq L\) of size \(\gg R\) with
\(|A^{-1}A|\ll R\). Indeed, the graph argument in the proof of
Lemma~\ref{lem:dense-vectors} gives a set \(A\) of \(\gg R\) first-side
vertices such that every \(g,g'\in A\) are joined by \(\gg R^3\)
walks \(g,h,z,h',g'\). Along such a walk
\[
      g^{-1}g'=(g^{-1}h)(z^{-1}h)^{-1}(z^{-1}h')({g'}^{-1}h')^{-1}.
\]
For fixed endpoints the four edge values recover the walk, so
counting the \(O(R^4)\) possible quadruples proves the bound.

Write \(r(p)\) for the number of representations \(p=y x^{-1}\)
with \(x,y\in A\). Since \(y x^{-1}=y'{x'}^{-1}\) is equivalent
to \({y'}^{-1}y={x'}^{-1}x\), Cauchy--Schwarz gives
\[
           \sum_p r(p)^2\ge |A|^4/|A^{-1}A|\gg R^3.
\]
For sufficiently small fixed \(\delta>0\) the symmetric set
\(P=\{p:r(p)\ge\delta R\}\) contains the identity and has size
\(\asymp R\), using \(\sum r(p)=|A|^2\) and \(r(p)\le |A|\).
For every fixed \(k\ge1\) we have \(|P^k|\ll_k R\). Indeed, fixing
one word for each product and representing its letters as above gives
\[
 p_1\cdots p_k=y_1(x_1^{-1}y_2)\cdots(x_{k-1}^{-1}y_k)x_k^{-1}.
\]
For the fixed word the displayed factors recover all representations
successively, starting with \(x_1=p_1^{-1}y_1\). Thus each product
uses at least \((\delta R)^k\) distinct tuples of factors out of
\(|A|^2|A^{-1}A|^{k-1}=O_k(R^{k+1})\).

Let \(S\) be the set of slopes of \(P\), and put
\(T=\{t\in\R:(u\mapsto u+t)\in P^2\}\). Taking quotients within a largest
slope class gives \(|T|\gg R/|S|\). The number of translations in
\(P^6\) is at most \(|P^7|/|S|\ll |T|\), by multiplying them by
one element of \(P\) per slope. Conjugation by an element of slope
\(s\) multiplies translation parameters by \(s\). Consequently
\[
                   |T+sT|\ll |T|\qquad (s\in S).
\]
For each \(s\) the grid \(T\times T\) is therefore covered by
\(O(|T|)\) lines of slope \(-s\). Of these, \(\gg |T|\) contain
\(\gg |T|\) points each, since none contains more than \(|T|\).
When \(|T|\) is sufficiently large, the Cartesian product bound gives
\(|S|=O(1)\). If \(|T|\) is bounded and two elements of \(P\) do
not commute, their commutator is a nonidentity translation in \(P^4\).
Its conjugates by \(P\) give \(|S|\) different translations in
\(P^6\), again bounding \(|S|\).

In either case \(\gg R\) elements of \(P\) have a common slope.
In the remaining abelian case all elements are translations or they
share the unique fixed point of an element of slope different from
one. Thus in every case \(\gg R\) elements of \(P\) lie on an affine
line in parameter space. Each has at least \(\delta R\) choices of
\(x\in A\) with \(p x\in A\). Some fixed \(x\) works for \(\gg R\)
of these elements. Right composition by \(x\) acts by an invertible
linear map on parameters, so an affine line contains \(\gg R\)
elements of \(A\subseteq L\), a contradiction.

By countability some fixed triple of directions therefore occurs
on a positive-intensity subfamily. In the original disks of radius
\(R\) there are almost surely \(\gg R^2\) of these marks on \(O(R)\)
lines for every sufficiently large \(R\). Rotate to make the three
directions finite and order each family by intercept. The concurrence
equation has constant nonzero coefficients on these families, giving
\(\mathcal E\).
\end{proof}

\section{Ordered systems in many Euclidean disks}
\label{sec:euclidean-abundance}

\begin{lemma}\label{lem:stationary-abundance}
Let a stationary ergodic simple Euclidean line arrangement have
finite expected line count on compact sets and positive intensity
of uniformly separated marked triple sites. Suppose the three
directions at each mark are uniformly separated. Then the macroscopic
order property \(\mathcal E\) holds almost surely.
\end{lemma}

\begin{proof}
By invariance and ergodicity, otherwise \(\mathcal E\) fails almost
surely. This is the hypothesis used in Sections~\ref{sec:core}
through~\ref{sec:finish}. It persists on passing to subsystems and
stationary extensions, including almost every component in each
ergodic decomposition. The fixed-coefficient relation at the end of
Section~\ref{sec:finish} gives \(\gg R^2\) ordered sites on \(O(R)\)
labels in \(B(0,R+k)\) for all sufficiently large \(R\), with \(k\)
fixed. Taking \(R=\lfloor r/2\rfloor\) gives \(\mathcal E\), a
contradiction.
\end{proof}

The next step gives constants uniform in a disk radius that can be
chosen arbitrarily large \emph{after} taking a subsequence of the
finite arrangements.

\begin{lemma}\label{lem:euclidean-abundance}
Consider a sequence of finite Euclidean arrangements with size
parameter \(R\to\infty\), having \(O(R)\) lines and \(\gg R^2\) marked
triple sites in a disk of radius \(O(R)\). Suppose the sites are
uniformly separated and the three directions at each marked site
are uniformly separated. Choose a uniform center in a square of side
\(AR\) containing the disk with a margin of order \(R\), with \(A\)
fixed. After passage to a subsequence there are constants
\(\delta,p>0\), \(C<\infty\) and \(r_0\) with the following property.
For each fixed integer \(r\ge r_0\), in all sufficiently late members
of the subsequence the disk of radius \(r\) about the random center
has probability at least \(p\) of containing an ordered system of at
least \(\delta r^2\) marked sites on at most \(Cr\) labels per class.
In particular there are \(\gg R^2/r^2\) pairwise disjoint such disks.
\end{lemma}

\begin{proof}
Retain just the indicated sites. Translate the sampled center to
the origin. For each fixed \(u>0\), the expected count of lines
meeting the disk of radius \(u\) is \(O(u)\), by summing the relative
areas of strips of width \(2u\) over the \(O(R)\) lines. The expected
count of sites in the unit disk is bounded below, and local site
counts are uniformly bounded by separation. The laws are
asymptotically invariant under every fixed translation.

Give the lines independent uniform labels in \([0,1]\). Use counting
measures on the space of unoriented lines times the label interval,
jointly with counting measures on the plane of sites times triples
of labels, recording the three labels in increasing order. The
expected counts on each compact window are bounded, so the laws are
tight for vague convergence. Indeed one can bound the counts on
a compact exhaustion by Markov's inequality with summable error
probabilities, and apply diagonal compactness on these windows.
Pass to a stationary subsequential limit. Finite first moments for
line counts follow by testing with continuous compactly supported
majorants. The positive intensity of marks persists by the local
uniform bound on site counts.

In this limit, line labels are almost surely distinct, even on
coincident geometric lines. For example, in a slightly enlarged window
first exclude counts above \(N\) at a cost \(O(1/N)\) in probability.
The chance of two labels within \(\varepsilon\) there in the finite
arrangement with count at most \(N\) is \(O(N^2\varepsilon)\).
Using an open enlarged window, the event of a pair at label distance
strictly below \(\varepsilon\), counting multiplicities, is open for
counting measures. The bound therefore passes to the limit. Let
\(\varepsilon\) decrease to zero and then \(N\) tend to infinity.
Every line recorded at a site remains incident to that site in the
limit, since lines through a bounded region range over a compact
set after taking the closure of the region. The angle and site
separations also persist. In particular any two labels used together
in a triple identify lines with a unique intersection.

Give the limiting lines fresh independent uniform marks in \([0,1]\).
From each group of coincident lines retain the one with smallest
fresh mark and discard sites using discarded lines. This is a
stationary thinning. Conditionally on the original process each site
survives with probability \(1/(k_1k_2k_3)>0\), where \(k_i\) are
the finite multiplicities of its three distinct geometric lines.
Thus the simple process still has positive site intensity. A set of
ergodic components of positive probability has positive site intensity
and finite expected line count on compact sets. Apply
Lemma~\ref{lem:stationary-abundance} to these components.
Consequently \(\mathcal E\) has positive probability for the thinned
law and hence for the unthinned law on the original labels.

By a countable union, for some integer \(j\ge1\) the event that
\emph{every} integer \(s\ge j\) admits in \(B(0,s)\) an ordered
system with at least \(s^2/j\) sites on at most \(js\) labels per
class has probability \(q>0\) for the unthinned law. Fix
\(r\ge 2j+2\) and set \(s=\lfloor r/2\rfloor\). In an almost surely
convergent coupling, a witness in the limiting disk of radius \(s\)
occurs in the approximating disks of radius \(r\) eventually. Indeed,
choose a continuity window of radius strictly between \(s\) and
\(r\) and disjoint label intervals isolating its finitely many line
labels. Convergence gives one approximating line in each such interval
in this window. The prescribed sites persist with the corresponding
labels, so a repeated label is represented by the same line throughout.
The orders are transferred on labels and require no convergence of
the orders themselves.

By Fatou's lemma the lower limit of the probability of such a witness
at a uniform center is at least \(q\). The existence of the ordered
system in each finite arrangement is independent of its auxiliary
random labelling. Thus for all sufficiently large \(R\) the desired
bound holds with \(p=q/2\), \(\delta=1/(9j)\) and \(C=j\). Choose
a maximal set of admissible centers at mutual distances greater than
\(2r\). Their disks of radius \(2r\) cover a set of area at least
\(pA^2R^2\), so there are at least \(pA^2R^2/(4\pi r^2)\) of them.
Their disks of radius \(r\) are disjoint, as required.
\end{proof}

\begin{corollary}\label{cor:euclidean-cubic}
In the finite setting of Lemma~\ref{lem:euclidean-abundance},
suppose the marked triples are tripartite and the labels are
realized by distinct real projective points with at most \(b_0\)
on any line, for a fixed integer \(b_0\ge3\). Suppose each marked
triple is collinear in this realization, with distinct supporting
lines for distinct marked triples. Then for every sufficiently late
member of the sequence some irreducible real cubic in this
realization carries \(\gg R^2\) marked triples.
\end{corollary}

\begin{proof}
Otherwise restrict to a subsequence on which the largest such count
is \(o(R^2)\). Apply Lemma~\ref{lem:euclidean-abundance} and fix
its constants on a further subsequence. For each sufficiently large
fixed integer \(r\), the ordered subsystem on the event of probability
at least \(p\) meets the hypotheses of
Theorem~\ref{prop:ordered-fraction} with size parameter
\(\lceil Cr\rceil\) and density at least \(\delta/(C+1)^2\).
Hence there is a fixed \(\theta>0\), independent of \(r\), such
that the random disk has probability at least \(p\) of containing
\(\theta r^2\) or more marked sites carried by one irreducible cubic.
This application uses the original finite realization of the labels.

Use the three original classes for the labels in
Corollary~\ref{cor:windows}. Each pair occurs at most once.
The segments of the Euclidean lines in the containing disk have
total length \(O(R^2)\), and each label occurs at \(O(r)\) sites
in every disk of radius \(r\ge1\), by separation. The sampling square
has area \(A^2R^2\). Thus Corollary~\ref{cor:windows} bounds the
limiting upper probability by \(O_\theta(r^{-1/2})\), contradicting
the lower bound \(p\) for sufficiently large fixed \(r\).
\end{proof}

\begin{proof}[Deduction of the distinct-support assertion from Lemma~\ref{lem:stationary-abundance}]
Proposition~\ref{prop:geometry} gives a sequence to which
Corollary~\ref{cor:euclidean-cubic} applies. Its two conclusions
about the maximum number of triples on a cubic are incompatible.
The reduction in Section~1 then gives the main theorem for arbitrary
selected triples.
\end{proof}

It remains to prove Lemma~\ref{lem:stationary-abundance}.
We argue by contradiction through the end of Section~\ref{sec:finish}.

\section{Linear marks in a stationary arrangement}\label{sec:core}

Assume a counterexample to Lemma~\ref{lem:stationary-abundance}.
The stationary arrangement is simple, has finite mean line count on
compact windows, and has a uniformly separated point process of sites
of positive intensity. The property \(\mathcal E\) fails almost surely.
By retaining a set of sites of positive intensity, choose three
disjoint compact intervals of directions, one for each role in a triple.
Rotate axes so that all three intervals are in the finite slope chart.
We may assume all slopes are bounded and at each mark each of the three
slope differences is bounded away from zero. Ergodicity persists under
this covariant restriction. Write the equations of the lines as
\[
 y=s_i x+b_i .
\]
All restrictions of sites below retain each selected site together with
its entire triple.

\subsection{A core and finite determination}
For any covariant family of lines, \emph{length intensity} is its expected
total arclength per unit area, counting the lines separately.
We spell out an application of the one-dimensional ergodic theorem.
Root at a typical line element, retaining the identity of that line.
In other words integrate over arclength in the unit square, translate the
element to zero, and divide the expectation by total length intensity.
This law is invariant under moving the root along its oriented line by
any fixed distance. Indeed, replacing the unit square by a large square
and dividing by its area gives exactly the same law by stationarity.
Shifting the element along the line changes the integral of a bounded
test only by a boundary error, bounded in expectation by a constant
times the area of a fixed-width boundary strip.

The mark rate along the rooted line therefore exists almost surely in
each direction and equals the conditional mean of the count in an
interval of length one given the invariant events of this flow.
The two rates are equal. The corresponding assertion holds on \emph{every}
retained line in almost every realization, since failure is unchanged on
moving along the line, and a countable family of squares covers the plane.
The mean of the rate times the length intensity equals the intensity of
incidences between these lines and marked sites. This follows by
integrating the unit-interval counts along each line, again with only a
boundary error. The rate is bounded because the sites are uniformly
separated.

Fix a sufficiently small $\delta>0$. Delete all lines whose current
mark rate is less than $\delta$ and all sites using them. Iterate
countably many times. The total lost site intensity is at most $\delta$
times the original length intensity, by the preceding formula applied
to the disjoint deleted families. On surviving lines the limiting rate
is at least $\delta$. Indeed the conditional expectations of the
decreasing counts converge to the conditional expectation of the
limiting count, in the original rooted law. We have thus retained an
ergodic process of positive site intensity in which all lines have
rate at least $\delta$.

A \emph{linear solution} is a real assignment $f_i$ to the line labels
satisfying, at every marked triple $(i,j,k)$,
\begin{equation}\label{eq:linear}
 f_k=(1-\lambda)f_i+\lambda f_j,\qquad
 \lambda=\frac{s_k-s_i}{s_j-s_i}.
\end{equation}
The assignments $1,s,b$ are examples. The coefficients, with the roles
in any order, are bounded. The intercept solution $b$ changes upon
moving the origin. We will distinguish it from solutions which can
be attached to the individual lines independently of that choice.

\begin{lemma}\label{lem:finite}
Almost surely the vector space of all linear solutions on the realized
arrangement has finite dimension.
\end{lemma}
\begin{proof}
Write $D_R$ for the disk of radius $R$ about zero. A line hitting $D_R$
contributes arclength $\gg R$ inside $D_{2R}$. Thus there are $O(R)$ such
lines almost surely for all large $R$, by spatial ergodicity.

For each such line consider the segment of length $2aR$ centered at its
nearest point to zero. Choose $a>0$ small enough that every partner
line in a marked triple on this segment meets $D_{\rho R}$ for a fixed
$\rho<1$. Indeed the partner's distance from zero is at most
$R\cos\theta+aR$, with $\theta>0$ a lower bound on the acute angles.
For a sufficiently small fixed $\kappa>0$, denote by $\Gamma_R$ the
lines hitting $D_R$ with at least $\kappa R$ sites on this segment.
Then almost surely
\begin{equation}\label{eq:goodlines}
 \#\{i:i\text{ meets }D_R,\ i\notin\Gamma_R\}=o(R).
\end{equation}
To see this, mark an arclength element as bad if some centered segment of
length at least $L$ there has rate less than $\delta/2$.
Its bad length intensity tends to zero as $L\to\infty$. On a failed
segment, every point in the middle half is bad when $aR\ge L$, by using
a centered segment of length $aR$ and choosing $\kappa<a\delta/2$.
Apply the spatial ergodic theorem in $D_{2R}$, then let $L$ tend to infinity.

Take all labels hitting one sufficiently large $D_{R_0}$ and enlarge the
disk successively by the factor $1/\rho$. At any step at most $o(R)$
labels in $D_{\rho R}$ are still unknown. Indeed all are known initially
and subsequently we know at least the labels in $\Gamma_{\rho R}$. At most that many sites on
a target line are spoiled, since each possible partner intersects it
at most once. Thus the values on $\Gamma_R$ are forced by the already
known values. This proves the induction, and every fixed line eventually
lies in $\Gamma_R$ by its positive rate. The initial set was finite.
\end{proof}

The dimension is measurable and invariant. For example one may enumerate
lines by distance with ties broken by slope and then intercept. Dimensions of the restrictions
of the solution space to any finite initial segment are computed by
descending finite-dimensional images of finite systems of constraints.
The stable images extend to infinite solutions by taking compatible
lifts one coordinate at a time. The supremum of these dimensions is the
dimension here.

Line labels are adjacent if they occur at a common mark. The indicator
of each connected component is a linear solution. Hence there are
almost surely only finitely many components. Choose a component
conditionally uniformly, retain it with its sites, and pass to an ergodic
component of positive site intensity. Connectivity is measurable by
finite paths in the enumeration. All retained lines keep their rates.
We use this connected core henceforth.

\subsection{A maximal list of stationary solutions}
Over all ergodic stationary extensions maximize the number $m$ of
independent solutions of \eqref{eq:linear} given by stationary line
decorations, starting with $1,s$. Stationarity here means that an
individual value is carried along unchanged on translating the sample.
The maximum is attained because the dimension in Lemma~\ref{lem:finite}
is almost surely a fixed finite integer. Replace the maximizing extension
by its factor generated by the arrangement with the chosen decorations.
This retains maximality, since every extension of the factor is still
an admissible extension of the original core. Write the chosen vector as
\[
 w_i=(1,s_i,w_{i,2},\ldots,w_{i,m-1})^{\top}\in\R^m,
 \qquad e_0\cdot w_i=1,\quad e_1\cdot w_i=s_i.
\]
On any further stationary extension, a stationary scalar solution has
the form $w_i\cdot F$ with the same vector $F$ for all the lines of
one sample. Otherwise an ergodic component would enlarge the list.
Here we used that the marginal is ergodic, so almost every component
projects to that same marginal. Uniqueness makes $F$ invariant, and it
is measurable by solving on the first available basis.

All the $w_i$ are uniformly bounded, by a deterministic constant.
For any one of the chosen stationary solutions $f$ in the ergodic law, the length intensity of the labels
with $|f|>M$ tends to zero. Their count in $D_R$ is bounded by the
length in $D_{2R}$ divided by a constant times $R$. Choose $M$ so that
for all sufficiently large $R$ this count is less than $\kappa R/2$.
At a site of any target in $\Gamma_R$ with neither partner in this
exceptional set, \eqref{eq:linear} bounds the target by $O(M)$. Such a site
exists, and every fixed label belongs to some $\Gamma_R$.

Let $\nu$ denote length intensity on $(s,w)$.
The essential span of $w$ is $\R^m$, by independence. Moreover
\begin{equation}\label{eq:oneslope}
 \text{deleting any one slope from }\nu\text{ leaves full linear span.}
\end{equation}
Indeed a linear combination of the $w$ vanishing off that slope is zero
also at that slope, by using the other two labels at a mark.
Here and below a stationary null family of lines is absent almost surely,
by integration over countably many unit squares.

\subsection{Comparing macroscopic and local limits}\label{sec:pairproof}
Fix a typical realization of the connected ergodic extension. Give the
lines of $\Gamma_R$ arbitrary further marks $a_i$ in a fixed compact
metric space, allowed to vary with $R$. Take any sequence of radii
tending to infinity. Write $\beta_i=b_i/R$ and pass to a subsequence on
which
\[
 \mu_R=\frac1R\sum_{i\in\Gamma_R}\delta_{(s_i,w_i,\beta_i,a_i)}
   \ \longrightarrow\ \mu .
\]
The marginal on the first three variables is
\begin{equation}\label{eq:mu}
 d\nu(s,w)\frac{d\beta}{\sqrt{1+s^2}},
 \qquad |\beta|<\sqrt{1+s^2}.
\end{equation}
Indeed, on writing a line in unit normal form
$n_s\cdot t=u$, with $n_s=(-s,1)/\sqrt{1+s^2}$, ergodicity for the
arclength measure gives $d\nu\,du$ on the rescaled parameters.
To obtain any continuous compactly supported test of $(s,w,u)$,
multiply by a compactly supported continuous function of the rescaled
tangential coordinate of integral one, and integrate along the lines.
The two boundary offsets are null, and \eqref{eq:goodlines} discards
only $o(R)$ labels. In particular the empirical measure of $(s_i,w_i)$
for \emph{all} lines hitting $D_R$, divided by $R$, tends to $2\nu$.

There is a corresponding incidence measure on positions $t$ inside
the open unit disk $D$. Along the chord $t=(x,sx+\beta)$ use
\[
 d\mu(s,w,\beta,a)\sqrt{1+s^2}\,dx .
\]
Its $(t,s,w)$ marginal is $dt\,d\nu(s,w)$. Write $\mu_t$ for its
disintegration against $dt$. Thus at $t$ one uses $\beta=t_y-st_x$,
with the conditional law of $a$ given $(s,w,\beta)$.

There is also a local limit. Choose $t$ uniformly in $D$, translate
the original picture by $-Rt$, and keep its additional decorations.
On compact subsets of $D$, lines outside $\Gamma_R$ are negligible
in a fixed observing disk, by \eqref{eq:goodlines} and the area of a
strip. Give them a dummy mark if necessary. The undecorated picture,
jointly with $t$, converges in law to the original stationary law
independent of $t$, by the spatial ergodic theorem on a countable
determining class of tests. Here the undecorated picture includes $w$,
the sites and the incidence data. Compactness of the additional mark
space and tightness of the ordinary windows give a subsequential joint
local limit, as in Section~\ref{sec:euclidean-abundance}. Here the limiting
ordinary law is simple and the slopes are bounded. One can record
each marked site by its position and ordered triple of slopes, which
determine its three lines. Together with the counting measure on
lines with their decorations, this gives a space of configurations with
continuous translations. At simple limits each line occurring in a
fixed window is isolated in line space and so is matched consistently
at all its sites.
Conditional on almost every $t$ it is stationary, since translating by
a fixed vector changes the sampling parameter by $O(1/R)$. One may test
first a countable dense group of translations and then use continuity.
Window line counts are uniformly integrable on compact subsets of $D$,
by applying the ordinary spatial ergodic theorem also to their
truncations. These assertions need only countably many ordinary tests
on the original sample, independently of the extra decorations.

\begin{lemma}[Local comparison]\label{lem:comparison}
The mean length intensity of the conditional local law at $t$, including
the additional marks, is $\mu_t$ (with $\beta=t_y-st_x$ inserted).
Suppose a bounded continuous function $u(s,w,a,t)$ gives a scalar solution
in almost every conditional local picture. Then there is a deterministic
bounded measurable vector function $F(t)$ such that
\[
 u=w\cdot F(t)
\]
on all lines of almost every conditional local picture, and almost
everywhere for the incidence measure.
\end{lemma}
\begin{proof}
For a slope interval $I$ with $\nu$-null endpoints and a nonnegative
continuous compactly supported function $\phi$ of integral one, form
\[
 A_R^I(t)=\sum_{\substack{i\in\Gamma_R\\s_i\in I}}
 u(s_i,w_i,a_i,t)
 \phi\left(R n_{s_i}\cdot t-\frac{b_i}{\sqrt{1+s_i^2}}\right).
\]
Against a continuous test of $t$ supported in $D$, the weak first moment
limit is the conditional expectation of the analogous statistic on the
local picture. This follows by the uniform integrability just noted.
Integrating first in the normal coordinate of each line gives the same
limit as the integral of $u$ over $\mu_t$ restricted to $I$.
These assertions hold for arbitrary continuous tests $u$. For a
stationary law the mean of the strip statistic equals the length intensity
integral. Indeed its mean line measure is Lebesgue measure in the signed
normal coordinate times the direction and decoration intensity. This
last assertion follows by disintegrating translation invariance, or by
using vertical translation in the finite slope chart.
This proves the first claim, using a determining class and disintegration.

We must still show that the invariant coefficients given by maximality
are deterministic conditional on $t$. We give the second-moment argument
because a finite second moment of local counts was not assumed.
Take $I,J$ at positive angular separation. Use two tests $u,u'$, both
bounded, and corresponding statistics. The integral of their product
against a nonnegative continuous $\psi$ compactly supported in $D$
converges to
\begin{equation}\label{eq:factor}
 \int_D\psi(t)
 \left(\int_{s\in I}u\,d\mu_t\right)
 \left(\int_{s\in J}u'\,d\mu_t\right)dt .
\end{equation}
In fact, for each pair use the two unit normal coordinates as variables.
With $t_*$ the intersection of the scaled lines, the resulting kernel
after removing the factor $R^{-2}$ is
\[
 \frac{\psi(t_*)u(s,w,a,t_*)u'(s',w',a',t_*)}
 {|\det(n_s,n_{s'})|}+o(1)
\]
uniformly, putting the test equal to zero outside its support. Using
$\mu_R\otimes\mu_R\to\mu\otimes\mu$ and then changing both signed offsets
to $t_*$ gives \eqref{eq:factor}. The discontinuities at interval
endpoints are null.

In the conditional local picture write $u=w\cdot F$ by maximality.
The random invariant vector $F$ is bounded since
$G=\int ww^{\top}\,d\nu$ is positive definite and the ordinary empirical
averages of $|w\cdot F|^2$ are bounded. In fact the empirical Gram
limit gives $F^\top G F\le\nu(\mathrm{all})\|u\|_\infty^2$. Put
$G_I=\int_{s\in I}ww^{\top}\,d\nu$ and similarly for $J$.

Use the strip kernel $\phi_L(z)=L^{-1}\phi(z/L)$ for each positive
integer $L$. In the local picture the unweighted strip counts in $I$
converge to $\nu(I)$ almost surely as $L\to\infty$. This follows from
the full signed-offset convergence proved before the truncation
in \eqref{eq:mu}, applied in the ordinary ergodic marginal.
The convergence holds also in $L^1$ by equality of the means.
For the vector test $wu=ww^{\top}F$, the same argument and boundedness
give convergence almost surely and in $L^1$ to $G_I F$. By the first
moment assertion it follows that
\[
 \int_{s\in I}wu\,d\mu_t=G_I\mathbb E_t F,
\]
where $\mathbb E_t$ denotes conditional expectation at $t$.

For any components $a,b$ and signs $\sigma,\tau\in\{-1,1\}$ take the
nonnegative tests $C+\sigma w_a u$ and $C+\tau w_b u$, with $C$ a
sufficiently large constant. At fixed $L$, Fatou's lemma under local
convergence bounds the integral of the expected product in the local
picture from above by \eqref{eq:factor} for these tests. One may first
truncate the nonnegative product, since the strip counts are continuous
at almost every limiting picture for intervals with null endpoints.
A second application of Fatou as $L\to\infty$ and localization against
$\psi$ give, for almost every $t$,
\[
\begin{split}
 &\mathbb E_t\big[(C\nu(I)+\sigma(G_I F)_a)
               (C\nu(J)+\tau(G_J F)_b)\big]\\
 &\qquad\le
 (C\nu(I)+\sigma(G_I\mathbb E_t F)_a)
 (C\nu(J)+\tau(G_J\mathbb E_t F)_b).
\end{split}
\]
The constant and linear terms cancel. Taking both signs of $\sigma\tau$
shows that the conditional covariance $\Sigma(t)$ of $F$ satisfies
\[
                  G_I\Sigma(t)G_J=0
\]
almost everywhere, simultaneously for a countable base of separated
intervals.

Fix such a $t$ and abbreviate $\Sigma(t)$ to $\Sigma$. We have
\[
  0=\operatorname{tr}(G_I\Sigma G_J\Sigma)
   =\int_{s\in I,\ s'\in J}
      (w^\top\Sigma w')^2\,d\nu(s,w)d\nu(s',w').
\]
The countable base covers all pairs of distinct slopes. Hence for
$\nu$-almost every $(s,w)$ the vector $\Sigma w$ is orthogonal to
the essential span for slopes different from $s$. By
\eqref{eq:oneslope} this gives $\Sigma w=0$, hence $\Sigma=0$.
The first assertion about intensity
transfers the resulting almost sure identity to the incidence measure.
\end{proof}

The purpose of this comparison is that a local identity now holds
along almost every \emph{whole chord} in the macroscopic disk, with
the same deterministic function $F$ for every direction. We next
establish an algebraic fact needed to exploit this.

\section{The differential identities}\label{sec:special}

We continue with the connected ergodic model in which the
macroscopic order property \(\mathcal E\) fails almost surely.
We have the stationary coordinate
vector \(w\), so that \(e_0\cdot w=1\) and \(e_1\cdot w=s\).
We use \(\nu\) for the length intensity measure of \((s,w)\). In particular
the essential span of \(w\) is the whole of \(\mathbb R^m\). We will use
the incidence assumptions in this section to control identities which only
hold on the support of \(\nu\).

We first record a consequence of the line count. At an intensity-sampled
marked point the joint law of \((s_i,w_i),(s_j,w_j)\), for any two
distinct roles, is absolutely continuous with respect to \(\nu\otimes\nu\).
Indeed, for any nonnegative continuous function of the pair of marks,
the sum over marked points in the disk of radius \(R\) is at most the sum
over all ordered pairs of lines meeting that disk. Each pair meets at most
once. After division by \(R^2\), the first sum tends to \(\pi\) times
its intensity integral by spatial ergodicity. The second sum, including
the diagonal if necessary, tends to the integral against
\(4\nu\otimes\nu\), since the empirical measure of lines hitting the disk
divided by \(R\) tends to \(2\nu\). This proves the claimed domination of
measures. The same absolute continuity holds on restricting to any
positive-intensity subset of marked points.

\begin{lemma}\label{lem:firstdegree}
If \(U,V\in\mathbb R^m\) satisfy
\[
 (U+sV)\cdot w=0
\]
for \(\nu\)-almost every \((s,w)\), then
\(U=-a e_1,\ V=a e_0\) for some \(a\in\mathbb R\).
\end{lemma}

\begin{proof}
Almost surely the equation holds on every line, since the exceptional
lines have zero length intensity. At each marked triple interpolate
\(w\) as an affine vector \(w(t)=u+tv\) of the slope \(t\), using the
linear mark equations. The polynomial \((U+tV)\cdot w(t)\) vanishes at
the three distinct slopes. Its quadratic coefficient is therefore zero,
and \(V\cdot w\) is constant across the triple. Connectedness makes it
constant on the whole sample and ergodicity makes this constant
deterministic. The two conclusions now follow from the spanning property.
\end{proof}

\begin{proposition}\label{prop:special}
Suppose \(F,J\) are polynomials on the open unit disk with values in
\(\mathbb R^m\) and \(\operatorname{Mat}_{m}(\mathbb R)\), respectively,
and put \(D_s=\partial_x+s\partial_y\). Suppose for
\(\nu\)-almost every \((s,w)\) one has
\[
 (D_s^2 F)\cdot w=0,\qquad
 (D_s J)w+w\big((D_s F_y)\cdot w\big)=0
\]
throughout the disk. Then for constant vectors \(A',B',C'\) and
constant scalars \(h,k\) one has
\[
 F(x,y)=A'+xB'+yC'+(y e_0-x e_1)(hx+ky).
\]
\end{proposition}

\begin{proof}
This is a deterministic implication for the fixed law and its
measure \(\nu\). We may use a fresh sample of this law, even when the
coefficients were obtained from a particular realization. There is
no need for a common exceptional set for all coefficient choices.
Fix a location \((x,y)\), and put
\[
 A=F_{xx}(x,y),\quad B=F_{xy}(x,y),\quad C=F_{yy}(x,y),\qquad
 H=C\cdot w,\quad P=(B+sC)\cdot w .
\]
Thus
\begin{equation}\label{eq:special-eigen}
 (A+2sB+s^2 C)\cdot w=0,\qquad
 (J_x+sJ_y)w=-P w .
\end{equation}
In particular \(P\) is algebraic over the slope and the fixed
coefficients, by the characteristic polynomial of \(J_x+sJ_y\).
Almost surely these relations hold at every marked triple.

\smallskip
\noindent\emph{Interpolation on a triple.}
As before, write \(w(t)=u+tv\) on a triple of slopes \(s_i,s_j,s_k\).
Then
\[
 H(t)=H_0+dt,\qquad P(t)=P_0+P_1t+dt^2
\]
with the same coefficient \(d=C\cdot v\).
The polynomial
\[
 A\cdot w(t)+2tP(t)-t^2 H(t)
\]
has leading cubic coefficient \(d\) and vanishes at all three slopes.
Comparing quadratic coefficients, including when \(d=0\), gives
\begin{equation}\label{eq:special-h0}
 H_0=2P_1+d(s_i+s_j+s_k).
\end{equation}
It follows, by interpolating the three values of \(P\), that all three
values of \(H\) are algebraic over the three slopes and the fixed
coefficients. Furthermore,
\begin{equation}\label{eq:special-difference}
 2(P_i-P_j)=(s_k-s_j)H_j-(s_k-s_i)H_i .
\end{equation}
When \(d\ne0\) the values \(H_i,H_j\) are distinct, so any two
roles' pairs \((s_i,H_i),(s_j,H_j)\) determine the remaining slope
algebraically over the fixed coefficients.

\smallskip
\noindent\emph{The dimension count.}
We give details because one role may have atomic slope. Choose a countable
subfield \(K\) of the reals containing all the fixed coefficients in
\eqref{eq:special-eigen}, with the following additional generators.
For the pushforward of \(\nu\) under \((s,w)\mapsto(s,H)\), include
the coordinates of all atoms. After removing atoms, include defining
coefficients of each irreducible plane curve over the reals of positive
remaining mass. There are only countably many such curves, since
two different irreducible curves meet in finitely many points.
Thus the measure splits into its atoms, the nonatomic parts supported on
these curves, and a remainder charging no algebraic curve.
On the three types of pieces the transcendence degree over \(K\) is
almost surely \(0,1,2\), respectively. This holds also over any fixed
countable subfield of \(\mathbb R\) containing \(K\). Indeed there are
only countably many additional polynomial tests over that field, and
a proper additional algebraic locus on an irreducible plane curve
is finite. By conditioning on the first sample, two independent
samples have additive transcendence degrees over \(K\).
By the pairwise absolute continuity proved above, this applies to each
pair of roles in almost every marked triple.

Suppose that \(d\ne0\) on a positive-intensity set of triples. On this
set write
\[
 d_i=\operatorname{trdeg}_K K(s_i,H_i),\qquad
 r=\operatorname{trdeg}_K K(s_i,s_j,s_k),
\]
and similarly for \(d_j,d_k\). The algebraicity consequences of
\eqref{eq:special-h0} and \eqref{eq:special-difference} show that
\[
 d_i+d_j=d_j+d_k=d_k+d_i=r\leq 3.
\]
Hence either all three degrees are zero, or all three are one and
\(r=2\).

If all are zero on a set of positive intensity, countability gives
three fixed slopes on a positive-intensity subfamily.
Lemma~\ref{lem:twoatoms} then gives \(\mathcal E\), a contradiction.

Suppose that \(r=2\) and all three slopes are transcendental over
\(K\) on a set of positive intensity. Since \(K\) is countable, a
fixed nonzero polynomial in the three slopes vanishes on a
positive-intensity subfamily of this set. Keep in each role the
lines with slopes transcendental over \(K\). Their slope measures are
atomless, since the construction of \(K\) includes all atoms of the
slope marginal. Indeed an atomic slope gives a vertical line of
positive mass or at least one point atom in the \((s,H)\)-plane.
For integers \(R\to\infty\) take all these lines meeting the disk
of radius \(R\), with the marked sites of the indicated subfamily
in that disk. Almost surely their slope counts divided by \(R\)
converge weakly to the corresponding atomless measures with factor
two, by the arclength argument for \eqref{eq:mu} applied to the
restricted families. There are \(O(R)\) lines and \(\gg R^2\) sites
by spatial ergodicity. Lemma~\ref{lem:slopes} now supplies an ordered
subsystem with \(\gg R^2\) sites for every sufficiently large integer
\(R\), giving \(\mathcal E\) again.

Finally, in the remaining case we have \(r=2\) and one slope,
say \(s_k\), algebraic over \(K\) on a set of positive intensity.
We can fix its value on a positive-intensity subfamily. Translate
the variable \(t\) by this value so that \(s_k=0\).
This replaces \(B\) by \(B+s_k^{\mathrm{old}}C\) in the new expression
for \(P\), leaving the numerical values of \(P,H\) unchanged.
Equation~\eqref{eq:special-difference} now gives
\[
 2P_i-s_i H_i=2P_j-s_j H_j .
\]
By further restriction we may fix the common value \(r_0\) and also
\(P_k\). Indeed \(P_k\) has finitely many possibilities by the
eigenvalue equation, and two independent real random variables
can agree only at common atoms, up to a null event. Pairwise
absolute continuity permits this argument for the displayed equality.
Equations~\eqref{eq:special-h0} and the formulas for \(P,H\) give
\[
 K_0=2P_k-r_0=d s_i s_j\ne0,\qquad
 H_i+K_0/s_i=H_j+K_0/s_j.
\]
By the same argument we may fix the latter common value \(H_*\)
on a positive-intensity subfamily. Interpolation then yields
\[
 H_k=H_*-K_0/s_i-K_0/s_j .
\]
Thus the three line coordinates \(1/s_i,1/s_j,(H_*-H_k)/K_0\)
form an additive triple. Each coordinate determines its own slope,
including the third role whose slope is fixed.

The original slope intervals remain disjoint under the common
shift. Hence Lemma~\ref{lem:tie-order}, applied with \(f(x,y)=x+y\),
orders the entire subfamily, including repeated values. Almost
surely there are \(\gg R^2\) of its sites in every sufficiently
large disk centered at zero, on \(O(R)\) lines by the line count.
This also gives \(\mathcal E\), eliminating the last case with
\(d\ne0\) on a positive-intensity set.

\smallskip
\noindent\emph{Conclusion.}
We have \(d=0\) almost surely on every marked triple. Indeed any
exception has zero site intensity and so is absent almost surely.
The value \(H\)
is therefore constant across each triple. By \eqref{eq:special-h0}
the same holds for \(P-sH/2\). Connectivity and ergodicity give
deterministic constants \(c,r_0\) for these two quantities.
The spanning property and \eqref{eq:special-eigen} imply
\[
 C=c e_0,\qquad B=r_0 e_0-\tfrac12 c e_1,\qquad A=-2r_0 e_1.
\]
This argument applies at each fixed \((x,y)\). Thus every component
of \(F\) beyond its first two is affine, and those first two satisfy
\[
 F_{0,xx}=F_{1,yy}=0,\qquad
 F_{1,xx}+2F_{0,xy}=0,\qquad F_{0,yy}+2F_{1,xy}=0 .
\]
Differentiating, the only possible surviving third derivatives are
\(F_{1,xxy}\) and \(F_{0,xyy}\), and each is minus twice the other.
Thus they vanish as well. Reading off the quadratic coefficients gives
the stated form of \(F\).
\end{proof}

\section{Infinitesimal rigidity and algebraic coordinates}\label{sec:rigidity}

On the connected sample lift a line to the projective point
\[
 [q_i],\qquad q_i=(w_i,b_i)^{\top}\in\R^{m+1}.
\]
Here and below $(w,b)^{\top}$ denotes the column obtained by
appending $b$ to $w$. Its first coordinate is one. These points are
distinct and collinear at every marked triple. Rerooting acts by the
same linear shear on all vectors, since $b_i$ is changed by a fixed
linear combination of $1,s_i$. The vectors span $\R^{m+1}$, because
the $w_i$ span and are bounded, whereas the intercepts are unbounded
by \eqref{eq:mu}.

\begin{proposition}\label{prop:rigidity}
There is a fixed number field \(K\subset\R\) such that almost surely
a single real projective change makes all the \([q_i]\) points over
\(K\). The change can be chosen measurably.
\end{proposition}

\subsection{The tangent equations}
Call a collection $h_i$ of vectors with zeroth coordinate zero a
tangent if for every site
\begin{equation}\label{eq:tangent}
 h_k-(1-\lambda)h_i-\lambda h_j\ \in\ \Span(q_j-q_i)
\end{equation}
with $\lambda$ as in \eqref{eq:linear}. Here the span is over $\R$.
A projective tangent has the form
\begin{equation}\label{eq:pgl}
 h_i=M q_i-(M q_i)_0 q_i
\end{equation}
for a single real matrix $M$. Direct substitution verifies
\eqref{eq:tangent}. We shall prove that every tangent is projective.

Suppose otherwise. A failure to fit \eqref{eq:pgl} has a finite witness
by linear algebra in the entries of $M$. Scale the last coordinate of
$q_i,h_i$ by $1/R$, thus writing $q_i^R=(w_i,\beta_i)^{\top}$.
This preserves the tangent condition and conjugates the projective
action. Subtract a projective tangent to minimize the supremum norm
on $\Gamma_R$, then divide by this minimum. The minimum is attained and
is positive for large $R$ by the finite witness. Write the resulting
vectors as
\[
 h_i^R=(Z_i,Y_i)^{\top},\qquad X_i=(Z_i)_1 .
\]
The distance in supremum norm on $\Gamma_R$ from the projective
tangents is now one, and the supremum norm is one.

We record a useful safeguard for this normalization.
\begin{lemma}\label{lem:control}
For a scaled tangent, suppose the norm is at most $\varepsilon$ on
the lines of $\Gamma_R$ meeting $D_{\rho R}$, with at most $o(R)$
exceptions. Its norm is then $O(\varepsilon)$ throughout $\Gamma_R$.
\end{lemma}
\begin{proof}
At a site of scaled coordinates $(x,y)$ the three values
\[
 Y_i+xX_i
\]
satisfy \eqref{eq:linear} exactly. Indeed $\beta_i+xs_i=y$ on the three
lines, so this combination kills the right side of the tangent
condition. For each target we have at least $\kappa R$ candidate sites
on the segment centered at the foot of the perpendicular from zero.
Only $o(R)$ can use a missing or
exceptional partner by \eqref{eq:goodlines}. Choose two remaining sites
at scaled $x$-distance bounded below, possible by separation of the
unscaled sites and bounded slopes. The two scalar relations control
$Y_i,X_i$ at the target by $O(\varepsilon)$. The coefficient on the
right of \eqref{eq:tangent} is now $O(\varepsilon)$ by the slope
coordinate, since the slopes are separated. The boundedness of $w$
then controls all of $Z_i$.
\end{proof}

\subsection{The fields obtained by passing to a limit}
Apply the comparison argument of Section~\ref{sec:pairproof} to the
bounded decorations $(Z_i,Y_i)$ of the normalized tangent. At a
macroscopic position $t=(x,y)$ the conditional local picture has the
additional linear solution $Y_i+xX_i$. Indeed the exact equation at any
site in a fixed observing disk uses $x+O(1/R)$ in place of $x$.
All the labels in the disk are covered with probability tending to one,
and the equations pass to the limit on the marked sites. The conclusion
holds on every bounded disk simultaneously. With $\Delta$ denoting the
linear defect in \eqref{eq:linear}, we also have
\[
     \Delta Z=\frac{w_j-w_i}{s_j-s_i}\Delta X .
\]
This holds before passage to the limit and uses only compact variables
and a denominator bounded away from zero.

By Lemma~\ref{lem:comparison} there is a deterministic bounded measurable
vector $F(t)$ with
\begin{equation}\label{eq:F}
  Y+xX=w\cdot F(x,sx+\beta)
\end{equation}
for $\mu$-almost every line and almost every $x$ on its chord.
In particular
\[
 (D_s^2 F)\cdot w=0,\qquad D_s=\partial_x+s\partial_y ,
\]
in distributions on $D$ for $\nu$-almost every $(s,w)$. This follows by
integration by parts on chords using \eqref{eq:mu} and Fubini. One may
use a countable determining family of test functions to obtain a common
full-measure set.

Here is a short regularity argument which does not presume the form of
the differential identities. Choose a basis of $w$'s from that
full-measure set. The product of the $m$ commuting operators $D_s^2$
for those basis elements annihilates every component of $F$. For each
slope in this basis choose one more basis omitting that slope,
possible by \eqref{eq:oneslope}. The corresponding finite family of
homogeneous polynomials in two variables has no common projective zero
over $\C$. Its ideal contains a power of each variable, by the
one-variable B\'ezout identity in each affine chart and homogenization.
Thus $\partial_x^N F=\partial_y^N F=0$ for some $N$. The distribution
$F$ is a polynomial on the disk, as one sees by mollifying in smaller
disks, applying the elementary smooth assertion, and using that a
finite-dimensional space of polynomials is closed in distributions.

Differentiating \eqref{eq:F} on the chord gives
$X=w\cdot(F_x+sF_y)$. The incidence comparison also gives this identity
on every label of the conditional local picture for almost every $t$.
We claim that the vector
\begin{equation}\label{eq:Zcorrect}
 Z-w(F_y\cdot w)
\end{equation}
is componentwise a linear solution there. In fact, along a marked triple
interpolate $w(s)=u+sv$. In \eqref{eq:tangent} the defect of $Z$ in
\eqref{eq:linear} is $v$ times the defect of $X$, as follows by taking
the slope component. The quadratic polynomial
$w(s)\cdot(F_x+sF_y)$ has quadratic coefficient $v\cdot F_y$.
The quadratic coefficient of $w(s)(F_y\cdot w(s))$ is $v(v\cdot F_y)$.
The defects therefore cancel. This reasoning uses only the bounded
normal coordinates and the prescribed marked incidences.

The polynomial expression in \eqref{eq:Zcorrect} is bounded and
continuous in the compact decoration variables and in the point of
the disk. A second application of Lemma~\ref{lem:comparison} gives a bounded
deterministic matrix field $J(t)$ for which
\[
 Z=J(t)w+w(F_y(t)\cdot w)
\]
both locally and along almost every chord. Since $Z$ is constant on a
chord, we have in distributions
\[
 (D_s J)w+w\big((D_s F_y)\cdot w\big)=0 .
\]
The right side on moving the second term across is polynomial. Apply
the basis argument above to sufficiently high derivatives of $J$, now
with first-order factors. It follows that $J$ too is polynomial.

\subsection{Returning to the original tangent}
Proposition~\ref{prop:special} now applies. For its constants
$A',B',C',h,k$, the restriction to $y=sx+\beta$ in \eqref{eq:F}
gives
\[
 Y=w\cdot A'+\beta\,w\cdot C'+k\beta^2,\qquad
 X=w\cdot B'+s\,w\cdot C'+h\beta+k\beta s.
\]
These are the last and slope coordinates of the projective tangent
\eqref{eq:pgl} at $(w,\beta)^{\top}$ with matrix rows
\[
 M_0=(-{C'}^{\top},-k),\qquad
 M_1=({B'}^{\top},h),\qquad
 M_{\rm last}=({A'}^{\top},0)
\]
and every other row zero. Subtract this fixed projective tangent from
the finite normalized tangents. The resulting $X,Y$ vanish in the
macroscopic line measure and the local limiting pictures.
The new marks remain uniformly bounded on $\Gamma_R$.
In a fixed window around $Rt$ one has $\beta_i=t_y-s_i t_x+O(1/R)$
uniformly. Thus the change of marks is continuous in the limit,
using $(s,w,a,t)$ in the comparison lemma.

All components of the remaining $Z$ are now linear solutions in the
local picture, since the error multiplier in \eqref{eq:tangent} is
determined by the slope errors. For each component obtain as before
a deterministic $H(t)$ with component $w\cdot H(t)$, constant along
the chord. Thus $(H_x+sH_y)\cdot w=0$, and $H$ is polynomial by the
same basis argument. Lemma~\ref{lem:firstdegree} gives
$H_x=-a e_1,\ H_y=a e_0$, where equality of mixed derivatives makes
$a$ constant. Consequently the component is $w\cdot H(0)+a\beta$,
realized by the corresponding matrix row in \eqref{eq:pgl}, with
rows $0,1,\mathrm{last}$ zero. Subtract all these rows as well.

Every residual coordinate now vanishes in the limiting line measure.
The transformations just made are continuous functions of the bounded
decorations and of $w,\beta$, and all were subtractions of projective
tangents. For any fixed $\varepsilon>0$ only $o(R)$ residual vectors on
$\Gamma_R$ have norm greater than $\varepsilon$. Lemma~\ref{lem:control}
contradicts the normalized distance one. This proves infinitesimal
rigidity.

\subsection{Field derivations}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:rigidity}]
Let $L$ be the field generated over $\Q$ by all coordinates of the $q_i$.
For every derivation $\partial$ of $L$ over $\Q$, the vectors
$\partial q_i$ satisfy \eqref{eq:tangent}, by differentiation of
\eqref{eq:linear} for $q$. They are therefore a projective tangent.

Choose a basis from the $q_i$, denoting it by $v_j$. Write
$q_i=\sum_j c_{ij}v_j$. Differentiating and substituting
$\partial q_i=Mq_i-\alpha_i q_i$ and
$\partial v_j=Mv_j-a_jv_j$ gives
\[
 \frac{\partial c_{ij}}{c_{ij}}=a_j-\alpha_i
 \quad (c_{ij}\ne0).
\]
Form a multigraph on the basis indices, with an oriented edge from $j$
to $k$ labelled by $c_{ij}/c_{ik}$ whenever both entries are nonzero,
including reverse edges. The product of the labels along any cycle is
killed by every derivation. It is algebraic over $\Q$, since a
transcendental element can be put in a transcendence basis and the
corresponding partial derivative extends over the separable algebraic
extension. Rescale the basis diagonally to make all labels on a
spanning forest one. Explicitly replace $v_j$ by $d_jv_j$, setting the
root scale to one in each tree and $d_j/d_k=c_{ij}/c_{ik}$ along each
forest edge. Every remaining label is then a cycle product,
hence algebraic. This supplies algebraic coordinates.

We next show that a single number field suffices. In the algebraic
coordinates just obtained consider the finite initial set of labels
in the proof of Lemma~\ref{lem:finite}. Let \(K\) be generated by
the entries of projective representatives for these labels over
\(\Q\), using only algebraic numbers. In the same induction, every
target has at least two sites with previously known partners,
since \(\kappa R-o(R)\) tends to infinity. The two joins of those
pairs of partners are distinct. Indeed their projections in the
original three coordinates \([1:s:b]\) are the lines dual to two
different sites. Their unique point of intersection is the target.
Thus the target also has coordinates over \(K\), by linear algebra.
This generates all labels by induction. In making the projection
argument we can undo the projective change, as distinctness of joins
is invariant.

For clarity, we explain why \(K\) may be chosen deterministically
and the frames measurably. Enumerate a basis and the spanning forest
above using the ordering of the labels, with scale one at a root of
each tree, and normalize each resulting vector at its first nonzero
coordinate. This is a measurable rule. For any fixed number field
\(K\subset\R\), all its outputs are in \(K\) if and only if there
is some projective change giving coordinates over \(K\).
Indeed if such a change exists, write a representative over \(K\)
for each label and use the transformed basis with each basis vector
also represented over \(K\). Each cycle product is unchanged by
individual rescaling of representatives and by the common change of
basis, so belongs to \(K\). Thus after forest normalization all
nonzero coordinate ratios belong to \(K\). The converse is immediate.
Existence is therefore a measurable translation-invariant event.
There are countably many number fields inside \(\R\), so one works
almost surely by ergodicity. This finishes the proof.
\end{proof}

\section{Choosing three families with controlled spans}\label{sec:banks}

We retain the projective realization of Proposition~\ref{prop:rigidity}.
From now on we may further restrict the families and the sites without
any need to reprove rigidity on the restriction. We shall use the
following elementary selection argument.

First discard all sites having atomic slopes in two roles. This costs
zero intensity by Lemma~\ref{lem:twoatoms} and countability. Choose
a positive-intensity portion, permuting the names of the three families
so that in families $B,C$ the slopes are diffuse. The remaining family
is $A$. This is a restriction on the individual labels in $B,C$, deleting
all slopes in the countable set of atoms in those roles.

Work first with the normal coordinates $w$, with their deterministic
length measure. Choose a real vector subspace $W\subseteq\R^m$ of
smallest possible dimension such that a positive intensity of sites has
all three normal vectors in $W$. Its dimension is at least two since the
slopes are distinct. Restrict to these sites and to labels with $w\in W$.
For each role separately, choose in turn a subspace $W_D\le W$ of
smallest dimension retaining positive site intensity in that role,
keeping all previous restrictions. Here $D=A,B,C$. Retain the labels
and sites so chosen. We may also discard all lines through no retained
site. Every retained label then has a positive site rate along its line
almost surely, though we no longer require a uniform lower bound.
Indeed the rooted incidence formula of Section~\ref{sec:core} applied
to the lines of rate zero gives zero incidence intensity on them.
In particular, in each family the new normal measure on $W_D$ charges
no proper linear subspace of $W_D$. Positive mass there would give
positive site intensity, contradicting the minimization at the
corresponding step.

We have
\begin{equation}\label{eq:subspaces}
 \operatorname{codim}_W W_D\le 1,\qquad
 W_D+W_{D'}=W\quad(D\ne D').
\end{equation}
For the second assertion use the linear relation with all coefficients
nonzero at a site and minimality of $W$. For the first, suppose for
example that $\operatorname{codim}_W W_A\ge2$. Project $w_B,w_C$ to
$W/W_A$ at the sites. If both are zero on a positive-intensity set we
already contradict minimality. Otherwise the projections are nonzero
and proportional at almost every site. The joint law of the two marked
normals is absolutely continuous with respect to the product of the
two line measures, by the counting argument at the start of
Section~\ref{sec:special}. Thus the common projective direction in the
quotient must be an atom on a positive-intensity set. The preimage
of that one-dimensional subspace is a proper subspace of $W$ containing
all three vectors on this set, a contradiction.

The actual projective points $[q_i]=[w_i:b_i]$ are now in
\[
 V=W\oplus\R,\qquad U_D=W_D\oplus\R,\qquad d=\dim V\ge3 .
\]
The $U_D$ have codimension at most one. Every two span $V$ and their
intersection contains the last coordinate axis. Moreover, in almost
every realization, for each $D$,
\begin{equation}\label{eq:fullbroad}
 \max_{H\lneq U_D}
   \#\{i\in D:\ i\text{ meets }D_R,\ q_i\in H\}=o(R).
\end{equation}
To prove this, rescale the last coordinate by $1/R$. The limiting
measure in \eqref{eq:mu} for the retained family gives zero mass to every
proper hyperplane of $U_D$. A hyperplane involving the last coordinate
has conditionally zero mass in the continuous offset variable. All
others have zero mass by the choice of $W_D$. If \eqref{eq:fullbroad}
failed, choose unit defining covectors of the rescaled offending
hyperplanes and take a convergent subsequence. Closed neighborhoods of
the limiting hyperplane, on the compact range of rescaled coordinates,
give a contradiction by weak convergence.

In particular \(V\) and the \(U_D\) are spanned by the respective
lifted labels. By Proposition~\ref{prop:rigidity} they are defined
over \(K\) in a common frame. In the \(K\)-coordinates choose
bases in \(V\) adapted to \(U_B,U_C\), taking the latter to fixed
coordinate subspaces \(\widehat W_B,\widehat W_C\) with a common first basis vector.
All choices can be made measurably by enumeration. Their dimensions
are fixed by ergodicity.

The transitions between these frames on moving the origin are
projectively over \(K\). Indeed in real coordinates the change is a
projectivity since rerooting is a shear. Each of \(B,C\) contains a
projective frame of its span, since \eqref{eq:fullbroad} and positive
intensity allow us to avoid any fixed finite number of proper
subspaces. A projectivity taking one such frame over \(K\) to
another is defined over \(K\) on that span. The two matrices can
be scaled to agree on the common first basis vector, using a ratio
in \(K^\times\). They then give a \(K\)-matrix on the full space.
The transition is unique from its action on the labels. A measurable
lift is obtained by dividing by the first nonzero matrix entry.

The estimate \eqref{eq:fullbroad} concerns exact incidences with
subspaces. It is unchanged by projective transformations, even
depending on the realization. It holds also over every completion
of \(K\), by preservation of the ranks of finite lists.

\section{Integral changes of coordinates}\label{sec:transport}

We now control the changes between the \(K\)-frames. The central
observation is geometric. If lines have two colors and nearly all
lines in a typical disk have the same color, one can count transverse
intersections of opposite colors to compare the dominant colors in
disks far apart. Uniformity over the coloring is important.

\subsection{An estimate for two colors}

Work with one stationary ergodic family of finite positive length
intensity and diffuse slope measure \(\nu\). Put \(m=\nu(\R)\).
Let \(J_r(x)\) denote the lines meeting \(B(x,r)\), and let
\(N_r(x)=|J_r(x)|\). By the argument of \eqref{eq:mu}, with \(d_i\)
the signed normal offset,
\begin{equation}\label{eq:aff-emp}
 R^{-1}\sum_i\delta_{(s_i,d_i/R)}
            \ \longrightarrow\ \nu(ds)\,db
\end{equation}
vaguely almost surely. In particular \(N_R(0)/R\to 2m\) almost
surely and in \(L^1\), the means being \(2m\) by stationarity.

Choose a fixed small angle \(\omega>0\) so that any projective arc
of radius \(2\omega\) has \(\nu\)-measure less than \(m/8\).
The boundary where the angle of a pair equals \(\omega\) has
\(\nu^{\otimes 2}\)-measure zero. Call a disk of radius \(R\)
regular for counting if its line count lies in \([mR,3mR]\) and
fewer than \(mR/4\) of its lines lie in any arc of radius \(\omega\).
Almost surely all sufficiently large disks about zero are regular
for counting by \eqref{eq:aff-emp} and a finite cover using arcs
of radius \(2\omega\).

Let \(T_k(x)\) be \(k^{-2}\) times the number of ordered pairs of
lines in \(J_k(x)\) making angle at least \(\omega\), and
\(T_k^{\ne}(x)\) the analogous count restricted to pairs of
different colors. These functions include the normalization \(k^{-2}\).
We have
\begin{equation}\label{eq:transverse}
 T_k(0)\longrightarrow
  4\iint_{\angle(s,s')\ge \omega}d\nu(s)\,d\nu(s')
 \quad\text{almost surely and in }L^1\quad (k\to\infty).
\end{equation}
Almost sure convergence follows directly from \eqref{eq:aff-emp}.
We show that the mean equals this limit even for each fixed \(k\).
Average \(T_k(x)\) over \(B(0,R)\) as \(R\to\infty\).
For each eligible pair the two strips of half-width \(k\)
intersect in a parallelogram of area \(4k^2/|\sin\angle(s,s')|\),
contained in a disk of radius \(O_\omega(k)\) around the crossing.
Thus the average is bounded above and below by
\[
 \frac{4}{\pi R^2}
 \sum_{\substack{i,j:\,\angle(i,j)\ge\omega\\
            i\cap j\in B(0,R\ \pm\ O_\omega(k))}}
              \frac{1}{|\sin\angle(i,j)|}.
\]
Both bounds tend to the right side of \eqref{eq:transverse} by
\eqref{eq:aff-emp} applied to pairs. Indeed for fixed directions,
changing from the two scaled offsets to the scaled intersection
gives Jacobian factor \(|\sin\angle(s,s')|\), and the boundary
of the unit disk is null. Spatial ergodicity applied first to
truncations gives integrability and then equality of the mean with
this limit. This proves \eqref{eq:transverse}.

\begin{lemma}\label{lem:unanimity}
Suppose \(B(x,R)\) is regular for counting and \(1\le k\le R\).
For any two-coloring of the lines let \(n_*\) be the number of
lines of the minority color in \(J_R(x)\). Then
\[
  \frac{n_*}{R}\ll_{m,\omega}
       \frac1{R^2}\int_{B(x,C R)} T_k^{\ne}(y)\,dy
\]
for a fixed \(C=C(\omega)\).
\end{lemma}
\begin{proof}
Each minority line makes angle at least \(\omega\) with at least
\(mR/4\) majority lines. Each of these pairs crosses in
\(B(x,(C-1)R)\) for a fixed sufficiently large \(C\), by solving the
two normal equations relative to \(x\). Every center within \(k\)
of the intersection sees both lines. Integration gives the bound.
\end{proof}

\subsection{Comparing distant centers}

Let \(k_j\to\infty\) be a sequence of integers. Call some centers
good by a translation-covariant rule of probability tending to one.
We require their radius-\(k_j\) disks to be regular for counting.
A good center \(x\) is called an anchor if all its disks of radius
\(R\ge k_j\) are regular for counting and
\begin{equation}\label{eq:transport-bad}
 \sup_{R\ge k_j}\frac1{|B(x,R)|}
      \int_{B(x,R)}1_{\{y\ \mathrm{bad}\}}T_{k_j}(y)\,dy\le\eta_j .
\end{equation}
These conditions are measurable. The integrals can be checked at
rational radii by continuity. For the line counts use right continuity,
including also the radii \(4j'/m\) for integers \(j'\ge1\) to detect
equality in the strict angular bound. For each radius the maximum
over arcs concerns only a finite set of directions.
We may choose \(\eta_j\to0\) so that the probability of being an
anchor tends to one. Indeed by \eqref{eq:transverse} the expectation
of the integrand tends to zero. Use the weak \((1,1)\) maximal
inequality for disk averages. Its stationary version follows by
bounding the radii first, applying the Euclidean inequality on a
much larger square and averaging by stationarity, then letting the
bound increase.

\begin{lemma}\label{lem:transport-color}
Let \(\delta_j\to0\). Suppose in almost every good radius-\(k_j\)
window all but at most \(\delta_j k_j\) of its lines have one color.
Then for all sufficiently large \(j\) the same color is in the
majority at all anchors in a realization. The threshold is uniform
over all colorings and realizations satisfying these estimates.
\end{lemma}
\begin{proof}
On the good windows \(T_{k_j}^{\ne}\le 6m\delta_j\) almost everywhere,
and everywhere \(T_{k_j}^{\ne}\le T_{k_j}\).
Lemma~\ref{lem:unanimity} and \eqref{eq:transport-bad} show that at
every anchor, for every \(R\ge k_j\), the minority has size at most
\(O_{m,\omega}(\delta_j+\eta_j)R\). The majority cannot change on
increasing the radius by any factor up to two, since the smaller disk
contributes at least \(mR/2\) lines of that color. Finally for two
anchors take \(R\) larger than their distance and compare the
radius-\(R\) disk at one with the radius-\(2R\) disk at the other.
\end{proof}

\subsection{The finite places}

\begin{proposition}\label{prop:transport}
For the system of Section~\ref{sec:banks} there is a stationary set
of centers of probability arbitrarily close to one and a fixed finite
set \(S\) of finite places of \(K\) such that every transition between
their frames is in \(\PGL_d(\OO_v)\) at every finite \(v\notin S\).
Here projective integrality means that some scalar multiple of a
matrix representative is integral with integral inverse.
\end{proposition}

\begin{proof}
Use the same good windows for the families \(B,C\), taking the
intersection of the two sets of anchors. Each has diffuse slope
measure. Take \(k_j\to\infty\). At good centers require that for
each \(D=B,C\) the maximum in \eqref{eq:fullbroad} on this window
is at most \(\delta_j k_j\), for deterministic \(\delta_j\downarrow0\)
sufficiently slow. Also require a fixed finite list, allowed to depend
on \(j\), of nonzero \(K\)-vector representatives for all three
families' labels meeting the window, in the frame at the center.
These conditions have probability tending to one for appropriate
choices, by \eqref{eq:fullbroad}, countability and local finiteness.
All assertions about centers where the coordinates are defined may
be taken on one set of full area in almost every sample, by Fubini.
The frames are compared via the same underlying real coordinates.

For a given \(j\) exclude a finite set \(S=S_j\) of finite places so that
outside \(S\) the listed vectors are integral and primitive and the
ranks of all subsets are unchanged on reduction. Exclude the denominators
and the prime divisors of all nonzero minors. At every remaining place
at most \(\delta_j k_j\) of the labels of family \(D\) in a good
window reduce into any one proper subspace of the reduction of its
coordinate span \(\widehat W_D\).

Fix an anchor \(x\), a finite \(v\notin S\), and \(D=B\) or \(C\).
Write \(G_D\) for the restriction to \(\widehat W_D\) of a transition from the
frame at another good center \(y\) to the frame at \(x\).

Write \(k_v\) for the residue
field. Reduce projective points in the \(x\) frame using primitive
integral representatives at \(v\). Fix a proper vector subspace
\(V_0\lneq \widehat W_D(k_v)\) and color the \(D\) lines by membership of their
reduction in \(\mathbf P(V_0)\). This color is rare at \(x\).
At another good center \(y\), rescale a lift of \(G_D\) over \(K_v\)
to have integral entries with at least one unit. Its reduction
\(\overline G_D\) is nonzero. Away from \(\ker\overline G_D\) the
reduction in the \(x\) frame is the image under \(\overline G_D\) of
the reduction in the \(y\) frame. If
\(\operatorname{im}\overline G_D\subseteq V_0\), the color is therefore
almost full at \(y\). Otherwise its support in that window is contained
in the proper subspace \(\overline G_D^{-1}V_0\), which also contains
the kernel, so it is almost absent.

If \(y\) is an anchor and \(G_D\) is not projectively integral and
invertible at \(v\), its scaled reduction has deficient rank. Taking
\(V_0=\operatorname{im}\overline G_D\) gives opposite majorities at
\(x\) and \(y\), a contradiction for large \(j\). The thresholds in
Lemma~\ref{lem:transport-color} depend only on the geometric window
estimates and the uniform minority bound. Hence the conclusion holds
at once for all \(v\notin S_j\), for both families, and for every pair
of qualifying anchors.

Finally take one matrix lift of the full transition. Its restrictions
on the two coordinate subspaces can each be multiplied by a scalar to
be integral and invertible at \(v\). The two scalars have the same
absolute value, since the image of the common first basis vector is
primitive after either scaling. Thus one scalar works on both subspaces.
Together they span the coordinate lattice, so the resulting matrix and
its inverse are integral. This proves the claimed projective integrality.
Choose \(j\) large enough for the desired probability of the anchor set.
\end{proof}

\section{Normalizing two linear forms at one place}\label{sec:affine}

At the finitely many exceptional places we will compare the sizes of
two linear forms in local frames. The normalization may depend on the
large disk under consideration. We use the maximum of the absolute
values of the entries as the norm of a vector or matrix.

\begin{lemma}\label{lem:affine}
Consider a family of lines in a stationary ergodic system, which may
include additional families and decorations. Suppose the given family
has finite positive length intensity, slopes in a compact interval
and diffuse slope measure
$\nu$. At each root let a measurable
rule on the rooted configuration give its labels as points of
$\mathbf P^{r-1}(F)$, where $F$ is a local field of characteristic zero.
Assume changes of frame are measurable and act by a common projectivity
on all labels. Suppose almost surely that every hyperplane
contains only $o(R)$ of the labels meeting the radius-$R$ disk, uniformly
in the hyperplane.

In a typical realization take a reference frame and two independent
linear forms $T,L$ in it. Write $G_x$ for a measurable lift of the change
from the frame at $x$ to the reference frame. There are $a_R\in F$ and
$b_R\in F^\times$ such that the matrices
\[
   M_R(g)=
   \begin{pmatrix}(T-a_R L)/b_R\\ L\end{pmatrix}G_{Rg},
   \qquad g\ \text{uniform in the unit disk }D,
\]
after a common scalar multiplication of the rows at each $g$ to make
the matrix norm one, stay in a compact set
of rank-two matrices with probability arbitrarily close to one.
Precisely, for each $\epsilon>0$ such a compact set works with probability
at least $1-\epsilon$ for all sufficiently large $R$.
\end{lemma}

\begin{proof}
Write \(J_k(x)\) for the lines meeting \(B(x,k)\), \(q_i(x)\) for
unit representatives in the local frame and \(q_i\) for
representatives in the reference frame. Use the angle \(\omega\)
and enlargement factor \(C\) from Lemma~\ref{lem:unanimity}.
We work first with \(g\) uniform in \(B(0,C)\).

Given \(\delta_R\downarrow0\), we can take integers
\(k=k_R\to\infty\) sufficiently slowly, \(k=o(R)\), so that
\begin{equation}\label{eq:local-forms}
 \frac1k\sup_{\|\ell\|=1}\#\{i\in J_k(Rg):
                  |\ell q_i(Rg)|\le\delta_R\}\longrightarrow0
                    \quad\text{in probability}.
\end{equation}
At the same time \(N_k(Rg)/k\) and \(T_k(Rg)\) converge in
\(L^1\) to their positive limits in Section~\ref{sec:transport}.
To see this, first work at the random origin under the stationary
law. For fixed \(k\) the maximum in \eqref{eq:local-forms} decreases
to the exact hyperplane maximum as the threshold decreases to zero,
by compactness and finiteness of the window. After division by \(k\),
the latter tends to zero in probability as \(k\to\infty\).
Use the spatial ergodic theorem on the original sample for each fixed
integer \(k\), positive rational threshold and rational error bound,
and also for the absolute deviations of the two counts from their
limits. Choose a sequence of fixed integer radii tending to infinity
and positive rational thresholds tending to zero so that the stationary
exceptional probabilities and the two mean absolute deviations tend
to zero. Start each successive stage of the diagonal only when the
fixed spatial tests of that stage have converged to the required
accuracy, its radius is negligible compared with \(R\), and
\(\delta_R\) stays below its threshold thereafter. Thus one
full-measure set works even for thresholds chosen subsequently on
the realization.

Allow now any rank-two map from the reference space to \(F^2\)
at each \(R\), and write \(M_R(g)\) for its matrix in the local
frame, scaled to norm one. Write \(z_i\in\mathbf P^1(F)\) for the
image of each label in the reference description, assigning a
fixed point to any label in the kernel. On a subsequence suppose
the empirical probability measures of \(z_i\) for \(i\in J_R(0)\)
converge weakly to \(\mu\). We claim that every atom of \(\mu\)
has mass one.

Use the continuous function
\[
          \Delta([u],[v])=\frac{|\det(u,v)|}{\|u\|\|v\|}
\]
on pairs of projective points. Fix \(z\) and a unit row \(p\)
with kernel \(z\), so \(\Delta([u],z)=|pu|/\|u\|\).
Pass to a further subsequence on which the laws of
\(t_R(g)=\|pM_R(g)\|\) converge. Choose \(\alpha_R\downarrow0\)
so slowly that the empirical fraction with
\(\Delta(z_i,z)\le\alpha_R\) tends to \(\mu(\{z\})\), and
\[
        \PP_g(\alpha_R^2<t_R(g)<\sqrt{\alpha_R})\longrightarrow0 .
\]
This follows by diagonalizing over fixed continuity thresholds
decreasing to zero for the two limiting laws.

Color a line red if \(\Delta(z_i,z)\le\alpha_R\) and blue otherwise.
Use \eqref{eq:local-forms} with \(\delta_R=r\sqrt{\alpha_R}\).
At \(t_R\le\alpha_R^2\) all labels in \(J_k(Rg)\) are red except
possibly those with \(\|M_R(g)q_i(Rg)\|\le\sqrt{\alpha_R}\),
since \(|pM_R(g)q_i(Rg)|\le r\alpha_R^2\).
At \(t_R\ge\sqrt{\alpha_R}\) a red line satisfies
\(|\ell q_i(Rg)|\le r\sqrt{\alpha_R}\) for the unit row \(\ell\)
obtained by rescaling \(pM_R(g)\). This includes any kernel
exception. In the first case use a row of \(M_R(g)\) of norm one.
It follows that the local minority count divided by \(k\) tends to
zero in probability. Since \(N_k(Rg)/k\) is bounded in probability,
\(T^{\ne}_k(Rg)\) tends to zero in probability, and also in mean by
uniform integrability from the bound by \(T_k(Rg)\).
Lemma~\ref{lem:unanimity} gives \(o(R)\) minority lines in \(J_R(0)\).
This proves the claim about atoms.

Now form the finite ratios $T(q_i)/L(q_i)$ in the reference frame for
$i\in J_R(0)$ with $L(q_i)\ne0$. Only $o(R)$ labels are omitted and
every value occurs $o(R)$ times, uniformly. Take a smallest closed ball
containing at least half these ratios. Its center is $a_R$ and its
positive radius is $|b_R|$ for some $b_R\in F^\times$, by finiteness
and local compactness. Use the map in the statement. No subsequential
limit $\mu$ is a point mass. At least half the limiting mass is in the
closed unit ball, and concentration at a finite point would put almost
all ratios after rescaling in a ball of radius less than one, contrary
to minimality. Consequently all such limits are atomless.

Return now to \(g\) uniform on the unit disk \(D\). If the asserted
compactness failed, on a subsequence all $2\times2$ minors
of the normalized $M_R(g)$ would have absolute value at most
$\xi_R\downarrow0$ on a set of $g$ of measure bounded below. This uses
compactness of the unit sphere. We may restrict to \(B(0,1-\gamma)\)
for fixed sufficiently small \(\gamma>0\) and still have positive
measure bounded below. Thus \(J_k(Rg)\subset J_R(0)\) for large \(R\)
when \(k=o(R)\). Use \eqref{eq:local-forms} on a new slow diagonal with
\(\delta_R=\xi_R^{1/4}\). At all but a vanishing part of this set
there are \(\gg k^2\) pairs in \(J_k(Rg)\) making angle at least
\(\omega\), by \eqref{eq:transverse}, with
\(\|M_R(g)q_i(Rg)\|\ge\xi_R^{1/4}\) on both labels. Indeed a row
of norm one excludes only \(o(k)\) of \(O(k)\) labels in probability.
For every such pair expansion of the determinant in minors gives
\(\Delta(z_i,z_j)\ll_r\xi_R^{1/2}\).

A fixed pair occurs on area
$O((k/R)^2)$ by transversality of the two strips. Integration therefore
gives $\gg R^2$ such pairs in $J_R(0)^2$. Passing to a weak limit of
the empirical measures, their product gives positive mass to the
diagonal, contrary to atomlessness.
\end{proof}

\section{Making the coefficients constant}\label{sec:finish}

Apply Proposition~\ref{prop:transport} to the families from
Section~\ref{sec:banks}. We have a number field $K\subset\R$ and
measurable $K$-frames. The three spans $U_D$ are defined over $K$,
have codimension at most one in $V$, and any two sum to $V$.
The bound \eqref{eq:fullbroad} persists over
every completion $K_v$, by preservation of ranks. Choose the set of
centers in Proposition~\ref{prop:transport} to have probability greater
than $9/10$. Call these centers regular. Enlarge the resulting finite set $S$
to include all archimedean places. Write $v_0$ for the displayed real
embedding. We use the ordinary modulus at complex places, and
$|a|_v=(N\mathcal P)^{-\operatorname{ord}_{\mathcal P}(a)}$ at the place
of a prime ideal $\mathcal P$.

In a typical realization fix a regular reference frame and write
$G_x$ for a measurable $K$-linear lift from the frame at $x$ to this one. As usual
we choose the reference center by Fubini so that the comparisons hold
at almost every qualifying $x$. In local coordinates use measurable
$K$-bases of each $U_D$, chosen by enumeration. We will work at centers
where these bases belong to a fixed finite list. This condition can be
imposed with probability arbitrarily close to one, by countability.

\subsection{Comparing three local scales}

For each $v\in S\setminus\{v_0\}$ put $F=K_v$ and extend scalars to $F$.
We will choose a linear form $P_D$ on each reference span $U_D$,
possibly depending on $v$ and $R$, such that
\begin{equation}\label{eq:scale}
  \|P_A G_x|_{U_A(x)}\|\asymp
  \|P_B G_x|_{U_B(x)}\|\asymp
  \|P_C G_x|_{U_C(x)}\|>0 .
\end{equation}
Here $U_D(x)$ is the local span in its chosen basis. For any prescribed
small $\epsilon>0$, the estimates will hold at all centers $x\in B(0,R)$
with the listed bases outside an exceptional set of relative area
$\le\epsilon$, for all large $R$. Constants may depend on $\epsilon$
and the finite list, but are independent of $R$ and $x$.

If all three spans are $V$, use the same nonzero form in each.
Otherwise, if there is a family with an atomic slope, choose this
family as $A$. When there is none choose any family whose span is
a hyperplane as $A$. This ensures that $B,C$ have diffuse slope
measures and that $U_A$ is a hyperplane. Indeed for an atom $s$ of a
family the line count applied
to the subfamily of slope $s$ places a positive proportion of its
labels in the hyperplane $w_1=s w_0$ in the original lift.
By \eqref{eq:fullbroad} its span must be that hyperplane. There is at
most one such family. Our original choice of $B,C$ was diffuse. Put $H=U_A$ and let $L$ have kernel $H$.
We will use $P_B=P_C=L$ on the respective spans. Their norms in
\eqref{eq:scale} are comparable to $\|L G_x\|$, since the local kernel
is $U_A(x)$ and neither other span lies in it. Here and below these
comparisons are uniform because the listed bases are finite.

If one of $B,C$ spans $V$, use that family in Lemma~\ref{lem:affine}
with $L$ and any independent form $T$. Take $P_A=T|_H/b_R$.
Take the pair of rows
\[
       (T-a_R L)G_x/b_R,\qquad L G_x .
\]
After common rescaling to matrix norm one, this pair lies in a compact
set of independent pairs except on the stated exceptional set.
The restriction of the first row to the kernel of the
second has norm comparable to the second row's norm. Indeed this
restriction never vanishes on the compact set of pairs with each
listed kernel. The norm comparison is unchanged by the common rescaling.
On this kernel the original first row is $P_A G_x$, as needed.

If $B,C$ both span hyperplanes, take $T$ with kernel $U_B$.
When $T|_{U_C}$ and $L|_{U_C}$ are independent, apply
Lemma~\ref{lem:affine} on $U_C$ to their restrictions. The same compactness
conclusion holds for the two rows on $V$. In fact both rows belong to
the plane spanned by the annihilators of $U_A(x)$ and $U_B(x)$.
Restriction to $U_C(x)$ is injective on that plane by independence,
and the inverse on the image is uniformly bounded by finiteness of
the list. Thus the same choice $P_A=T|_H/b_R$ works. In the remaining
case $T|_{U_C}=\beta L|_{U_C}$ for some $\beta\ne0$. Put
$P_A=T|_H/\beta$. Then $T G_x/\beta$ and $L G_x$ agree on $U_C(x)$,
where neither vanishes identically. Each of their full norms is
comparable to its restricted norm, by the fixed kernels on the finite
list. The same applies to $T G_x/\beta$ restricted to $U_A(x)$.
This proves \eqref{eq:scale} in every case.

\subsection{Local representatives}

In the reference frame set $h_v(q)=|P_D(q)|_v$ for a vector on a label
of family $D$ at a place just treated, and set $h_v(q)=\|q\|_v$ at
every $v\notin S$. These functions are homogeneous of degree one
in the local absolute value. They need only be positive on the
representatives of the sites we use. We show that for each of $\gg R^2$ sites there is a regular
center $x$, allowed to depend on the site, and there are representatives
$q_i,q_j,q_k$ of its three labels in the frame at $x$, drawn from
one fixed finite list in $K^d$, satisfying
\begin{equation}\label{eq:local-ratios}
   h_v(G_x q_i)\asymp h_v(G_x q_j)\asymp h_v(G_x q_k)>0
    \qquad(v\ne v_0),
\end{equation}
with equality outside a fixed finite set of places.

Choose a sufficiently large fixed integer $k$. With probability greater
than $9/10$ the disk of radius $k$ contains at least $c k^2$ marked
sites, meets at most $C k$ lines, and in each family at most $\delta k$
of those lines have labels in any proper subspace of its span.
Here $c>0$ and $C$ are fixed first by ergodicity and the line count,
then $\delta>0$ is chosen with $3|S|C\delta<c/2$, and finally $k$ by
\eqref{eq:fullbroad}. We can require in addition the finite list of
bases above and a finite list of nonzero local $K$-representatives
for \emph{all} labels meeting this disk, still with probability greater
than $4/5$, by countability and local finiteness. By spatial ergodicity
and \eqref{eq:scale} with $|S|\epsilon<1/10$, a positive proportion
of centers in $B(0,R)$ satisfy all these requirements, regularity of the center,
and all the norm comparisons simultaneously.

At such a center, rescale each of the three restricted rows at each
$v\in S\setminus\{v_0\}$ to norm one in the chosen basis. On all but at most
$\delta k$ lines per family per place, its absolute value on the
listed representatives is bounded above and away from zero uniformly.
Indeed, on a finite list, points where a unit form has absolute value
below a sufficiently small fixed threshold must be contained in a
proper subspace. Otherwise a convergent sequence of unit forms would
annihilate a spanning subset in the limit. Discard the sites on the
exceptional lines. Each costs at most $Ck$ sites by linearity, leaving
at least $c k^2/2$ sites with \eqref{eq:local-ratios} at the treated
places by \eqref{eq:scale}. Outside $S$, projective integrality of $G_x$
preserves ratios of maximum norms exactly. The listed vectors have
bounded norm ratios there, equal to one except at a fixed finite set
of primes. This proves \eqref{eq:local-ratios}. Integrating over the
centers gives $\gg R^2$ distinct sites since each contributes at most
$\pi k^2$. Choose one witnessing center for each. The sites use $O(R)$
labels by the line count in $B(0,R+k)$.

\subsection{Normalization over the number field}

For each used label choose just one representative $Q$ in the reference
frame over $K$, used at all its sites. The representatives can depend
on $R$. We can arrange
\[
             C_K^{-1}\le h_v(Q)\le 1\qquad (v\ne v_0)
\]
with equality to one outside a fixed finite set of places.
Indeed, start with any representative $Q$ and put
$H_Q=\prod_{v\ne v_0}h_v(Q)^{n_v}$, with $n_v=2$ for complex places
and $1$ otherwise. All factors are positive by \eqref{eq:local-ratios}
and almost all are one. The fractional ideal
\[
   I=\{a\in K: |a|_v h_v(Q)\le1\text{ at every finite }v\}
\]
has norm $\prod_{v\ {\rm finite}}h_v(Q)$, since each finite-place
value is a power of the corresponding prime norm. Its covolume in the
archimedean embedding is a fixed multiple of this norm. By Minkowski's
convex body theorem \cite[Chapter~I]{Neukirch}, some nonzero $a\in I$
satisfies $|a|_{v_0}\le C_K H_Q$ and
$|a|_v\le h_v(Q)^{-1}$ at every other archimedean place. Indeed the
product of these intervals and complex disks has volume a sufficiently
large multiple of the covolume when $C_K$ is large. By the product
formula,
\[
   \prod_{v\ne v_0}h_v(aQ)^{n_v}=H_Q/|a|_{v_0}\ge 1/C_K.
\]
Every factor is at most one. This proves the bounds after replacing
$Q$ by $aQ$, and at finite places of norm greater than $C_K$ the value
must be one.

At a chosen site write $Q_i=\lambda_i G_xq_i$ and likewise for $j,k$,
with $\lambda_i,\lambda_j,\lambda_k\in K^\times$. By homogeneity,
\[
 \left|\frac{\lambda_i}{\lambda_j}\right|_v
   =\frac{h_v(Q_i)}{h_v(Q_j)}
      \frac{h_v(G_x q_j)}{h_v(G_x q_i)}\qquad(v\ne v_0).
\]
These ratios are uniformly bounded above and below and equal one in
absolute value outside a fixed finite set. The product formula bounds
the remaining absolute value as well. Hence the ratios belong to a
fixed finite subset of $K^\times$, since the finite-place bounds put
them in a fixed fractional ideal and the archimedean bounds in a compact
set in its lattice embedding.

The three distinct local projective points at a site are collinear.
Their unique linear relation up to scale is over $K$, has all
coefficients nonzero and comes from a fixed finite list. Combining it
with the finitely many ratios, we obtain by pigeonholing $\gg R^2$
marked sites with the same relation
\[
                aQ_i+bQ_j=cQ_k,\qquad abc\ne0,
\]
in the order of the three families. The lower bound is uniform in $R$.
The coefficients can depend on $R$.

At the displayed real embedding, choose a real linear functional
injective on the finitely many representatives in each family after
multiplication by $a,b,c$ respectively. This is possible by avoiding
finitely many proper hyperplanes, since distinct labels represent
distinct projective points. The resulting coordinates satisfy
$x_i+y_j=z_k$. Ordering each family by its coordinate makes every
link monotone. Thus for every sufficiently large $R$ the disk
$B(0,R+k)$ contains $\gg R^2$ ordered sites on $O(R)$ labels, with
constants independent of $R$. This contradicts the failure of
$\mathcal E$, as required for Lemma~\ref{lem:stationary-abundance}.
\hfill$\square$

\section{The sharp proportion and stability}\label{sec:sharp}

Here we deduce a sharp asymptotic constant from the proposed theorem.
Assume a fixed bound \(b_0\) on collinearity. Let \(t\) count any
selection of unordered collinear triples, now allowing repeated
supporting lines. For an irreducible real cubic \(E\), write \(t(E)\)
for the number of these triples it carries. Put
\[
       M=\max_E |P\cap E|,\qquad T=\max_E t(E).
\]
As before irreducibility is over \(\C\). For \(0<x\le1\) put
\[
 k=\lfloor 1/x\rfloor,\qquad
 \Phi(x)=k x^2+(1-kx)^2,\qquad \Phi(0)=0 .
\]
This is continuous and strictly increasing, with \(\Phi(x)\le x\).

\begin{corollary}\label{cor:profile}
Uniformly as \(n\to\infty\) with \(b_0\) fixed,
\begin{equation}\label{eq:profile}
  \frac{6t}{n^2}\le\Phi\left(\frac{\sqrt{6T}}{n}\right)+o(1)
                  \le\Phi\left(\frac{M}{n}\right)+o(1).
\end{equation}
In particular if \(t\ge c n^2\) with \(0<c<1/6\), one irreducible
real cubic contains at least \((x_c-o(1))n\) points and carries at least
\((x_c^2-o(1))n^2/6\) selected triples, where
\begin{equation}\label{eq:sharp-constant}
 x_c=\Phi^{-1}(6c)
     =\frac{k+\sqrt{k((k+1)6c-1)}}{k(k+1)},
       \qquad k=\lfloor 1/(6c)\rfloor .
\end{equation}
Both bounds are asymptotically sharp, even with no four collinear.
\end{corollary}

\begin{proof}
Repeatedly choose a cubic carrying the maximum number \(t_i\) of
as yet uncovered selected triples and remove those triples. Use
distinct irreducible real cubics \(E_i\), stopping if the maximum
is zero and padding the counts by zeros. Thus \(t_1=T\).
Write \(m_i=|P\cap E_i|\) with zero padding as well.
Because each pair on an irreducible cubic occurs in at most one
triple carried by that cubic, and by B\'ezout for two different cubics,
\[
       6t_i\le m_i(m_i-1),\qquad
       \sum_{i\le J}m_i\le n+9\binom J2 .
\]
For every fixed \(\varepsilon>0\), after \(J=O_{\varepsilon,b_0}(1)\)
steps fewer than \(\varepsilon n^2\) triples remain, for all sufficiently
large \(n\). Indeed whenever at least this many remain the marked
theorem, after thinning to distinct supports, guarantees the removal
of \(\gg_{\varepsilon,b_0} n^2\). There are \(O_{b_0}(n^2)\) triples
to begin with.

Pass to a subsequence on which \(6t/n^2\), \(M/n\) and each
\(\sqrt{6t_i}/n\) converge, and denote the last limits by \(a_i\).
The preceding bounds give
\[
     \sum_i a_i\le1,\qquad
     \lim\frac{6t}{n^2}=\sum_i a_i^2,\qquad
     a_1\ge a_2\ge\cdots\ge0.
\]
For \(a_i\le x\) the sum of squares is at most \(\Phi(x)\).
Indeed the largest value is obtained by filling coordinates to \(x\)
one at a time until total mass one is reached. This follows first
for finite lists by moving mass from a smaller to a larger coordinate,
then for infinite lists by truncation. Taking \(x=a_1\) proves
\eqref{eq:profile} by the subsequence criterion, and inversion gives
\eqref{eq:sharp-constant}. The cubic attaining \(T\) gives both bounds.

For sharpness, an explicit example with \(m\) points and
\(m^2/6+O(m)\) triples is the cyclic subgroup on the acnodal cubic
\(y^2=x^2(x-1)\), as in~\cite[Section~2]{GT}. Use the point
\([0:1:0]\) for \(j=0\) and otherwise
\[
       u=\cot(\pi j/m),\qquad (x,y)=(1+u^2,u(1+u^2))
                  \quad (1\le j<m).
\]
For three distinct indices collinearity is equivalent to their sum
being zero modulo \(m\). Indeed the nonvertical line equation gives a
monic cubic in \(u\) with coefficient of \(u\) equal to one, so the
pairwise products sum to one, the sine addition formula. The vertical
case uses opposite parameters. At most \(3m\) ordered zero sums have
a repeated index. The curve is irreducible since \(x-1\) is not a
square in \(\C(x)\).

Use copies in general projective position of sizes proportional to
\[
             \underbrace{x_c,\ldots,x_c}_{k\ \mathrm{times}},
                         \quad 1-kx_c ,
\]
omitting a zero part. To ensure the lower bound \(t\ge cn^2\) exactly,
move mass \(n^{-1/3}\) from a smallest positive part to a different
largest one before rounding the sizes to integers summing to \(n\).
There are at least two positive parts. This increases the sum of
squares by at least \(2n^{-2/3}\), more than enough for the
\(O(n)\) losses in the triple count. The copies may be placed so
that their points are distinct, there are no mixed collinear triples,
and no point of one lies on another's cubic. Each forbidden incidence
excludes only a proper algebraic condition on the projectivities.
There are no four collinear, and a generic affine chart contains all
points. Any other cubic meets the union in at most \(9(k+1)\) points,
by B\'ezout. This proves sharpness.
\end{proof}

\paragraph{Stability.}
Suppose \(M/n\to x>0\) and \(6t/n^2\to\Phi(x)\). Then, up to changing
\(o(n)\) points, \(P\) is a union of finite subgroup cosets on
distinct irreducible cubics, of proportions
\(x,\ldots,x,1-\lfloor1/x\rfloor x\) as above, omitting a zero part.
Each coset \(z+H\) satisfies \(3z\in H\) with a flex as origin.

Indeed equality in the sum-of-squares bound requires total mass one,
and at most one nonzero coordinate below \(x\), since otherwise a
transfer strictly increases the sum. Thus the positive \(a_i\) have
exactly the listed proportions. For these finitely many indices
\(m_i/n\to a_i\) and \(6t_i=(1-o(1))m_i^2\), by the bound on
\(\sum m_i\). Their union accounts for all but \(o(n)\) points.
The argument applies on every convergent subsequence, giving the
stated asymptotics for the greedy choices.

On each such cubic take \(A\) to be the nonsingular points of \(P\)
on it. A singular point cannot participate in a triple on the cubic
by intersection multiplicity. Use the usual abelian group law on the
smooth real locus with a flex as origin~\cite[Section~2]{GT}, in
which collinear triples sum to zero. For \(N=|A|\) all but \(o(N^2)\)
pairs \(a,b\in A\) have \(-a-b\in A\).
Consequently there is \(B\subseteq A\) of size \((1-o(1))N\) such
that \(|A\cap(-a-A)|=(1-o(1))N\) uniformly for \(a\in B\).
Composing two reflections shows
\(|A\cap(A+d)|=(1-o(1))N\) uniformly for \(d\in H=B-B\).
Thus \(|B\cap(B+d)|>|B|/2\) for every \(d\in H\). For \(d,e\in H\)
the sets \(B+d,B+e\) meet in \(B\), so \(d-e\in H\). This proves
that \(H\) is a subgroup. Summing the intersection bound over \(d\)
gives \(|H|\le(1+o(1))N\). Since \(B\) lies in a coset \(z+H\),
this coset differs from \(A\) by \(o(N)\) points. Some zero-sum
triple lies in \(B\), giving \(3z\in H\).

\appendix
\section{A bounded error term for fixed density}\label{sec:bounded}

We now sharpen the conclusion of Section~\ref{sec:sharp}.
The preceding arguments are independent of this appendix. We use the uniform Mordell--Lang
theorem for abelian varieties and a theorem of Beukers and Smyth for
the two-dimensional torus.

\begin{theorem}\label{thm:bounded}
Fix \(0<c<1/6\) and \(b_0\). With the notation of
Section~\ref{sec:sharp}, suppose \(t\ge cn^2\). Then
\[
             M\ \ge\ \sqrt{6T}\ \ge\ x_c n-O_{c,b_0}(1).
\]
The cubic attaining \(T\) itself has at least this many points.
For every sufficiently large \(n\) there are examples with no four
collinear, \(t\ge cn^2\) and \(M\le x_c n+O_c(1)\).
\end{theorem}

The point of the refinement is to control triples using more than one
of the approximate cosets in the stability statement. A large finite
subgroup on a real irreducible cubic is possible only on a smooth
cubic or on a singular cubic with an isolated real node, also called
an acnodal cubic~\cite[Theorem~2.5]{GT}. Over \(\C\) the smooth loci
of these two types are an elliptic curve and \(\mathbf G_m\),
respectively. For the latter its smooth projective model is
\(\mathbf P^1\) and the two preimages of the node are \(0,\infty\).
This description also follows from the parametrization in
Section~\ref{sec:sharp} by a fractional linear change from the
cotangent parameter to the circle parameter.

\subsection{Pairs seen from one point}

\begin{lemma}\label{lem:pencil}
Let \(E,F\) be real irreducible plane cubics of the two indicated
types, possibly equal, and let \(A,B\) be finite subgroup cosets
in their smooth real loci, consisting of torsion points and of
sizes at most \(N\). For \(p\in\mathbf P^2(\R)\) count pairs \((a,b)\in A\times B\) such that
\(a,b,p\) are distinct and collinear. If \(E=F\) consider only
\(p\notin E\). Outside \(O(1)\) exceptional centers \(p\), the count
is
\[
 \begin{cases}
 O(1)&\text{if the two types agree},\\
 O(N^{2/3})&\text{if the types differ}.
 \end{cases}
\]
All constants are absolute.
\end{lemma}

\begin{proof}
Exclude singular centers on either curve, and when the curves differ
exclude \(E\cap F\). Projection from \(p\) to the pencil of lines
through it gives morphisms \(f,g\) on the smooth projective models
of \(E,F\) of degrees two or three. Indeed one removes a simple
base point when \(p\) lies on the smooth locus. The desired pairs
satisfy
\[
                              f(a)=g(b).
\]
Each component of this correspondence projects onto each factor with
degree at most three. The number of components is at most three.

\paragraph{Equal types.}
In the elliptic case the product polarization from divisors of degree
one on the two factors gives degree at most six for each component.
By the uniform Mordell--Lang theorem of Gao, Ge and K\"uhne
\cite[Theorem~1.1]{GGK}, applied to the torsion subgroup of rank
zero, there are \(O(1)\) torsion pairs outside components that are
translates of positive-dimensional abelian subvarieties.
In the acnodal case the correspondence on the torus has an equation
of bidegree at most \((3,3)\), obtained by cross multiplication.
Apply Beukers and Smyth~\cite[Section~4.1]{BS} to the irreducible
factors. The bounded Newton areas give \(O(1)\) torsion pairs
outside translates of one-dimensional subtori.

We show that such a translate in either case gives only the diagonal,
or else one of a bounded number of exceptional centers. Its two
projections are, up to translations, isogenies \(\alpha,\beta\)
from a common one-dimensional algebraic group, with trivial
intersection of kernels. A nonzero element of \(\ker\alpha\) would
give a nonidentity translation preserving \(g\), via \(\beta\).
No such translation exists. In the elliptic case the quotient by the
finite cyclic translation group is elliptic, so its nonconstant map
to \(\mathbf P^1\) has degree at least two. Composing with the quotient
would give degree at least four. In the torus case a cyclic group
of translations of order \(s>1\) gives factorization through
\(z\mapsto z^s\). The degree being two or three, the remaining map is
fractional linear. But \(0,\infty\) have the same projection from
\(p\), since both give the node, a contradiction. The same argument
works for \(\ker\beta\).

Thus both isogenies are isomorphisms and the component is the graph
of an isomorphism \(\varphi\) of the smooth loci with
\(f=g\circ\varphi\). The degrees must agree. Our exclusions imply
that \(p\) is off both cubics. We claim that \(\varphi\) is induced
by a projectivity of the plane. For smooth cubics the pencil is
base-point-free, so
\(\varphi^*\OO_F(1)=\OO_E(1)\), by pulling back \(\OO_{\mathbf P^1}(1)\).
Both plane embeddings use the full three-dimensional spaces of
sections, proving the claim. For acnodal cubics the isomorphism
extends to the normalizations, preserving \(\{0,\infty\}\).
Choose plane coordinates with \(p=[0:0:1]\). On a common
\(\mathbf P^1\) the two parametrizations by triples of binary cubics
can be taken with the same first two forms, since these coprime
pairs define the same map to the pencil. All forms in either triple
satisfy the same one linear condition relating evaluation at \(0\)
and \(\infty\). The condition is fixed by the common pair because
the two parameter values represent one node in each parametrization
and the first two coordinates do not simultaneously vanish there.
Thus both triples span the same three-dimensional space of forms,
again proving the claim.

There are absolutely boundedly many projectivities taking \(E\)
to \(F\). For smooth cubics an automorphism as a plane curve permutes
the nine complex flexes, which contain a projective frame. Indeed
choose three noncollinear flexes and then a flex outside the three
sides, which contain at most six flexes in all. In the acnodal
case the three distinct complex flexes determine the automorphism
of the normalization. The flex counts follow also from the
three-torsion description with a flex as origin. Restriction to
either curve determines a projectivity since the curve contains a
projective frame. Each isomorphism other than the identity on the
same curve gives at most one center, since the lines joining
\(a\) to \(\varphi(a)\) for varying \(a\) cannot all be the same.
The identity on the same curve gives only \(a=b\), excluded here.

\paragraph{Different types.}
Take \(E\) smooth and the other smooth locus a torus with coordinate
\(z\). In \(E\times\mathbf P^1\) let \(Y\) be the full correspondence
defined by \(f(a)=g(z)\), and put
\[
                        U=\{a:f(a)=g(0)\}.
\]
We have \(1\le |U|\le3\). If \(d\notin U-U\), the translation
\((a,z)\mapsto(a+d,\lambda z)\) with \(\lambda\ne0\) takes at most
\(O(1)\) points of \(Y\) back into \(Y\). Indeed no component can
map into \(Y\), since each has a point above \(z=0\). On the
normalization of each component the two maps \(f(a+d)\) and
\(g(\lambda z)\) have degrees at most nine apiece. Their equality
therefore holds for at most eighteen points, by pulling back the
diagonal divisor of \(\mathbf P^1\times\mathbf P^1\).

We apply this observation to short steps in the two cyclic orders.
Each real component of either group is a circle, with the finite
coset equally spaced on every component it meets in circle group
coordinates. Cut the pencil at one value and the real source circles
at its preimages and all critical points. This requires \(O(1)\)
cuts since both maps have degree at most three and the genera are
at most one, by Riemann--Hurwitz. Pairs at the cuts cost \(O(1)\).
On a pair of remaining intervals the two index orders of the
solutions agree up to reversal, since both projections are strictly
monotone there.

List the solutions on this pair of intervals in the first order.
From each except the last ten take a step to one of the next ten
so that the displacement \(d\) in \(E\) is outside \(U-U\).
There are ten distinct candidates and at most nine forbidden values.
The sum of the absolute index gaps in both cosets over the chosen
steps is \(O(N)\), as each elementary gap is used at most ten times.
Thus \(O(N/K)\) steps have a gap larger than \(K\). The rest use
only \(O(K^2)\) translations, since the signed index differences fix
the two group displacements. Each such translation occurs \(O(1)\)
times by the preceding paragraph. Taking \(K=\lceil N^{1/3}\rceil\)
proves the bound.
\end{proof}

\subsection{Absorbing the exceptional points}

\begin{proof}[Proof of Theorem~\ref{thm:bounded}, lower bound]
Write \(x=x_c\), \(k=\lfloor 1/x\rfloor\), \(r=1-kx\).
We prove a little more. On any sequence with \(t\ge cn^2\) and
\(D=\sqrt{6T}\le xn+C\), where \(C\ge0\) is fixed, we have
\(D=xn+O_{c,b_0,C}(1)\), and the coset description holds up to
changing \(O_{c,b_0,C}(1)\) points. Taking \(C=0\) suffices for the
lower bound.

By \eqref{eq:profile}, \(D/n\to x\) and \(6t/n^2\to\Phi(x)\).
The proof of stability in Section~\ref{sec:sharp} applies also
under this hypothesis on \(D\). Indeed \(a_1=\lim D/n=x\), which
is the only cap needed there. Thus we have a fixed number of
distinct cubics \(E_i\) with cosets \(Z_i=z_i+H_i\), \(3z_i\in H_i\),
having proportions \(a_i=x\) for \(1\le i\le k\) and one more
\(a_{k+1}=r\) if \(r>0\). All their points are torsion.
Use as good points on \(E_i\) the points of \(P\cap Z_i\)
on none of the other \(E_j\). Write \(g_i\) for their counts,
\(b=n-\sum g_i=o(n)\) for the number of remaining points,
and \(v_i=\min(g_i,D)=a_i n+o(n)\).

We claim that
\begin{equation}\label{eq:absorb}
          6t\le\sum_i v_i^2+O_{c,b_0}(n+b n^{2/3}+b^2).
\end{equation}
Triples of good points from a single coset contribute at most
\(v_i^2\) to \(6t\), by the definitions of \(g_i,T\).
For a triple of good points from more than one coset, two points
come from cubics of the same type. If from the same cubic, the third
point lies off it. Apply Lemma~\ref{lem:pencil} to the pair with the
third point as center. This costs \(O(n)\) over all centers, since
each of the \(O_c(1)\) exceptional centers belongs to only
\(O_{b_0}(n)\) triples. For triples with just one remaining point
use that point as center. The same bound and the mixed estimate
give \(O(n+b n^{2/3})\) in all. If both good points are on one
cubic and the center is on it too, the center necessarily lies in
the same coset since \(3z_i\in H_i\). It must therefore be one of
the \(O_c(1)\) excluded intersection points. Finally two remaining
points cost \(O_{b_0}(b^2)\) by counting pairs. This proves the claim.

Put \(d_i=a_i n-v_i\), \(s=\sum d_i=n-\sum v_i\ge b\).
For \(i\le k\) we have \(d_i\ge-C\). Thus
\[
 \sum a_i d_i=(x-r)\sum_{i\le k}d_i+r s
             \ \ge\ \kappa_c\sum |d_i|-O_c(C)
\]
for some \(\kappa_c>0\). Indeed \(0\le r<x\), and if \(r>0\)
the last absolute value is at most \(s+\sum_{i\le k}|d_i|\).
For \(r=0\) there is no last part. Expand \eqref{eq:absorb} using
\(\sum a_i^2=6c\) to obtain
\[
   2n\sum_i a_i d_i
       \le \sum_i d_i^2+O_{c,b_0}(n+b n^{2/3}+b^2).
\]
As \(b\le\sum |d_i|=o(n)\), all terms on the right except \(O(n)\)
are \(o(n)\sum |d_i|\). Absorbing gives \(\sum|d_i|=O(1)\),
hence \(b=O(1)\), \(D\ge v_1=xn-O(1)\), and \(g_i=a_i n+O(1)\).

To check the strengthened stability, let \(h_i=|Z_i|-g_i=o(n)\).
The differences between \(g_i^2\) and six times the numbers of
selected triples wholly among the good points in group \(i\)
are nonnegative and total \(O(n)\), by the preceding bounds.
Each missing point of \(Z_i\) is the negative sum of at least
\(|Z_i|-2h_i\) ordered pairs of good points. Such pairs do not
contribute to the triples just counted. Thus \(h_i=O(1)\) for every
\(i\), proving the assertion.
\end{proof}

\subsection{Configurations attaining the bound}

\begin{proof}[Proof of Theorem~\ref{thm:bounded}, examples]
Continue with \(x,k,r\) as above. In a cyclic example of size \(m\)
from Section~\ref{sec:sharp} there are exactly
\[
                    \frac{m^2-3m+2\gcd(m,3)}6
\]
triples, by inclusion-exclusion for the three pair equalities
among ordered zero sums.

When \(r>0\), give each of the first \(k\) copies size
\(\lfloor xn\rfloor\) and the last the balance. Before constructing
the examples transfer \(L=k+\lceil 3/(2(x-r))\rceil\) points
from the last size to the first. The sum of squares exceeds
\(6cn^2\) by at least \(2(x-r)n(L-k\{xn\})\ge 3n\), by expansion
about the ideal sizes \(xn,\ldots,xn,rn\). Choose the copies in
general position as in Section~\ref{sec:sharp}.

Suppose \(x=1/k\), so \(k\ge2\). We now let \(k\) cyclic examples
have exactly one common triple and otherwise disjoint point sets.
Choose sizes \(m_i=n/k+O_k(1)\) with sum \(n+3(k-1)\).
On each cubic choose a collinear triple, identifying the triples
by projectivities. Their common line contains just these three
points in the union. All other mixed triples can be avoided.
Indeed take the line as the line at infinity temporarily and vary
the copies by independent translations. Collinearity involving
finite points from different copies is a proper algebraic condition
on the translations. By the same freedom we can exclude collisions, coincidences
of the cubics and incidences of a finite point of one copy with
the cubic of another. Finally change the
chart to put every point in the affine plane. There are exactly
\(n\) points, with no four collinear.

Put \(\bar m=(n+3(k-1))/k\). The number of triples multiplied by six is
\[
 \sum_i\big(m_i^2-3m_i+2\gcd(m_i,3)\big)-6(k-1)
   =\frac{n^2}k+\frac{3(k-2)}k n
      +\sum_i (m_i-\bar m)^2+O_k(1).
\]
For \(k\ge3\) this suffices. When \(k=2\), choose the two sizes
to differ by at least ten and at most eleven. The constant term
outside the sum of squared deviations is then at least
\(9/2-9+4-6=-13/2\), more than compensated by the deviations.
In both constructions each chosen cubic has at most \(xn+O_c(1)\)
points of the union, and any other cubic has at most \(9(k+1)\)
by B\'ezout. This finishes the proof.
\end{proof}

\subsection{Why an additive loss can be necessary}

For each fixed \(0<c\le1/12\) there are arbitrarily large
examples with no four collinear, \(t\ge cn^2\) and \emph{strictly fewer}
than \(x_c n\) points on every cubic. In particular, at \(c=1/(6k)\),
\(k\ge2\), the guarantee \(6cn\) itself can fail. Here we count all
triples and put \(x=x_c,\ k=\lfloor 1/x\rfloor\ge2,\ r=1-kx\).

Take \(3\mid m\). Use the parameter \(\theta\) modulo \(\pi\)
on the acnodal cubic of Section~\ref{sec:sharp}. In homogeneous
coordinates its smooth real points are
\([\,\sin\theta:\cos\theta:\sin^3\theta\,]\). Replacing the third
coordinate \(Z\) by \(3X-4Z\), take the affine points
\[
   V=\left\{\frac{(\sin\theta,\cos\theta)}{\sin 3\theta}:
          \theta=\frac{\pi}{3m}+\frac{\pi j}{m},
          \quad 0\le j<m\right\}.
\]
The denominators are nonzero since \(3\mid m\). The set is invariant
under rotation by \(2\pi/3\), which shifts the parameter by
\(-2\pi/3\). It has exactly \((m^2-3m)/6\) triples, since the
index sum must be \(-1\) modulo \(m\) and no three equal indices
have this sum.

Fix three lines through the origin, spaced by angles of \(\pi/3\).
Adjoin the three points at infinity in the perpendicular directions. For
each of \(\lfloor k/2\rfloor\) pairs of copies of \(V\), take a
generic rotation of \(V\) and its reflection in the first line.
Use independent rotations for different pairs. If \(k\) is odd add
one more independently rotated copy. Within each pair all three
reflections take the first copy to the second, by the rotational
symmetry. Thus the three centers at infinity give \(3m\) further
triples per pair of copies, by matching reflected points.

If \(r>0\), adjoin in general position a final cyclic example with
\(q=\lfloor m/x\rfloor-km\) points. If \(r=0\) put \(q=0\). Thus
\(n=\lfloor m/x\rfloor+3\). We have
\[
           6t\ge k(m^2-3m)+18\lfloor k/2\rfloor m+6+q^2-3q .
\]
Put \(d=xn-m\in(2x,3x]\), so \(q=rn+kd-3\). On expansion
\[
 \frac{6t-6cn^2}{n}
   \ge (18\lfloor k/2\rfloor-3k)x-9r-2kd(x-r)+O_c(n^{-1})
   \ge 3(x-r)+O_c(n^{-1}),
\]
since \(18\lfloor k/2\rfloor-3k\ge9\) and \(kd\le3\).
Thus the required threshold is met.

Here are the genericity details. For any two of the rotated or reflected copies the relative
angle varies freely, even for a matched pair. Indeed if the first
rotation has angle \(\alpha\), rotating both copies back by
\(-\alpha\) gives \(V\) and a fixed reflected copy rotated by
\(-2\alpha\). Each point moves on a nondegenerate circle under
rotation, so generically it avoids the other cubic, which is
irreducible of degree three, and every line through two points of
the other copy. A finite triple drawn from three copies has one
point whose rotation varies independently of the other two, so
generic choices also avoid such collinearities. Each of the three
points at infinity generically avoids all the cubics and all
directions of pairs within any single copy. The optional last copy
is placed by a general projectivity to avoid all further mixed
incidences as in Section~\ref{sec:sharp}. Thus no four points are
collinear. There are only finitely many exclusions for fixed \(k,m\).
Each chosen cubic contains exactly its assigned points, with
\(q<m\) for large \(m\). Every other cubic contains at most
\(9(k+1)+3\), by B\'ezout. The maximum is therefore \(m<xn\).
A final projectivity puts all points in the affine plane.

For instance, \(m=24,\ k=2,\ x=1/2\) give \(51\) points and
\(2\cdot84+3\cdot24+1=241>51^2/12\) triples, while the largest
cubic contains \(24\) points. Indeed the other cubics meet the two
copies and the added triple in at most \(18+3=21\) points.
An explicit permitted rotation for the first copy in this case has
angle \(2\pi/11\), taking the first reflection axis to be horizontal.
To see this, the coordinates before rotation belong to
\(\Q(\zeta_{144})\), with \(\zeta_j=e^{2\pi i/j}\).
Writing \(z\) for the rotation multiplier, the rotated coordinates
are Laurent polynomials in \(z\) with exponents in \([-1,1]\).
In relative coordinates a point of the reflected copy rotates
with multiplier \(z^{-2}\), so its incidences with the first cubic
or its pair lines are tested by nonzero Laurent polynomials in
\(z^{-2}\) with exponents in \([-3,3]\). For the centers use \(z\)
or its inverse with the same bound on exponents. These tests cannot
vanish since \(\zeta_{11}\) and \(\zeta_{11}^{-2}\) each have
degree ten over \(\Q(\zeta_{144})\).

\subsection{The upper endpoint}

The same argument gives a version of the orchard bound for all
triples under a fixed cap. In the usual orchard problem one counts
lines with exactly three points, as in Green and Tao~\cite[Theorem~1.3]{GT}.
Here a line with \(j\) points contributes \(\binom j3\).

\begin{corollary}
For fixed \(b_0\ge3\) and sufficiently large \(n\), the largest
possible number \(t\) of unordered collinear triples with at most
\(b_0\) points on any line is
\[
                    \left\lfloor\frac{n(n-3)}6\right\rfloor+1 .
\]
More precisely, if \(6t\ge n^2-Cn\) for fixed \(C\), then there is
a coset \(Z=z+H\), \(3z\in H\), on the smooth locus of an irreducible
cubic, with \(b=|P\setminus Z|,\ h=|Z\setminus P|\) satisfying
\[
      b+h=O_{C,b_0}(1),\qquad
      6t=n^2-(3+2b+h)n+O_{C,b_0}(1).
\]
\end{corollary}

\begin{proof}
When \(E=F\) in Lemma~\ref{lem:pencil}, the bound \(O(1)\) holds at
\emph{every} real center off \(E\). Indeed a nondiagonal graph
component coming from a translate would give a nonidentity deck
transformation of a degree-three projection over \(\C\). The group
of deck transformations then has order three, since its order
divides the degree. In the acnodal case an automorphism of
\(\mathbf G_m\) of order three is a translation, already excluded.
For a smooth cubic a real automorphism of order three is also a
translation. Its group automorphism part has a real derivative at
the origin whose cube is one, hence is the identity by the local
group logarithm. If the deck transformation is nonreal, its conjugate
is its inverse. At any real point with real image these two maps
agree, forcing a fixed point, which gives no distinct pair.

By \eqref{eq:profile} and stability with \(x=1\) we have a coset
as stated with \(b+h=o(n)\). Write \(l=|Z|\). In the full coset
six times the triple count is \(l^2-3l+2\#\{a\in Z:3a=0\}\).
There are at most three real points killed by three, by the real
group description~\cite[Section~2]{GT}. Each deleted point costs
\(l/2+O(1)\) triples before correcting for double counting, since
the equation \(2a=u\) has at most four solutions. Corrections for two
or more deletions cost \(O(h^2)\) by counting pairs. A point outside
the coset adds \(O(1)\) triples with two coset points by the preceding
paragraph if off the cubic, and none if on it by closure and the
intersection bound at a singular point. Triples with at least two
outside points cost \(O_{b_0}(b^2)\). Thus
\[
 6t=l^2-3l-3hl+O_{b_0}(1+h^2+b^2)
   =n^2-(3+2b+h)n+O_{b_0}(1+h^2+b^2).
\]
This forces \(b+h=O_{C,b_0}(1)\), giving the expansion. At the
maximum \(b=h=0\), since the cyclic examples have at least
\((n^2-3n)/6\) triples. The exact full-coset formula gives the
upper bound, and the cyclic examples attain it for every residue
class of \(n\) modulo three.
\end{proof}

\hfill\texttt{nempnettthrubwell1@gmail.com}

\end{document}